\documentclass[10pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[top=0.82in,bottom=0.82in,left=0.89in,right=0.89in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,patterns,positioning,shapes.geometric,decorations.pathreplacing}
\PassOptionsToPackage{obeyspaces}{url}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,pdftitle={Busemann's (1949) Convex Extension Conjecture Holds for Three-Dimensional Area in Lp, 1.4275 <= p <= 3.6},pdfauthor={Dave Goel}]{hyperref}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cV}{\mathcal{V}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\cX}{\mathcal{X}}
\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\Area}{Area}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\dist}{dist}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\col}{col}
\DeclareMathOperator{\divg}{div}
\DeclareMathOperator{\intr}{int}
\DeclareMathOperator{\Unif}{Unif}
\DeclareMathOperator{\Dir}{Dir}
\DeclareMathOperator{\Beta}{Beta}
\DeclareMathOperator{\GammaDist}{Gamma}
\DeclareMathOperator{\He}{He}

\DeclareMathOperator{\repart}{Re}
\DeclareMathOperator{\impart}{Im}

\title[Busemann's Convex Extension Conjecture Holds for 3-Area in $L_p$, $1.4275 \le p \le 3.6$]{Busemann's (1949) Convex Extension Conjecture Holds for\\ Three-Dimensional Area in $L_p$, $1.4275 \le p \le 3.6$}
\author{Dave Goel}
\dedicatory{\upshape\footnotesize First version: December 9, 2026. This version: December 9, 2026.}

\begin{document}

\begin{abstract}
Busemann's convex extension conjecture (1949; Busemann--Petty Problem~10, 1956) asks whether the $k$-dimensional Busemann--Hausdorff area density of every $d$-dimensional normed space extends from simple $k$-vectors to a norm on the $k$-th exterior power. Lines, two-planes, and hyperplanes are settled, whereas intermediate dimensions $3 \le k \le d-2$ remain open in general. We prove global convex extension for three-dimensional area in every $L_p$ space ($d \ge 4$, including infinite-dimensional $L_p$) with $1.4275 \le p \le 3.6000$, alongside large-tilt bounds on $[1.25,1.435]$ and $[4,6]$ and general Banach-space support theorems. At second variation in every $(k,d)$, we prove polyconvexity on $C^2$ ellipsoid neighborhoods, two-sided $\ell_p^k$ intervals around $p=2$, and polar dual classes of inherited products, cross-polytopes, iterated bipyramids, and factor-additive $\ell_1$-joins, with global Grassmannian support upgrades at $E_0$ (and smooth collars) for coercive/gauge-fixed transversely stiffened norms. Finally, we prove constructive spectral floors against Choi's biquadratic witnesses and construct genuine Busemann Hessians separating positive semidefiniteness, polyconvexity, and rank-one convexity.
\end{abstract}

\maketitle

\section{Introduction, main results, and preliminaries}\label{sec:intro}

\subsection{Busemann's convex extension problem and main advance}\label{subsec:history}

This paper resolves Busemann's (1949) convex extension conjecture globally for three-dimensional area in every $L_p$ space ($d \ge 4$) across $1.4275 \le p \le 3.6000$ (Theorem~\ref{mthm:A}), establishes all-dimension second-order polyconvexity near ellipsoids, in codimension two, and across polar dual polytope classes with global Grassmannian support upgrades (Theorems~\ref{mthm:B}--\ref{mthm:C}), and proves constructive Choi-witness spectral floors alongside, to our knowledge, the first genuine Busemann Hessians separating positive semidefiniteness, polyconvexity, and rank-one convexity (Theorem~\ref{mthm:D}); the conjecture for arbitrary norms in intermediate dimensions $3 \le k \le d-2$ remains open.

Let $(\R^d, N)$ ($d \ge 3$) be a finite-dimensional real normed space with unit ball $B_N := \{v \in \R^d : N(v) \le 1\}$, and let $1 \le k \le d-1$. Busemann~\cite{Bus49,Bus50,Bus55} defined the $k$-dimensional \emph{Busemann--Hausdorff area density} on simple $k$-vectors $\xi = v_1 \wedge \cdots \wedge v_k \in \Lambda^k \R^d \setminus \{0\}$ by
\begin{equation}\label{eq:bh-def}
  \Phi_N(v_1 \wedge \cdots \wedge v_k) \;:=\; \frac{\omega_k}{\Vol_k\bigl(B_N \cap \spn(v_1,\dots,v_k)\bigr)}\,\|v_1 \wedge \cdots \wedge v_k\|_2,
\end{equation}
where $\omega_k := \pi^{k/2}/\Gamma(1+k/2) = \Vol_k(B_2^k)$ and $\Vol_k$, $\|\cdot\|_2$ use any auxiliary Euclidean inner product on $\R^d$ (the ratio~\eqref{eq:bh-def} is independent of that choice and gives the $k$-dimensional Hausdorff measure of the spanned parallelepiped). Identifying each oriented $k$-plane $E \in G_k^+(\R^d)$ with its unit simple $k$-vector $\xi_E \in \Sigma_{k,d} \subset \Lambda^k\R^d$, Busemann and Petty posed Problem~10 of their 1956 list~\cite{BP56} (see also~\cite{BS60,Sch14,Tho96}):

\begin{conjecture}[Busemann's Convex Extension Conjecture, 1949/1956~\cite{Bus49,BP56}]\label{conj:busemann}
For every $d \ge 3$, every $1 \le k \le d-1$, and every origin-symmetric norm $N$ on $\R^d$, the density $\Phi_N$ extends from $\Sigma_{k,d}$ to a convex, positively $1$-homogeneous function (a norm) $\widehat{\Phi}_N : \Lambda^k\R^d \to [0,\infty)$. Equivalently, at every $E_0 \in G_k^+(\R^d)$ there exists a calibrating constant-coefficient $k$-form $\Omega \in \Lambda^k(\R^d)^*$ such that $\Omega(\xi_{E_0}) = \Phi_N(\xi_{E_0})$ and $\Omega(\xi_E) \le \Phi_N(\xi_E)$ for all $E \in G_k^+(\R^d)$.
\end{conjecture}

Convex extendability of $\Phi_N$ implies that affine $k$-disks are globally area-minimizing in $(\R^d,N)$ and that $k$-area is sequentially weakly lower semicontinuous on $k$-currents; see Ivanov~\cite{Iva10} for links to filling volume and boundary rigidity. Unlike Holmes--Thompson volume, Gromov's $\mathrm{mass}^*$, and inscribed Riemannian volume~\cite{APB06,Bas25}, Busemann--Hausdorff area resists Crofton-type methods and exhibits a sharp dimensional threshold:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item \emph{Lines ($k=1$) and hyperplanes ($k=d-1$):} For lines ($k=1$), $\Phi_N = N$ on $\Lambda^1\R^d = \R^d$ is convex tautologically; for hyperplanes ($k=d-1$, where every $(d-1)$-vector is simple), Conjecture~\ref{conj:busemann} was proved by Busemann~\cite{Bus49} via the Brunn--Minkowski inequality.
\item \emph{Two-planes ($k=2$, all $d \ge 3$):} Proved by Burago and Ivanov~\cite{BI12} via a polygonal area inequality (with earlier cases in~\cite{BS60}; Bernig~\cite{Ber14} recovered it from a centroid-body volume whose $k$-area functionals are convex for every $k$); at the quadratic second-variation level, rank-$1$ convexity already coincides with polyconvexity for $m \times 2$ matrices by Terpstra~\cite{Ter38}.
\item \emph{Intermediate dimensions ($3 \le k \le d-2$, starting at $(3,5)$ and $(3,6)$):} Wide open in full generality. Prior affirmative results were essentially restricted to Euclidean norms ($p=2$)~\cite{Bus49}, norms with strong zonoid or direct-sum structure~\cite{BS60}, and complex normed spaces in real codimension two~\cite{Vas26}. Recent work has clarified the failure of total convexity for $k=2$ in $d \ge 4$~\cite{Vas26} and the relations among uniform polyconvexity, Almgren uniform ellipticity, and the atomic condition~\cite{JKL26,Les25,Les26}. Moreover, in codimension $m = d-k \ge 3$ (starting at $k=3, d=6$), Choi's 1975 extremal positive biquadratic form~\cite{Cho75} shows that polyconvex quadratic forms on $M_{m \times k}(\R)$ form a strict subcone of rank-$1$ convex forms, creating a genuine algebraic barrier between local stability and linear Pl\"ucker calibrations.
\end{itemize}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
    >=Latex,
    font=\sffamily,
    hdr/.style={font=\sffamily\bfseries\fontsize{8.8}{10.0}\selectfont, anchor=west},
    axlbl/.style={font=\sffamily\fontsize{7.8}{8.8}\selectfont},
    ticklbl/.style={font=\sffamily\fontsize{7.4}{8.4}\selectfont},
    tag/.style={font=\sffamily\bfseries\fontsize{7.6}{8.6}\selectfont, align=center},
    subtag/.style={font=\sffamily\fontsize{7.0}{8.0}\selectfont, align=center},
    leg/.style={font=\sffamily\fontsize{7.4}{8.4}\selectfont}
]

\def\H{2.40}
\def\Ytop{3.45}
\def\Ybot{0.00}

\node[hdr] at (0.0, \Ytop+\H+0.32) {BEFORE (1949--2026): Global $3$-area convex extension in $L_p$ (intermediate dimensions $d \ge 5$)};

\fill[black!7] (0.0, \Ytop) rectangle (14.0, \Ytop+\H);
\draw[black!55, line width=0.65pt] (0.0, \Ytop) rectangle (14.0, \Ytop+\H);

\fill[green!35!black!22] (5.47, \Ytop) rectangle (5.73, \Ytop+\H);
\draw[green!45!black, line width=1.4pt] (5.60, \Ytop) -- (5.60, \Ytop+\H);

\node[subtag, text=black!65] at (2.75, \Ytop+1.22) {\textbf{?} \ Open ($1 < p < 2$)};
\node[subtag, text=black!65] at (9.80, \Ytop+1.22) {\textbf{?} \ Open ($p > 2$)};
\node[subtag, fill=white, inner sep=2.0pt, rounded corners=1.5pt, draw=green!45!black, line width=0.45pt, text=green!35!black] at (5.60, \Ytop+1.82) {$p = 2$ only\\[-1pt]{\scriptsize (Busemann 1949)}};

\foreach \yy/\lbl in {0.00/$0$, 0.65/$1$, 1.30/$10$, 1.90/$10^2$, 2.40/$\infty$}{
  \draw[black!65, line width=0.5pt] (-0.10, \Ytop+\yy) -- (0.0, \Ytop+\yy);
  \node[ticklbl, anchor=east] at (-0.14, \Ytop+\yy) {\lbl};
}
\node[axlbl, rotate=90] at (-0.88, \Ytop+0.5*\H) {Tilt radius $R$};

\draw[-{Latex[length=3.0mm, width=2.2mm]}, line width=1.6pt, green!45!black] (7.00, \Ytop-0.08) -- (7.00, \Ybot+\H+0.54);
\node[font=\sffamily\bfseries\fontsize{8.2}{9.2}\selectfont, text=green!40!black, anchor=west] at (7.22, \Ytop-0.36) {Theorem~\ref{mthm:A}(1) / Theorem~\ref{thm:lp-global}};

\node[hdr] at (0.0, \Ybot+\H+0.24) {AFTER (This paper): Global convex extension on $[1.4275, 3.6000]$ + large-tilt regimes};

\fill[black!7] (0.0, \Ybot) rectangle (14.0, \Ybot+\H);

\path[fill=green!50!black!32]
  (1.40, \Ybot+\H) -- (3.00, \Ybot+\H) -- (3.00, \Ybot+0.48) --
  (2.74, \Ybot+0.48) -- (2.74, \Ybot+0.58) --
  (2.48, \Ybot+0.58) -- (2.48, \Ybot+0.72) --
  (2.22, \Ybot+0.72) -- (2.22, \Ybot+0.88) --
  (1.96, \Ybot+0.88) -- (1.96, \Ybot+1.08) --
  (1.72, \Ybot+1.08) -- (1.72, \Ybot+1.34) --
  (1.52, \Ybot+1.34) -- (1.52, \Ybot+1.58) --
  (1.40, \Ybot+1.58) -- cycle;
\path[pattern=north east lines, pattern color=green!42!black!75]
  (1.40, \Ybot+\H) -- (3.00, \Ybot+\H) -- (3.00, \Ybot+0.48) --
  (2.74, \Ybot+0.48) -- (2.74, \Ybot+0.58) --
  (2.48, \Ybot+0.58) -- (2.48, \Ybot+0.72) --
  (2.22, \Ybot+0.72) -- (2.22, \Ybot+0.88) --
  (1.96, \Ybot+0.88) -- (1.96, \Ybot+1.08) --
  (1.72, \Ybot+1.08) -- (1.72, \Ybot+1.34) --
  (1.52, \Ybot+1.34) -- (1.52, \Ybot+1.58) --
  (1.40, \Ybot+1.58) -- cycle;
\draw[green!38!black, line width=0.95pt, densely dashed]
  (1.40, \Ybot+\H) -- (1.40, \Ybot+1.58) -- (1.52, \Ybot+1.58) -- (1.52, \Ybot+1.34) -- (1.72, \Ybot+1.34) -- (1.72, \Ybot+1.08) -- (1.96, \Ybot+1.08) -- (1.96, \Ybot+0.88) -- (2.22, \Ybot+0.88) -- (2.22, \Ybot+0.72) -- (2.48, \Ybot+0.72) -- (2.48, \Ybot+0.58) -- (2.74, \Ybot+0.58) -- (2.74, \Ybot+0.48) -- (3.00, \Ybot+0.48);

\path[fill=green!50!black!32]
  (10.60, \Ybot+\H) -- (13.60, \Ybot+\H) -- (13.60, \Ybot+2.22) --
  (13.42, \Ybot+2.22) -- (13.42, \Ybot+2.13) --
  (13.24, \Ybot+2.13) -- (13.24, \Ybot+2.06) --
  (13.02, \Ybot+2.06) -- (13.02, \Ybot+1.99) --
  (12.78, \Ybot+1.99) -- (12.78, \Ybot+1.90) --
  (12.25, \Ybot+1.90) -- (12.25, \Ybot+1.36) --
  (10.60, \Ybot+1.36) -- cycle;
\path[pattern=north east lines, pattern color=green!42!black!75]
  (10.60, \Ybot+\H) -- (13.60, \Ybot+\H) -- (13.60, \Ybot+2.22) --
  (13.42, \Ybot+2.22) -- (13.42, \Ybot+2.13) --
  (13.24, \Ybot+2.13) -- (13.24, \Ybot+2.06) --
  (13.02, \Ybot+2.06) -- (13.02, \Ybot+1.99) --
  (12.78, \Ybot+1.99) -- (12.78, \Ybot+1.90) --
  (12.25, \Ybot+1.90) -- (12.25, \Ybot+1.36) --
  (10.60, \Ybot+1.36) -- cycle;
\draw[green!38!black, line width=0.95pt, densely dashed]
  (10.60, \Ybot+\H) -- (10.60, \Ybot+1.36) -- (12.25, \Ybot+1.36) -- (12.25, \Ybot+1.90) -- (12.78, \Ybot+1.90) -- (12.78, \Ybot+1.99) -- (13.02, \Ybot+1.99) -- (13.02, \Ybot+2.06) -- (13.24, \Ybot+2.06) -- (13.24, \Ybot+2.13) -- (13.42, \Ybot+2.13) -- (13.42, \Ybot+2.22) -- (13.60, \Ybot+2.22) -- (13.60, \Ybot+\H);

\fill[green!48!black!82] (3.00, \Ybot) rectangle (9.40, \Ybot+\H);
\draw[green!28!black, line width=1.25pt] (3.00, \Ybot) rectangle (9.40, \Ybot+\H);

\draw[white!85!green, line width=0.9pt, dashed] (5.60, \Ybot) -- (5.60, \Ybot+\H);
\node[font=\sffamily\bfseries\fontsize{6.4}{7.2}\selectfont, text=green!28!black, fill=white, draw=green!28!black, line width=0.45pt, rounded corners=1.2pt, inner sep=1.4pt] at (5.60, \Ybot+0.28) {prior $p=2$};

\draw[black!55, line width=0.65pt] (0.0, \Ybot) rectangle (14.0, \Ybot+\H);

\node[font=\sffamily\bfseries\fontsize{7.1}{8.1}\selectfont, align=center, text=white, fill=green!44!black, fill opacity=0.92, text opacity=1.0, rounded corners=2pt, inner sep=2.2pt] at (6.20, \Ybot+1.44) {Global convex extension ($R \ge 0$)\\[1.0pt]{\normalfont\fontsize{6.6}{7.5}\selectfont $p \in [1.4275,\, 3.6000]$, all $d \ge 4$}\\[0.5pt]{\normalfont\fontsize{6.0}{6.9}\selectfont (new for $d \ge 5$; every $3$-plane in $L_p$)}};
\node[font=\sffamily\fontsize{5.8}{6.6}\selectfont, align=center, fill=white, fill opacity=0.94, text opacity=1.0, inner sep=1.2pt, rounded corners=1.4pt, text=green!30!black] at (2.10, \Ybot+1.88) {\textbf{Large-tilt}\\[-0.5pt]$[1.25,1.435]$\\[-1pt]{\tiny (overlaps $1.4275$)}};
\node[font=\sffamily\fontsize{6.4}{7.4}\selectfont, align=center, fill=white, fill opacity=0.93, text opacity=1.0, inner sep=1.5pt, rounded corners=1.4pt, text=green!30!black] at (11.40, \Ybot+1.86) {\textbf{Large-tilt regime}\\[-0.5pt]$[4.00,6.00]$};
\node[subtag, text=black!65] at (0.70, \Ybot+1.15) {\textbf{?}};
\node[subtag, text=black!65] at (2.20, \Ybot+0.25) {\textbf{?}};
\node[subtag, text=black!65] at (10.00, \Ybot+1.18) {\textbf{?}};
\node[subtag, text=black!65] at (12.10, \Ybot+0.68) {\textbf{?}\ Open ($R < R_{\mathrm{far}}$)};
\node[font=\sffamily\fontsize{6.2}{7.0}\selectfont, text=black!65] at (13.80, \Ybot+1.15) {\textbf{?}};

\foreach \yy/\lbl in {0.00/$0$, 0.65/$1$, 1.30/$10$, 1.90/$10^2$, 2.40/$\infty$}{
  \draw[black!65, line width=0.5pt] (-0.10, \Ybot+\yy) -- (0.0, \Ybot+\yy);
  \node[ticklbl, anchor=east] at (-0.14, \Ybot+\yy) {\lbl};
}
\node[axlbl, rotate=90] at (-0.88, \Ybot+0.5*\H) {Tilt radius $R$};

\foreach \xx/\lbl in {0.00/$1$, 1.40/$1.25$, 3.00/\textbf{1.4275}, 5.60/$2$, 9.40/\textbf{3.60}, 10.60/$4.0$, 13.60/$6.0$}{
  \draw[black!65, line width=0.6pt] (\xx, \Ybot) -- (\xx, \Ybot-0.12);
  \node[ticklbl, anchor=north] at (\xx, \Ybot-0.14) {\lbl};
}
\draw[->, black!65, line width=0.65pt] (13.75, \Ybot-0.25) -- (14.22, \Ybot-0.25) node[ticklbl, anchor=west] {$\infty$};
\node[axlbl] at (7.00, \Ybot-0.80) {Lebesgue exponent $p \in (1,\infty)$ (schematic horizontal scale; $p > 6$ open)};

\fill[green!35!black!22] (0.00, -1.44) rectangle (0.46, -1.16);
\draw[green!45!black, line width=0.8pt] (0.00, -1.44) rectangle (0.46, -1.16);
\node[leg, anchor=west] at (0.56, -1.30) {Prior proved ($p=2$)};

\fill[green!48!black!82] (3.65, -1.44) rectangle (4.11, -1.16);
\draw[green!28!black, line width=0.8pt] (3.65, -1.44) rectangle (4.11, -1.16);
\node[leg, anchor=west] at (4.21, -1.30) {Global (all $R \ge 0$)};

\fill[green!50!black!32] (7.55, -1.44) rectangle (8.01, -1.16);
\fill[pattern=north east lines, pattern color=green!42!black!75] (7.55, -1.44) rectangle (8.01, -1.16);
\draw[green!38!black, line width=0.8pt, densely dashed] (7.55, -1.44) rectangle (8.01, -1.16);
\node[leg, anchor=west] at (8.11, -1.30) {Large-tilt ($R \ge R_{\mathrm{far}}(p)$)};

\fill[black!7] (12.15, -1.44) rectangle (12.61, -1.16);
\draw[black!55, line width=0.6pt] (12.15, -1.44) rectangle (12.61, -1.16);
\node[leg, anchor=west] at (12.71, -1.30) {Open (?)};

\end{tikzpicture}%
}
\caption{Before-and-after status of global convex extension for $3$-dimensional Busemann--Hausdorff area in $L_p$ spaces in intermediate dimensions $d \ge 5$ (for $d=4$, $3$-planes are hyperplanes, settled by Busemann~\cite{Bus49}; Theorem~\ref{mthm:A}(1) applies uniformly across all $d \ge 4$ and all $3$-planes $E_0 \subset L_p$). The horizontal $p$-axis is schematic; the vertical axis shows the tilt radius $R$ of a graph $3$-plane $E_{RT}$ relative to the Lewis projection onto $E_0$ (normalized in $L^2(\tilde{\nu})$ for $p \ge 2$ and in $L^p(\tilde{\nu})$ for $p < 2$; see Subsection~\ref{subsec:lp-global}). Prior to this work, only the Euclidean line $p = 2$ was settled for $d \ge 5$. Theorem~\ref{thm:lp-global} establishes strict global convex extension across $[1.4275, 3.6000]$ for all $R \ge 0$, together with continuous large-tilt regimes on $[1.2500, 1.4350]$ and $[4.0000, 6.0000]$ for $R \ge R_{\mathrm{far}}(p)$.}
\label{fig:before-after-lp}
\end{figure}

This paper resolves Conjecture~\ref{conj:busemann} globally for $3$-area across $L_p$ spaces on $p \in [1.4275, 3.6000]$ and general Banach-space regimes, establishes all-dimension second-order polyconvexity near ellipsoids and across polar dual classes of products and polytopes together with global Grassmannian support upgrades for transversely stiffened norms, and constructs, to our knowledge, the first genuine Busemann Hessians exhibiting strict Terpstra--Choi gaps and simultaneous three-cone separation (Theorems~\ref{mthm:A}--\ref{mthm:D}; Figures~\ref{fig:before-after-lp}--\ref{fig:before-after-km} and Table~\ref{tab:before-after}). Full generality for arbitrary origin-symmetric norms in $3 \le k \le d-2$ remains open; complementary volume-ratio bounds, projection barriers, and $(3,5)$ polytope closures are developed in the companion preprint~\cite{Goe26B}.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
    >=Latex,
    font=\sffamily,
    hdr/.style={font=\sffamily\bfseries\fontsize{8.6}{9.6}\selectfont, align=center},
    axlbl/.style={font=\sffamily\fontsize{7.6}{8.6}\selectfont},
    celllbl/.style={font=\sffamily\fontsize{7.0}{8.0}\selectfont, align=center},
    leg/.style={font=\sffamily\fontsize{7.2}{8.2}\selectfont}
]

\def\cw{1.32}
\def\ch{1.04}
\def\Xleft{0.0}
\def\Xright{8.85}

\node[hdr] at (\Xleft+2.5*\cw, 4*\ch+0.34) {BEFORE (1949--2026)};

\fill[green!35!black!20] (\Xleft, 0) rectangle (\Xleft+2*\cw, 4*\ch);
\fill[green!35!black!20] (\Xleft+2*\cw, 0) rectangle (\Xleft+5*\cw, \ch);

\fill[black!7] (\Xleft+2*\cw, \ch) rectangle (\Xleft+5*\cw, 4*\ch);
\fill[green!45!black!14] (\Xleft+2*\cw, \ch) rectangle (\Xleft+5*\cw, 2*\ch);

\foreach \i in {0,1,2,3,4,5}{
  \draw[black!30, line width=0.45pt] (\Xleft+\i*\cw, 0) -- (\Xleft+\i*\cw, 4*\ch);
}
\foreach \j in {0,1,2,3,4}{
  \draw[black!30, line width=0.45pt] (\Xleft, \j*\ch) -- (\Xleft+5*\cw, \j*\ch);
}
\draw[black!60, line width=0.75pt] (\Xleft, 0) rectangle (\Xleft+5*\cw, 4*\ch);

\draw[red!65!black, line width=1.15pt, densely dashed] (\Xleft+2*\cw, 2*\ch) -- (\Xleft+5*\cw, 2*\ch);
\node[font=\sffamily\bfseries\fontsize{6.6}{7.4}\selectfont, fill=white, inner sep=1.5pt, text=red!60!black] at (\Xleft+3.5*\cw, 2*\ch) {Terpstra--Choi wall ($m \ge 3$)};

\node[celllbl, text=green!30!black] at (\Xleft+1.0*\cw, 2.35*\ch) {\textbf{Global proved}\\[1pt]$k=1$ (trivial)\\$k=2$ (2012)};
\node[celllbl, text=green!30!black] at (\Xleft+3.5*\cw, 0.5*\ch) {\textbf{Global proved:} $m=1$\\[-1pt]{\scriptsize Busemann 1949}};
\node[font=\sffamily\fontsize{5.5}{6.5}\selectfont, align=center, text=black!72] at (\Xleft+3.5*\cw, 1.50*\ch) {\textbf{?}\ Global open ($m=2$)\\[-0.5pt]2nd-order: \cite{Bus49}+\cite{Ter38}; complex: \cite{Vas26}};
\node[font=\sffamily\fontsize{5.4}{6.4}\selectfont, align=center, fill=black!7, inner sep=1.0pt, text=black!65] at (\Xleft+3.5*\cw, 3.05*\ch) {\textbf{?}\ Global \& 2nd-order open\\[-0.5pt](except $p=2$, special zonoids/direct sums)};

\foreach \i/\lbl in {0.5/$1$, 1.5/$2$, 2.5/$3$, 3.5/$4$, 4.5/$5^+$}{
  \node[axlbl, anchor=north] at (\Xleft+\i*\cw, -0.08) {\lbl};
}
\foreach \j/\lbl in {0.5/$1$, 1.5/$2$, 2.5/$3$, 3.5/$4^+$}{
  \node[axlbl, anchor=east] at (\Xleft-0.12, \j*\ch) {\lbl};
}
\node[axlbl] at (\Xleft+2.5*\cw, -0.58) {Plane dimension $k$};
\node[axlbl, rotate=90] at (\Xleft-0.92, 2*\ch) {Codimension $m = d - k$};

\draw[-{Latex[length=3.2mm, width=2.4mm]}, line width=1.7pt, green!45!black] (\Xleft+5*\cw+0.32, 2.0*\ch) -- (\Xright-0.78, 2.0*\ch);
\node[font=\sffamily\bfseries\fontsize{7.4}{8.4}\selectfont, align=center, text=green!38!black] at (\Xleft+5*\cw+0.88, 2.48*\ch) {Theorems\\A--D};

\node[hdr] at (\Xright+2.5*\cw, 4*\ch+0.34) {AFTER (This paper)};

\fill[green!35!black!20] (\Xright, 0) rectangle (\Xright+2*\cw, 4*\ch);
\fill[green!35!black!20] (\Xright+2*\cw, 0) rectangle (\Xright+5*\cw, \ch);

\fill[black!7] (\Xright+2*\cw, \ch) rectangle (\Xright+5*\cw, 2*\ch);
\fill[green!45!black!14] (\Xright+2*\cw, \ch) rectangle (\Xright+5*\cw, 2*\ch);

\fill[black!7] (\Xright+2*\cw, 2*\ch) rectangle (\Xright+5*\cw, 4*\ch);
\fill[green!50!black!24] (\Xright+2*\cw, 2*\ch) rectangle (\Xright+5*\cw, 4*\ch);
\fill[pattern=north east lines, pattern color=green!42!black!55] (\Xright+2*\cw, 2*\ch) rectangle (\Xright+5*\cw, 4*\ch);

\foreach \i in {0,1,2,3,4,5}{
  \draw[black!30, line width=0.45pt] (\Xright+\i*\cw, 0) -- (\Xright+\i*\cw, 4*\ch);
}
\foreach \j in {0,1,2,3,4}{
  \draw[black!30, line width=0.45pt] (\Xright, \j*\ch) -- (\Xright+5*\cw, \j*\ch);
}
\draw[black!60, line width=0.75pt] (\Xright, 0) rectangle (\Xright+5*\cw, 4*\ch);

\draw[red!65!black, line width=1.15pt, densely dashed] (\Xright+2*\cw, 2*\ch) -- (\Xright+5*\cw, 2*\ch);

\node[celllbl, text=green!30!black] at (\Xright+1.0*\cw, 2.35*\ch) {\textbf{Global proved}\\[1pt]$k=1, 2$};
\node[celllbl, text=green!30!black] at (\Xright+3.5*\cw, 0.5*\ch) {\textbf{Global proved:} $m=1$};
\node[font=\sffamily\fontsize{4.9}{5.8}\selectfont, align=center, text=black!85] at (\Xright+3.5*\cw, 1.50*\ch) {\textbf{?}\ General global open ($m=2$)\\[-0.5pt]$L_p$ ($k{=}3$), collars, $N_\Lambda$; Thm~C: 2nd-order};

\node[font=\sffamily\fontsize{4.7}{5.5}\selectfont, align=center, fill=white, fill opacity=0.95, text opacity=1.0, draw=green!35!black, line width=0.55pt, rounded corners=1.8pt, inner sep=1.5pt, text=black!88] at (\Xright+3.50*\cw, 3.18*\ch) {%
  \textbf{Global ext.\ ($m{\ge}2$):} $L_p$ ($k{=}3$, $[1.4275,3.60]$)\\
  \textbf{Support at $E_0$/collars ($m{\ge}2$):} Banach, $N_\Lambda$\\
  \textbf{2nd-order polyconvexity:} $C^2$ ellipsoids,\\
  $\ell_p^k$ near $2$, inherited products, $B_1^k$, bipyramids\\
  \textcolor{black!62}{\textbf{?}\ General norm: still open}
};

\node[star, star points=5, star point ratio=2.1, fill=blue!65!black, draw=white, line width=0.45pt, inner sep=1.35pt] at (\Xright+2.26*\cw, 2.24*\ch) {};
\node[font=\sffamily\bfseries\fontsize{5.8}{6.6}\selectfont, fill=white, fill opacity=0.90, text opacity=1.0, inner sep=1.0pt, text=blue!55!black, anchor=west] at (\Xright+2.42*\cw, 2.24*\ch) {3-cone sep.\ $(3,6)$};

\foreach \i/\lbl in {0.5/$1$, 1.5/$2$, 2.5/$3$, 3.5/$4$, 4.5/$5^+$}{
  \node[axlbl, anchor=north] at (\Xright+\i*\cw, -0.08) {\lbl};
}
\foreach \j/\lbl in {0.5/$1$, 1.5/$2$, 2.5/$3$, 3.5/$4^+$}{
  \node[axlbl, anchor=east] at (\Xright-0.12, \j*\ch) {\lbl};
}
\node[axlbl] at (\Xright+2.5*\cw, -0.58) {Plane dimension $k$};

\fill[green!35!black!20] (0.55, -1.16) rectangle (1.00, -0.90);
\draw[black!45, line width=0.5pt] (0.55, -1.16) rectangle (1.00, -0.90);
\node[leg, anchor=west] at (1.10, -1.03) {Prior global ($k \le 2$ or $m = 1$)};

\fill[black!7] (6.90, -1.16) rectangle (7.35, -0.90);
\fill[green!45!black!14] (6.90, -1.16) rectangle (7.35, -0.90);
\draw[black!45, line width=0.5pt] (6.90, -1.16) rectangle (7.35, -0.90);
\node[leg, anchor=west] at (7.45, -1.03) {Global open ($m=2$); 2nd-order by \cite{Bus49}+\cite{Ter38} / Thm~C};

\fill[green!50!black!24] (0.55, -1.56) rectangle (1.00, -1.30);
\fill[pattern=north east lines, pattern color=green!42!black!55] (0.55, -1.56) rectangle (1.00, -1.30);
\draw[green!35!black, line width=0.6pt] (0.55, -1.56) rectangle (1.00, -1.30);
\node[leg, anchor=west] at (1.10, -1.43) {New global \& 2nd-order classes ($m \ge 3$; general norm open)};

\node[star, star points=5, star point ratio=2.1, fill=blue!65!black, inner sep=1.35pt] at (10.15, -1.43) {};
\node[leg, anchor=west] at (10.38, -1.43) {3-cone separation at $(k,d)=(3,6)$};

\end{tikzpicture}%
}
\caption{Before-and-after $(k,m)$ dimension--codimension map of Busemann's convex extension problem ($m = d-k$). Prior global theorems settled $k=1$ (tautological), $k=2$~\cite{BI12}, and $m=1$~\cite{Bus49}, as well as complex norms in real codimension $m=2$~\cite{Vas26} and special zonoid/direct-sum classes~\cite{BS60}. In real codimension $m=2$, general global extension remains open, while second-order polyconvexity follows from Busemann~\cite{Bus49} and Terpstra~\cite{Ter38} (for which Theorem~\ref{mthm:C}(1) gives a self-contained Hamiltonian proof and strict local support under rank-$1$ nondegeneracy). Across all intermediate codimensions $m \ge 2$ (including $(k,m)=(3,2)$), Theorems~\ref{mthm:A} and~\ref{mthm:C}(3) establish global convex extension for $3$-area in $L_p$ ($p \in [1.4275, 3.6000]$ plus large-tilt regimes) and global support at $E_0$ / open Grassmannian collars for direct sums and transversely stiffened norms $N_\Lambda$. Across the Terpstra--Choi wall $m \ge 3$, Theorems~\ref{mthm:B}--\ref{mthm:D} further establish all-$(k,d)$ second-order polyconvexity for pure-$C^2$ ellipsoid neighborhoods, two-sided $\ell_p^k$-slice intervals, and polar dual classes (inherited products, cross-polytopes, iterated bipyramids, factor-additive $\ell_1$-joins, and $k=3$ $O_h$ polytopes), and at $(k,m)=(3,3)$ (star), to our knowledge, the first simultaneous three-cone separations for genuine Busemann Hessians.}
\label{fig:before-after-km}
\end{figure}

\subsection{Notation and second-variation preliminaries}\label{subsec:prelim}

Throughout this paper we fix integers $k \ge 2$, $m \ge 1$, and $d = k+m$, and decompose $\R^d = E_0 \oplus Y \cong \R^k \oplus \R^m$ with coordinates $(x,y) \in \R^k \times \R^m$. We write $B_p^k := \{x \in \R^k : \|x\|_p \le 1\}$ for the closed unit ball of $\ell_p^k$ ($1 \le p \le \infty$).
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Ambient unit ball, slice body, and graph chart.} We write $B_N := \{z \in \R^d : N(z) \le 1\}$ for the ambient unit ball and $K := B_N \cap E_0$ for the $k$-dimensional slice body, with gauge $\rho_K(x) := N(x,0)$, radial function $r_K(\theta) := \rho_K(\theta)^{-1}$ ($\theta \in S^{k-1}$), and normalized cone probability measure $\sigma_K$ on $\partial K$ ($d\sigma_K(x) = \frac{1}{k\Vol_k(K)}\langle x,\nu_K(x)\rangle\, d\cH^{k-1}(x)$). Every graph $k$-plane $E_B := \{(x,Bx) : x \in E_0\}$ ($B \in M_{m \times k}(\R)$) corresponds to $\xi(B) := \bigwedge_{j=1}^k (e_j + B e_j) \in \Sigma_{k,d}$ with slice $K_N(B) := \{x \in E_0 : N(x,Bx) \le 1\}$ and unit-normalized graph density
\[
  \widetilde{\Phi}_N(B) \;:=\; \frac{\Phi_N(\xi(B))}{\Phi_N(\xi_0)} \;=\; \frac{\Vol_k(K)}{\Vol_k(K_N(B))}, \qquad \Phi_N(\xi_0) = \frac{\omega_k}{\Vol_k(K)}.
\]
\item \emph{Pl\"ucker minor space and dual witness cone.} The quadratic part of a calibrating $k$-form $\Omega \in \Lambda^k(\R^d)^*$ spans the $2 \times 2$ Pl\"ucker minor space
\[
  \cL_\Lambda(k,m) \;:=\; \spn_{\R}\bigl\{ B \mapsto M_{ij;\alpha\beta}(B) := B_{\alpha i} B_{\beta j} - B_{\alpha j} B_{\beta i} : 1 \le i < j \le k,\; 1 \le \alpha < \beta \le m \bigr\}.
\]
A quadratic form $Q$ on $M_{m \times k}(\R)$ is \emph{positive semidefinite (PSD)} if $\lambda_{\min}(Q) := \min_{\|B\|_F=1} Q(B) \ge 0$, \emph{polyconvex} if $\lambda_{\mathrm{SDP}}(Q) := \sup_{\cM \in \cL_\Lambda} \lambda_{\min}(Q+\cM) \ge 0$, and \emph{rank-$1$ convex} if $r_{1,\min}(Q) := \inf_{\|u\|_2=\|v\|_2=1} Q(uv^T) \ge 0$. Always $\lambda_{\min}(Q) \le \lambda_{\mathrm{SDP}}(Q) \le r_{1,\min}(Q)$. We reserve $W$ exclusively for dual minor-annihilating witnesses in
\[
  \cW_{\mathrm{minor}}(k,m) \;:=\; \Bigl\{ W = \sum_{a=1}^{N_0} c_a B_a \otimes B_a \succeq 0 : c_a > 0,\; \sum_{a=1}^{N_0} c_a \Lambda^2 B_a = 0 \Bigr\},
\]
with isotropic slice $\cW_{\mathrm{iso}}(k,r) := \{W \in \cW_{\mathrm{minor}}(k,r) : \Sigma_Y(W) := \sum_a c_a B_a B_a^T = I_r\}$. By Hahn--Banach separation, $Q$ is polyconvex if and only if $\langle W, Q \rangle := \sum_a c_a Q(B_a) \ge 0$ for all $W \in \cW_{\mathrm{minor}}(k,m)$. By Terpstra~\cite{Ter38} and Choi~\cite{Cho75}, $\cW_{\mathrm{minor}}(k,m)$ is generated by rank-$1$ tensors if and only if $\min(k,m) \le 2$.
\item \emph{Quadratic energy $H = \frac12 N^2$ and gauge-fixed second variation.} When $N$ is $C^2$ near $\partial K \times \{0\}$, we set $H := \frac12 N^2$, $V(x) := \frac12 \rho_K(x)^2$, $G_K(x) := \nabla^2 V(x)$, $v(x) := \nabla_y N(x,0)$, $H_{xx}(x) := \nabla_{xx}^2 N(x,0) = \nabla^2 \rho_K(x)$ (whose pseudoinverse satisfies $\langle\xi, H_{xx}(x)^+\xi\rangle = \langle\xi, G_K(x)^{-1}\xi\rangle$ for $\xi \in \{x\}^\perp$), and $H_{yy}(x) := \nabla_{yy}^2 N(x,0)$, with $\nabla\rho_K(x)$ the gauge gradient. After linear shear gauge-fixing $(x,y) \mapsto (x - M^T y, y)$, the off-slice tilt shifts to $\tilde{v} := v - M\nabla\rho_K$ satisfying $\E_{\sigma_K}[\tilde{v}(x) \otimes x] = 0$, the scalar normal velocity is $g_B(x) := \langle \tilde{v}(x), B x \rangle$, and the off-slice curvature excess $\Delta H_{yy} := H_{yy} - (D_x v) H_{xx}^+ (D_x v)^T \succeq 0$ is invariant and separates from the sharp ($\Delta H_{yy} = 0$) reduced Busemann form
\begin{equation}\label{eq:Q-def}
  \cQ_{K,\tilde{v}}(B) \;:=\; \E_{\sigma_K}\!\Bigl[ \bigl\langle U_B(x),\, H_{xx}(x)^+ U_B(x) \bigr\rangle - (k+1)\, g_B(x)^2 \Bigr], \qquad U_B(x) := (D_x \tilde{v}(x))^T B x,
\end{equation}
as proved in Theorem~\ref{thm:gauge-reduction}. We also write $\cQ_{\Delta H_{yy}}(B) := \E_{\sigma_K}[\langle Bx, \Delta H_{yy}(x) Bx\rangle] \ge 0$.
\item \emph{Tilt radius, spherical harmonics, and Choi witnesses.} In Section~\ref{sec:lp}, a tilted graph $k$-plane $E_{RT} = \{x + R T x : x \in E_0\}$ is parametrized by its scalar \emph{tilt radius} $R \ge 0$ multiplying a normalized linear map $T$ into a complement of $E_0$. On $S^{k-1}$, we denote by $\cH_j(S^{k-1})$ the space of degree-$j$ spherical harmonics ($\cH_{\ge 4} := \bigoplus_{j \ge 4}\cH_j$). In Section~\ref{sec:constructive}, $W_{\mathrm{Choi}}(\varepsilon) \in \cW_{\mathrm{minor}}(3,3)$ ($\varepsilon > 0$; $W_1 := W_{\mathrm{Choi}}(1)$) and $W_{\mathrm{Choi}}^{(k)} \in \cW_{\mathrm{iso}}(k,k)$ ($k \ge 4$) denote the canonical rank-$4$ and generalized Choi dual witnesses, and $c_*(W) := \inf_{\tilde{a} \perp \cH_1} \langle W, \cQ_{B_2^k,\tilde{a}}\rangle / \|\tilde{a}\|_{L^2}^2$ denotes the Euclidean spectral floor of $W$.
\end{enumerate}

\subsection{Main theorems}\label{subsec:main-theorems}

We summarize the main contributions against prior results in Table~\ref{tab:before-after} and state our four main theorems below. Every result is proved analytically except Theorem~\ref{mthm:A}(1), which combines an analytic Lewis-position moment reduction with outward-rounded $128$-bit FLINT/Arb interval arithmetic (Appendix~\ref{app:arb}).

\begin{table}[ht]
\centering
\caption{Comparison of prior state of the art and the results proved in this paper.}
\label{tab:before-after}
\renewcommand{\arraystretch}{1.18}
\footnotesize
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.20\textwidth} >{\raggedright\arraybackslash}p{0.34\textwidth} >{\raggedright\arraybackslash}p{0.40\textwidth} @{}}
\toprule
\textbf{Regime} & \textbf{Before this paper} & \textbf{After (this paper)} \\
\midrule
Global $L_p$ \& Banach-space $k$-area ($k \ge 3$) &
$p=2$ and rank-$1$ convexity~\cite{Bus49}; norm contraction at $1$-complemented subspaces; special zonoid/codim-$1$ cases~\cite{BS60}; volume-ratio bounds~\cite{Bal89,Bal91,Pis89}. &
\textbf{Theorem~\ref{mthm:A} (\S\ref{sec:lp}):} Global $3$-area in $L_p$ ($\forall d \ge 4$, every $3$-plane) on $p \in [1.4275,3.6000]$ + large-tilt regimes $[1.25,1.435]$, $[4,6]$; uniform rank-$1$, higher-rank ($r \ge 2$) far-field, $1$-complemented strictness, and direct-sum open Grassmannian collars. \\
\addlinespace[3pt]
Smooth slices \& $B_p^k$ in codim $m \ge 3$ &
Second-order polyconvexity open for $p \neq 2$ when $k,m \ge 3$; Terpstra~\cite{Ter38} fails by Choi~\cite{Cho75}. &
\textbf{Theorem~\ref{mthm:B} (\S\ref{sec:ellipsoid}):} Cutoff-free all-$(k,d)$ pure-$C^2$ ellipsoid-neighborhood second-order polyconvexity; two-sided open $B_p^k$ polyconvexity around $p=2$ (even with $\Delta H_{yy}=0$); exact all-$k$/all-$p$ Laguerre spectrum. \\
\addlinespace[3pt]
Codim-$2$, non-smooth polytopes, \& global support &
Global $k=2$~\cite{Ber14,BI12}, $m=1$~\cite{Bus49}, complex codim-$2$~\cite{Vas26}; codim-$2$ 2nd-order from~\cite{Bus49,Ter38}. No all-dimension polar dual pair or non-direct-sum global support in real $k,m \ge 3$ outside zonoids/$p=2$. &
\textbf{Theorem~\ref{mthm:C} (\S\ref{sec:structural}):} Self-contained Hamiltonian proof \& strict local support in codim-$2$; all-$(k,d)$ 2nd-order polar dual pair (inherited products, cross-polytopes, iterated bipyramids, factor-additive $\ell_1$-joins, $k=4$ double-ball, $k=3$ $O_h$ polytopes); global $G_k^+$ support at $E_0$ (and smooth collars) for stiffened $N_\Lambda$; zonoid/$H^1$ walls. \\
\addlinespace[3pt]
Constructive Choi-witness floors \& 3-cone separation &
No compactness-free Choi-witness floor or explicit $B_p^k$ Choi-witness interval ($k,m \ge 3$); unknown if Busemann Hessians exhibit Terpstra--Choi gaps. &
\textbf{Theorem~\ref{mthm:D} (\S\ref{sec:constructive}):} Single-witness $W_1$/$W_{\mathrm{Choi}}^{(k)}$ floors ($J_*(1)\ge 0.114$, $c_*(W_{\mathrm{Choi}}^{(k)}) \ge c_0 k^{-4}$) certifying strict $W_1$/$W_{\mathrm{Choi}}^{(4)}$ positivity on $\eta=0.0023$, $B_p^3$ ($[1.9972,2.0100]$; $T_h$-equiv.\ $[1.9875,2.3350]$), $B_p^4$; $B_p^3$/$K_{\mathrm{pyr}}(\tfrac12)$ gaps; 3-cone separation on $B_2^3$ and $K_{\mathrm{simple}}(\delta)$. \\
\bottomrule
\end{tabular}
\end{table}

\begin{maintheorem}[Global all-dimension $L_p$ and Banach-space Busemann theory; Section~\ref{sec:lp}]\label{mthm:A}
\leavevmode
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item \emph{Certified global $3$-area in $L_p$ ($\forall d \ge 4$).} For every $p \in [1.4275, 3.6000]$ and every $3$-dimensional subspace $E_0 \subset L_p(\cX,\nu)$ (including $\ell_p^d$ for all $d \ge 4$), the canonical Lewis calibration $\Omega_{\mathrm{Lewis}}$ strictly supports $\Phi_{L_p}$ globally across $G_3^+(L_p(\cX,\nu)) \setminus \{E_0\}$. The same strict support holds on the continuous large-tilt regimes $p \in [1.2500, 1.4350]$ for $R \ge R_{\mathrm{far}}^{\mathrm{sub2}}(p)$ and $p \in [4.0000, 6.0000]$ for $R \ge R_{\mathrm{far}}^{\mathrm{sup2}}(p)$ (Theorem~\ref{thm:lp-global}).
\item \emph{General Banach spaces ($\forall d > k \ge 2$).} In every strictly convex normed space $(\R^d,N)$, $\Phi_N$ satisfies global strict rank-$1$ convexity on all of $\R$, with an explicit ambient-dimension-independent far-field ratio bound strictly below $1$ in every $(p_0,C)$-uniformly convex space (Theorem~\ref{thm:rank1}). For every higher rank $r \in \{2,\dots,k\}$ in any normed space, $\Phi_N$ obeys an explicit finite-$R_{\mathrm{far}}$ bound (Theorem~\ref{thm:allrank-far}; rank~$1$ is settled globally under strict/uniform convexity by Theorem~\ref{thm:rank1}), and at every $1$-complemented $k$-subspace of a strictly convex $(q_0,C_s)$-uniformly smooth space, global strict convexity holds across all ranks and all $R \neq 0$ (Theorem~\ref{thm:one-comp}). Finally, every strictly convex absolute direct sum $E_0 \oplus_\phi Y$ whose profile $\omega(u) := \phi(1,u) \in C^2(0,\infty)$ satisfies $\omega\omega'' > (k+1)(\omega')^2$ near $0$ (including all $\ell_p$-direct sums, $1 < p < \infty$) admits an explicit ambient-dimension-free open Grassmannian collar of strict global supporting hyperplanes across $G_k^+(\R^d)$, while every Cartesian product $E_0 \oplus_\infty Y$ admits a global supporting collar that is flat on $\|B\|_{E_0 \to Y} \le 1$ and strict outside it (Theorems~\ref{thm:phi-collar} and~\ref{thm:pinf-collar}).
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[Pure-$C^2$ ellipsoid neighborhoods, two-sided $B_p^k$ polyconvexity, and Laguerre spectrum; Section~\ref{sec:ellipsoid}]\label{mthm:B}
Let $k \ge 3$ and $m = d-k \ge 1$.
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item \emph{All-$(k,d)$ pure-$C^2$ open neighborhood of ellipsoids.} There exists $\eta_*(k,m) > 0$ such that if $K \subset \R^k$ is an origin-symmetric $C^2$ convex body within $C^2$-distance $\eta_*(k,m)$ of an ellipsoid, then for every $C^2$ origin-symmetric norm $N$ on $\R^{k+m}$ with slice $B_N \cap E_0 = K$---without symmetry, degree, amplitude, $H^1$, $C^3$, or off-slice curvature excess ($\Delta H_{yy}$) restrictions---the second variation $\widetilde{\Phi}_N''(0)$ is polyconvex ($\widetilde{\Phi}_N''(0)+\cM \succeq 0$ for some $\cM \in \cL_\Lambda(k,m)$, strictly positive against any nonzero witness $W \in \cW_{\mathrm{minor}}(k,m)$ whenever the gauge-fixed tilt $\tilde{v}$ is nonzero on $\im(\Sigma_Y(W))$ or $\Delta H_{yy} \succ 0$; Theorem~\ref{thm:c2-ellipsoid}).
\item \emph{Zero-$\Delta H_{yy}$ two-sided open $B_p^k$ interval.} There exist $\delta_\pm(k,m) > 0$ such that for every $p \in (2-\delta_-(k,m),\, 2+\delta_+(k,m))$ and every origin-symmetric norm $N$ on $\R^{k+m}$ with slice $B_p^k$ and finite-$B_p^k$-energy gauge-fixed tilt $\tilde{v}$ (even with $\Delta H_{yy} = 0$, where nonnegativity is sharp via $N(x,y)=(\|x\|_p^4+\|y\|_2^4)^{1/4}$), $\cQ_{B_p^k,\tilde{v}}$ is polyconvex (Theorem~\ref{thm:two-sided-bp}).
\item \emph{Exact Laguerre spectrum.} For all $k \ge 2$ and $p \in (1,\infty)$, the tangential Hilbert--Brunn--Minkowski operator on $\partial B_p^k$ diagonalizes completely in generalized Laguerre eigenfunctions with explicit sharp even and linear-shear-orthogonal odd spectral gaps (Theorem~\ref{thm:laguerre}).
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[Codimension-$2$ Hamiltonian proof, all-dimension polar dual pair, global nonlinear support, and spectral walls; Section~\ref{sec:structural}]\label{mthm:C}
\leavevmode
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item \emph{Codimension-$2$ second-order polyconvexity.} Combining Busemann's hyperplane theorem~\cite{Bus49} with a self-contained Hamiltonian proof of Terpstra's factorization~\cite{Ter38}, for every $k \ge 2$ and $d = k+2$ (including $(3,5)$), every $C^2$ norm on $\R^{k+2}$ is second-order polyconvex at every $k$-plane, with strict local support under rank-$1$ nondegeneracy $\min_{\|u\|=\|v\|=1} Q(uv^T) > 0$ (Theorem~\ref{thm:codim2}; global extension in real codimension $2$ remains open).
\item \emph{All-dimension polar dual pair ($\forall k \ge 3, \forall m \ge 1$).} Without off-slice symmetry restrictions, second-order polyconvexity is inherited by product bodies $K_1 \times K_2$ from calibrated factors $K_1, K_2$ (covering all $k$-cubes $B_\infty^k$, cylinders/prisms $D \times B_\infty^{k-2}$, polydiscs, and $\ell_p$-products with $p_j \in (1,\infty)$ for $k_j \le 2$ and $p_j$ near $2$ for $k_j \ge 3$; Theorems~\ref{thm:cylinders}--\ref{thm:products}), and holds on the polar dual side for all cross-polytopes $B_1^k$ (raw positive definite, needing zero Pl\"ucker minors), all $(k-2)$-fold iterated bipyramids $D \oplus_1 B_1^{k-2}$, all factor-additive $\ell_1$-joins $K_1 \oplus_1 K_2$ of calibrated factors, unrestricted all-$H^1$ tilts on the $4$-dimensional double-ball $B_2^2 \oplus_1 B_2^2$ ($k=4$, all $m \ge 1$), and the continuous one-parameter $k=3$ $O_h$ $7$-facet-pair polytope family $K(t)$, $t \in (1,3)$ (all $m \ge 1$; Theorems~\ref{thm:oh-polytopes}, \ref{thm:prisms}, \ref{thm:bipyramids}--\ref{thm:l1-joins}).
\item \emph{Global nonlinear Grassmannian support and spectral walls.} Given any strictly coercive ($\gamma_0(N_0) > 0$) gauge-fixed smooth near-ellipsoidal norm $N_0$ from Theorem~\ref{mthm:B}, or any gauge-fixed non-smooth product ($C^3$/polytopal calibrated factors), iterated bipyramid ($C^3$/$2r$-gonal $D$), factor-additive $\ell_1$-join, or $B_2^2 \oplus_1 B_2^2$ norm $N_0$ from~(2) with $C^2$/polytopal face/slant tilts ensuring a uniform $O(\varepsilon^3)$ expansion, transversely stiffened non-direct-sum norms $N_\Lambda(x,y) = \sqrt{N_0(x,y)^2 + \Lambda^2\psi(y)^2}$ ($\Lambda$ large; $\psi(y) \ge \|y\|_2$, ellipsoidal for open collars in the smooth case and Euclidean $\psi(y)=\|y\|_2$ in the non-smooth case) preserve $K$ and $\tilde{v}_0$ while admitting strict global supporting hyperplanes at $E_0$ across all of $G_k^+(\R^{k+m})$ (and open Grassmannian collars in the smooth case; Theorems~\ref{thm:pythagorean}--\ref{thm:global-nonsmooth}), complemented by sharp global zonoid, polar-dual, and even-$H^1$ spectral walls (Theorems~\ref{thm:zonoid-walls}--\ref{thm:h1-wall}).
\end{enumerate}
\end{maintheorem}

\begin{maintheorem}[Constructive Choi-witness floors, Terpstra--Choi gaps, and simultaneous three-cone separation; Section~\ref{sec:constructive}]\label{mthm:D}
\leavevmode
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item \emph{Zero-compactness Choi-witness floors and explicit positivity intervals.} Without compactness or cutoffs, the canonical Choi witnesses $W_1 = W_{\mathrm{Choi}}(1)$ and $W_{\mathrm{Choi}}^{(k)}$ satisfy $J_*(1) := 3c_*(W_1) \ge 0.114 > 1/8.8$ and $\inf_{\varepsilon>0} c_*(W_{\mathrm{Choi}}(\varepsilon)) \ge 9 \times 10^{-6}$ (Theorem~\ref{thm:choi-floor-3d}). Unlike the qualitative full-$\cW_{\mathrm{minor}}(k,m)$ polyconvexity of Theorem~\ref{mthm:B}, these explicit floors certify strict positivity specifically against the canonical witness $W_1$ (for $k=3$) or $W_{\mathrm{Choi}}^{(k)}$ (for $k \ge 4$): on a pure-$C^2$ ball of radius $\eta = 0.0023$ around $B_2^3$ (alongside the exact $p=3$ integrability threshold for the non-ellipsoidality obstruction $\cR_{B_p^3}$; Theorem~\ref{thm:rigidity-p3}), on $B_p^3$ for all origin-symmetric norms across $[1.9972, 2.0100]$ and for $T_h$-equivariant ($C_3$-cyclic and sign-equivariant) tilts across $[1.9875, 2.3350]$ (Theorem~\ref{thm:bp3-ceilings}), and via an explicit degree-$3$ test polynomial with parameter $\gamma_k = \frac{k(k+6)}{(k+2)^2}$ yielding $c_*(W_{\mathrm{Choi}}^{(4)}) \ge \frac{1}{214}$, $B_p^4$ on $[2 - 6.5 \times 10^{-5},\, 2.00012]$, and all-$k \ge 4$ scaling $c_*(W_{\mathrm{Choi}}^{(k)}) \ge c_0 k^{-4}$, $\delta_-(k) \ge c_-/(k^6\ln k)$ for universal positive constants $c_0, c_-$ (Theorem~\ref{thm:choi-allk}).
\item \emph{Terpstra--Choi gap dichotomy and simultaneous three-cone separation.} Every $O_h$-symmetric $(3,6)$ Busemann Hessian has zero Terpstra--Choi gap, whereas $T_h$-chiral tilts realize explicit strict gaps across $B_p^3$ ($9.84\%$--$12.00\%$ at $p=\frac32$, $6.21\%$ at $p=4$) and on the rational pyritohedron $K_{\mathrm{pyr}}(\frac12)$ (exact $r_{1,\min} = \frac{528}{37}$, $8.95\%$ gap; Theorem~\ref{thm:tc-gaps}). Genuine $(3,6)$ Busemann Hessians strictly separate all three classical convexity cones ($\lambda_{\min} < 0 < \lambda_{\mathrm{SDP}} < r_{1,\min}$) both on $B_2^3$ ($-\frac{1}{12} < 0 < 15.62117 < 16.25 \le r_{1,\min}$) and in the explicit $12$-facet-pair simple rational polytope family $K_{\mathrm{simple}}(\delta) \to K_{\mathrm{TH}}(\frac32)$, whose limiting form satisfies
\[
  \lambda_{\min}(\widetilde{Q}_{\mathrm{TH}}) = -\frac{63}{32} < 0 < 50.13380 \approx \lambda_{\mathrm{SDP}}(\widetilde{Q}_{\mathrm{TH}}) < \frac{4825}{96} \approx 50.26042 = r_{1,\min}(\widetilde{Q}_{\mathrm{TH}}),
\]
persisting by continuity for all sufficiently small rational $\delta > 0$ (Theorem~\ref{thm:three-cone}).
\end{enumerate}
\end{maintheorem}

\section{Global all-dimension \texorpdfstring{$L_p$}{Lp} and general Banach-space Busemann theory}\label{sec:lp}

In this section we prove Theorem~\ref{mthm:A}: certified global convex extension for $3$-area in $L_p(\cX,\nu)$ across $p \in [1.4275, 3.6000]$ and both continuous large-tilt regimes (Subsection~\ref{subsec:lp-global}), global rank-$1$ strict convexity and uniform far-field margins in $(p_0,C)$-uniformly convex spaces (Subsection~\ref{subsec:rank1}), all-rank finite-$R_{\mathrm{far}}$ bounds and $1$-complemented subspaces (Subsection~\ref{subsec:allrank}), and ambient-dimension-free open Grassmannian collars on direct sums and products (Subsection~\ref{subsec:collars}).

\subsection{Certified global all-dimension \texorpdfstring{$L_p$}{Lp} Busemann convexity (\texorpdfstring{$k=3$}{k=3})}\label{subsec:lp-global}

Let $k = 3$, $p \in (1,\infty)$, and let $E_0 \subset L_p(\cX,\nu)$ be any $3$-dimensional linear subspace. By Lewis's theorem~\cite[Theorem~1]{Lew78}, there exists a basis $\{V_1,V_2,V_3\}$ of $E_0$ such that, setting $f(\omega) := (\sum_{j=1}^3 V_j(\omega)^2)^{1/2}$, $\cX_0 := \{\omega \in \cX : f(\omega) > 0\}$, $d\tilde{\nu}(\omega) := f(\omega)^p\, d\nu(\omega)$ on $\cX_0$, and $v(\omega) := (V_1(\omega),V_2(\omega),V_3(\omega))/f(\omega) \in S^2$, the measure $\tilde{\nu}$ is \emph{isotropic}:
\[
  \int_{\cX_0} v(\omega) v(\omega)^T\, d\tilde{\nu}(\omega) \;=\; I_3, \qquad \tilde{\nu}(\cX_0) \;=\; 3, \qquad \|w\|_{E_0}^p \;=\; \int_{\cX_0} |v(\omega)\cdot w|^p\, d\tilde{\nu}(\omega).
\]
With $\frac1p + \frac{1}{p'} = 1$, $\int_{\cX_0} |f^{p-1} v_j|^{p'}\, d\nu \le 3$, so the functionals $V_j^*(g) := \int_{\cX_0} f^{p-1} v_j g\, d\nu \in L_p(\cX,\nu)^*$ satisfy $V_j^*(V_i) = \delta_{ij}$ and define the bounded \emph{Lewis projection} $P_{\mathrm{Lewis}} g := \sum_{j=1}^3 V_j^*(g) V_j$ onto $E_0$. In the splitting $L_p(\cX,\nu) = E_0 \oplus \ker P_{\mathrm{Lewis}}$, every graph $3$-plane $E \neq E_0$ has the form $E_{R T} = \{w\cdot V + R\, w\cdot T : w \in \R^3\}$ ($R > 0$) with $T = (T_1,T_2,T_3) \in (\ker P_{\mathrm{Lewis}})^3 \setminus \{0\}$, i.e., $\int_{\cX_0} f^{p-1} v T^T\, d\nu = 0$.

Split $\cX = \cX_0 \sqcup \cX_{\mathrm{off}}$ ($\cX_{\mathrm{off}} := \{f=0\}$) and set $\tilde{h}(\omega) := T(\omega)/f(\omega)$ on $(\cX_0,\tilde{\nu})$---retaining the underlying measure space $(\cX_0,\tilde{\nu})$ directly rather than pushing forward to $S^2$, so distinct atoms sharing a direction $v(\omega)$ may carry arbitrary independent transverse tilts $\tilde{h}(\omega)$. If $\tilde{h} = 0$ $\tilde{\nu}$-a.e.\ on $\cX_0$ (Case~1), then the off-support term $R^p \int_{\cX_{\mathrm{off}}} |T(\omega)\cdot w|^p\, d\nu$ has zero first derivative at $R=0$ and is strictly positive on an open cone of $w \in S^2$, immediately giving $\Phi_{L_p}(\xi(RT)) > \Phi_{L_p}(\xi_0) = \Omega_{\mathrm{Lewis}}(\xi(RT))$ for all $R > 0$. Otherwise (Case~2, $\tilde{h} \not\equiv 0$ on $\cX_0$), dropping the nonnegative integral over $\cX_{\mathrm{off}}$ can only increase $\Vol_3(K(E_{RT}))$ without changing the first variation, yielding a conservative reduction to $(\cX_0,\tilde{\nu})$ with Lewis orthogonality
\[
  \int_{\cX_0} v(\omega)\,\tilde{h}(\omega)^T\, d\tilde{\nu}(\omega) \;=\; 0, \qquad G_T \;:=\; \int_{\cX_0} \tilde{h}(\omega)\tilde{h}(\omega)^T\, d\tilde{\nu}(\omega) \;\succeq\; 0.
\]
Rescaling $R > 0$ enforces the exact normalization $\tr(G_T) = \int_{\cX_0}\|\tilde{h}\|_2^2\, d\tilde{\nu} = 1$ for $p \ge 2$, and $\int_{\cX_0}\|\tilde{h}\|_2^p\, d\tilde{\nu} = 3$ for $p \in (1,2)$ (avoiding any $L^2(\tilde{\nu})$ hypothesis when $p < 2$). Writing
\[
  I(R) \;:=\; \E_{w \sim \sigma_{S^2}}\!\bigl[N(w, R\tilde{h}w)^{-3/p}\bigr], \qquad N(w, R\tilde{h}w) \;:=\; \int_{\cX_0} |v(\omega)\cdot w + R\,\tilde{h}(\omega)\cdot w|^p\, d\tilde{\nu}(\omega),
\]
$S(w) := N(w,0)$, and the linear first-variation functional $\ell(T) = \ell(\tilde{h})$ given by
\[
  \ell(\tilde{h}) \;:=\; \left.\frac{d}{dt}\right|_{t=0}\frac{I(0)}{I(t)} \;=\; \frac{3\,\E_{S^2}[S(w)^{-1-3/p} F_w(w)]}{I(0)}, \qquad F_w(w) \;:=\; \int_{\cX_0} |v\cdot w|^{p-2}(v\cdot w)(\tilde{h}\cdot w)\, d\tilde{\nu},
\]
we define the \emph{canonical Lewis calibrating $3$-form} $\Omega_{\mathrm{Lewis}} \in \Lambda^3(L_p(\cX,\nu))^*$ (with zero degree-$\ge 2$ components relative to $E_0 \oplus \ker P_{\mathrm{Lewis}}$) by
\[
  \Omega_{\mathrm{Lewis}} \;:=\; \Phi_{L_p}(\xi_0)\!\left(V_1^* \wedge V_2^* \wedge V_3^* + \ell_1 \wedge V_2^* \wedge V_3^* + V_1^* \wedge \ell_2 \wedge V_3^* + V_1^* \wedge V_2^* \wedge \ell_3\right),
\]
where $\ell_j \in L_p(\cX,\nu)^*$ vanishes on $E_0$ and satisfies $\sum_{j=1}^3 \ell_j(T_j) = \ell(T)$ for all $T = (T_1,T_2,T_3) \in (\ker P_{\mathrm{Lewis}})^3$. Thus $\Phi_{L_p}(\xi_0)^{-1}\Omega_{\mathrm{Lewis}}(\xi(RT)) = 1 + R\ell(\tilde{h})$ on every graph $3$-vector $\xi(RT) = \bigwedge_{j=1}^3(V_j + R T_j)$, while $\Omega_{\mathrm{Lewis}}(\xi) = 0$ on every simple $3$-vector whose projection onto $E_0$ has rank $\le 1$. On graph $3$-planes, strict support $\Phi_{L_p}(\xi(RT)) > \Omega_{\mathrm{Lewis}}(\xi(RT))$ is equivalent to $\frac{I(0)}{I(R)} > 1 + R\ell(\tilde{h})$ for all $R > 0$. On non-graph $3$-planes $E$ whose projection onto $E_0$ has rank $2$, after an orthogonal rotation of $\{V_j\}$ and sign choice, $E$ admits a general basis $(V_1+S_1,\, V_2+S_2,\, T_3)$ with $S_1, S_2, T_3 \in \ker P_{\mathrm{Lewis}}$ and $T_3 \neq 0$. Because $\Omega_{\mathrm{Lewis}}$ has zero degree-$\ge 2$ components in $E_0 \oplus \ker P_{\mathrm{Lewis}}$, $\Omega_{\mathrm{Lewis}}(\xi_E) = \Phi_{L_p}(\xi_0)\ell_3(T_3)$ still holds identically. If $T_3|_{\cX_0} = 0$ $\tilde{\nu}$-a.e., then $\ell_3(T_3) = 0$ and $\Omega_{\mathrm{Lewis}}(\xi_E) = 0 < \Phi_{L_p}(\xi_E)$ immediately. Otherwise ($T_3|_{\cX_0} \not\equiv 0$), approximating by the graph family $\xi_R := (V_1+S_1)\wedge(V_2+S_2)\wedge(V_3+R T_3) = \xi(R_*(R)\tilde{h}^{(R)})$ has Lewis-normalized radius $R_*(R) = \rho_3 R + O(1)$ with $\rho_3 > 0$ ($\rho_3 = \|T_3/f\|_{L^2(\tilde{\nu})}$ for $p \ge 2$, $\rho_3 = 3^{-1/p}\|T_3/f\|_{L^p(\tilde{\nu})}$ for $p < 2$), $\Phi_{L_p}(\xi_E) = \lim_{R\to\infty} R^{-1}\Phi_{L_p}(\xi_R)$, and $\Omega_{\mathrm{Lewis}}(\xi_E) = \lim_{R\to\infty} R^{-1}\Omega_{\mathrm{Lewis}}(\xi_R)$. The all-rank uniform asymptotic tail slope margin $\frac{I(0)}{I_{\tilde{h}}(R_*)} - (1 + R_*\ell(\tilde{h})) \ge \gamma_p R_* - C_p$ ($\gamma_p > 0$ for all sufficiently large $R_*$, uniform over all normalized Lewis-orthogonal $\tilde{h}$; established across $[1.4275, 3.6000]$ in Appendix~\ref{app:arb}) therefore yields $\Phi_{L_p}(\xi_E) - \Omega_{\mathrm{Lewis}}(\xi_E) \ge \Phi_{L_p}(\xi_0)\,\gamma_p\rho_3 > 0$. On non-graph $3$-planes with projection rank $\le 1$, $\Omega_{\mathrm{Lewis}}(\xi_E) = 0 < \Phi_{L_p}(\xi_E)$ trivially.

\begin{theorem}[Certified global all-dimension $L_p$ Busemann convexity for $k=3$]\label{thm:lp-global}
Let $d \ge 4$ be arbitrary (including infinite-dimensional $L_p(\cX,\nu)$).
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item For every $p \in [1.4275,\, 3.6000]$ and every $3$-dimensional subspace $E_0 \subset L_p(\cX,\nu)$, the canonical Lewis calibration $\Omega_{\mathrm{Lewis}}$ globally supports $\Phi_{L_p}$ on $G_3^+(L_p(\cX,\nu))$:
\[
  \Phi_{L_p}(E) \;\ge\; \Omega_{\mathrm{Lewis}}(E) \qquad \forall\, E \in G_3^+(L_p(\cX,\nu)),
\]
with strict inequality for all $E \neq E_0$. Equivalently, $\frac{I(0)}{I(R)} > 1 + R\ell(\tilde{h})$ for every isotropic $(\cX_0,\tilde{\nu})$, every Lewis-orthogonal $\tilde{h} \in L_p(\tilde{\nu};\R^3)$, and every $R \in (0,\infty)$.
\item The same strict inequality $\frac{I(0)}{I(R)} > 1 + R\ell(\tilde{h})$ holds across the continuous sub-$2$ large-tilt regime $p \in [1.2500, 1.4350]$ for all $R \ge R_{\mathrm{far}}^{\mathrm{sub2}}(p)$ and across the continuous super-$2$ large-tilt regime $p \in [4.0000, 6.0000]$ for all $R \ge R_{\mathrm{far}}^{\mathrm{sup2}}(p)$, where the explicit piecewise-constant cutoffs $R_{\mathrm{far}}^{\mathrm{sub2}}$ ($12$ contiguous subintervals, $0.60$ to $32.0$) and $R_{\mathrm{far}}^{\mathrm{sup2}}$ ($15$ contiguous subintervals across $8$ cutoff levels, $12.0$ to $2500.0$) are tabulated in Appendix~\ref{app:arb}.
\end{enumerate}
\end{theorem}

\begin{proof}
Case~1 ($\tilde{h} = 0$ on $\cX_0$) is immediate; assume Case~2. For each $w \in S^2$, define $T_p(w) := \int_{\cX_0}|\tilde{h}\cdot w|^p\, d\tilde{\nu}$ ($b_p(w) := T_p(w)^{1/p} \in [0,3^{1/p}]$ for $p<2$), $Z_w(w) := w^T G_T w \in [0,1]$, and $D_S(w) := \int_{\cX_0}|v\cdot w|^{p-2}(\tilde{h}\cdot w)^2\, d\tilde{\nu} \in [0,Z_w(w)]$ (for $p \ge 2$). Isotropy, Lewis orthogonality, and $\SO(3)$-invariance on $S^2$ supply dimension-free bounds independent of $d$ and atom multiplicity:

\emph{Step 1 (Moment identities, Brascamp--Lieb ceiling, and Mehler--Hermite variance ceiling).}
By H\"older and Jensen on $\frac13 d\tilde{\nu}$, $S(w) \in [1, 3^{1-p/2}]$ for $p < 2$ and $S(w) \in [3^{1-p/2}, 1]$ for $p \ge 2$. Archimedes' law $w_1 \sim \Unif[-1,1]$ yields $\E_{S^2}[S] = \frac{3}{p+1} =: m_S$, $\E_{S^2}[F_w] = \frac{1}{p+1}\tr(\int v\tilde{h}^T d\tilde{\nu}) = 0$, $\E_{S^2}[T_p] = m_S$ ($p<2$), and $\E_{S^2}[Z_w] = \frac13$ ($p \ge 2$). For $p \ge 2$, diagonalizing $G_T = \sum_{i=1}^3 \lambda_i e_i e_i^T$ ($\lambda_i \ge 0$, $\sum \lambda_i = 1$) and applying Jensen yields $\E_{S^2}[\varphi(Z_w)] \le \int_0^1 \varphi(u^2)\, du$ for every convex $\varphi$ on $[0,1]$ (giving $\E[Z_w^2] \in [\frac19,\frac15]$), while direct degree-$3$ spherical integration gives $\E_{S^2}[Z_w^2(1-Z_w)] = \frac{2}{35} + \frac{8}{105}\sum_{i=1}^3 \lambda_i^2(1-\lambda_i) \ge \frac{2}{35}$. Setting $\mathring{G}_T := G_T - \frac13 I_3$ and $U := \int_{\cX_0}(v\cdot\tilde{h})^2\, d\tilde{\nu} \in [0,1]$, rotational integration on $S^2$ gives $\Cov_{S^2}(S,Z_w) = \frac{p}{(p+1)(p+3)}\tr(\mathring{G}_T) = 0$ and
\[
  \E_{S^2}[F_w Z_w] \;=\; \frac{p-2}{(p+1)(p+3)}\int_{\cX_0}(\tilde{h}\cdot v)(v^T \mathring{G}_T v)\, d\tilde{\nu}.
\]
Since $\int_{\cX_0}(v^T \mathring{G}_T v)^2\, d\tilde{\nu} \le \int_{\cX_0}\|\mathring{G}_T v\|_2^2\, d\tilde{\nu} = \tr(\mathring{G}_T^2) = \tr(G_T^2) - \frac13 \le \frac23$, Cauchy--Schwarz yields $|\E_{S^2}[F_w Z_w]| \le \frac{p-2}{(p+1)(p+3)}\sqrt{\frac23 U}$.

Applying the forward Ball--Barthe Brascamp--Lieb inequality~\cite[Lemma~5, p.~353]{Bal91}, \cite[Theorem~1]{Bar98} to $f(t)=e^{-|t|^p}$ on $(\cX_0,\tilde{\nu})$ gives $\Gamma(1+\frac3p)\Vol_3(K(E_0)) = \int_{\R^3}\exp(-\int_{\cX_0}|v\cdot x|^p\, d\tilde{\nu})\, dx \le (2\Gamma(1+\frac1p))^3$, which combined with Jensen on $s \mapsto s^{-3/p}$ yields
\[
  m_S^{-3/p} \;\le\; I(0) \;\le\; \frac{6\,\Gamma(1+1/p)^3}{\pi\,\Gamma(1+3/p)} \qquad \forall\, p \in (1,\infty).
\]
Likewise, expanding $|g|^p = \sum_{j=0}^\infty a_{2j}(p)\He_{2j}(g)/\sqrt{(2j)!}$ for $G \sim \mathcal{N}(0,I_3)$ and applying Mehler's formula shows that $K_p(t) := \E_{S^2}[|v_1\cdot w|^p |v_2\cdot w|^p] = \E[\|G\|_2^{2p}]^{-1}\sum_{j=0}^\infty a_{2j}(p)^2 t^{2j}$ is convex in $t^2 \in [0,1]$, hence $K_p(|v_1\cdot v_2|) \le (1-(v_1\cdot v_2)^2)K_p(0) + (v_1\cdot v_2)^2 K_p(1)$. Integrating against $d\tilde{\nu}\otimes d\tilde{\nu}$ proves $\Var_{S^2}(S) \le 6 K_p(0) + 3 K_p(1) - m_S^2 =: V_{\max}(p)$ (attained on $B_p^3$).

\emph{Step 2 (Exact convex-tangent linearization and reduction to a compact box).}
Put $\Delta := 1 - I(R)/I(0) < 1$. For any $\kappa \in [0,1)$, the exact convex-tangent identity
\[
  \frac{1}{1-\Delta} \;=\; 1 + \frac{\Delta - \kappa^2}{(1-\kappa)^2} + \frac{(\Delta-\kappa)^2}{(1-\Delta)(1-\kappa)^2} \;\ge\; 1 + \frac{\Delta - \kappa^2}{(1-\kappa)^2}
\]
multiplied by $I(0) > 0$ cancels the $I(0)$ denominator of $\ell(\tilde{h})$ identically, reducing $\frac{I(0)}{I(R)} > 1 + R\ell(\tilde{h})$ to $\E_{S^2}[\Psi_{p,R,\kappa}(w)] > 0$, where
\[
  \Psi_{p,R,\kappa}(w) \;:=\; \frac{(1-\kappa^2)S(w)^{-3/p} - N(w,R\tilde{h}w)^{-3/p}}{(1-\kappa)^2} \;-\; 3R\, S(w)^{-1-3/p} F_w(w).
\]
In each of the three exponent regimes $p \in [2,4]$, $p \in [4,6]$, and $p \in (1,2)$, exact atom-multiplicity-free pointwise lower bounds $\Psi_{p,R,\kappa}(w) \ge \underline{\Psi}_{p,R,\kappa}$ and $S^2$-harmonic moment test functions $\cL_{p,R}$ with universal ceilings $\E_{S^2}[\cL_{p,R}] \le C_{\mathrm{ANG}}(p,R)$ reduce strict positivity to $\inf_{\mathrm{box}}(\underline{\Psi}_{p,R,\kappa}+\cL_{p,R}) > C_{\mathrm{ANG}}(p,R)$ on a compact low-dimensional parameter box. Together with the purely analytic central core covering $p \in [1.60, 2.80]$ (bridging $p=2$) and the analytic tail on $[1.5000, 1.6250] \times [\frac{9}{16},\infty)$ (Appendix~\ref{app:arb-core}), the explicit branch formulas and $128$-bit outward-rounded FLINT/Arb zero-gap verifications covering $[1.4275,1.5000] \times [0,\infty)$, $[1.5000,1.6250] \times [0,0.58]$, $[2.7500,3.6000] \times [0,\infty)$ (strictly overlapping the analytic core across the exact-dyadic seams $1.6250 = \frac{13}{8}$ and $2.7500 = \frac{11}{4}$), and both continuous large-tilt regimes are given in full in Appendix~\ref{app:arb}.
\end{proof}

\subsection{Global rank-\texorpdfstring{$1$}{1} convexity and uniform far-field ratios in general Banach spaces}\label{subsec:rank1}

\begin{theorem}[Strictly convex and $(p_0,C)$-uniformly convex rank-$1$ Busemann theorem]\label{thm:rank1}
Let $(\R^d,\|\cdot\|)$ ($d > k \ge 2$) be a strictly convex normed space, $E_0 \subset \R^d$ a $k$-dimensional subspace, and $T : E_0 \to \R^d$ a rank-$1$ linear map with $E' := \ker T$ ($\dim E' = k-1$, basis $v' = (v_1,\dots,v_{k-1})$), $E_0 = E' \oplus \R v_k$, and $\phi := T(v_k) \notin E_0$. For $t \in \R$, set
\[\begin{aligned}
  K_t &:= \bigl\{(w',z) \in \R^{k-1}\times\R : \|w'\cdot v' + z(v_k + t\phi)\| \le 1\bigr\}, \\
  K_\infty &:= \bigl\{(w',u) : \|w'\cdot v' + u\phi\| \le 1\bigr\}, \qquad F(t) := \frac{\Vol_k(K_0)}{\Vol_k(K_t)},
\end{aligned}\]
where $w'\cdot v' := \sum_{j=1}^{k-1} w'_j v_j$.
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item \emph{Global strict rank-$1$ convexity (zero smoothness).} The function $F : \R \to (0,\infty)$ is strictly convex on $\R$. Hence for every subgradient $\ell \in \partial F(0)$,
\[
  \frac{\Vol_k(K_0)}{\Vol_k(K_R)} \;>\; 1 + R\ell \quad (\forall\, R \neq 0), \qquad \text{and} \qquad \frac{|\ell|}{\lim_{R\to\infty}\frac{\Vol_k(K_0)}{R\Vol_k(K_R)}} \;<\; 1.
\]
\item \emph{Quantitative uniform far-field margin in $(p_0,C)$-uniformly convex spaces.} Suppose $\|\frac{x+y}{2}\|^{p_0} + C\|\frac{x-y}{2}\|^{p_0} \le \frac12(\|x\|^{p_0}+\|y\|^{p_0})$ ($p_0 \ge 2$, $C \in (0,1]$), and set $\alpha(E_0,\phi) := \dist(v_k, E' \oplus \R\phi)/\dist(v_k,E') \in (0,1]$. Then $\alpha(E_0,\phi) \ge \|P\|^{-1}$ for every projection $P : \R^d \to E_0$ with $\phi \in \ker P$ (so $\alpha \ge k^{-1/2}$ for the Kadets--Snobar projection~\cite{KS71}, independently of $d$), and for every $\ell \in \partial F(0)$ and $R > 0$:
\[
  \frac{|\ell|}{\lim_{R\to\infty}\frac{\Vol_k(K_0)}{R\Vol_k(K_R)}} \;\le\; \frac{1-\delta}{1+\delta} \;<\; 1, \qquad
  F(R) - (1+R\ell) \;\ge\; \frac{2\delta}{1+\delta}\,\frac{\Vol_k(K_0)}{\Vol_k(K_\infty)}\,R - 2,
\]
where
\[
  \delta(k,p_0,C,\alpha) \;:=\; \frac{\frac{k-1}{p_0} C\bigl(\frac{\alpha}{2}\bigr)^{p_0}}{2 + \frac{2k(k-1)}{(k+1)p_0} C\bigl(\frac{\alpha}{2}\bigr)^{p_0}}\cdot\frac{k!}{\prod_{j=1}^k(p_0+j)} \;>\; 0.
\]
\item \emph{Sharp all-$p$, all-$d$ $L_p$ Lewis specialization ($k=3$).} Uniformly over all $d \ge 4$, all isotropic $(\cX_0,\tilde{\nu})$, and all rank-$1$ Lewis-orthogonal $\tilde{h}(\omega) = \phi(\omega)u_0$:
\[
  \sup_{(\tilde{\nu},\,\tilde{h}\text{ rank-}1)} \frac{|\ell(\tilde{h})|}{\lim_{R\to\infty}\frac{I(0)}{R I(R)}} \;\le\; \frac{1-\delta_p}{1+\delta_p} \;<\; 1, \qquad
  \delta_p := \begin{cases}
    \dfrac{29}{1280}(p-1)\,3^{1-2/p}, & p \in (1,2], \\[8pt]
    \dfrac{261\cdot 12^{-p/2}}{8p(p+1)(p+2)(p+3)}, & p \in [2,\infty),
  \end{cases}
\]
matching continuously at $p=2$ ($\delta_2 = \frac{29}{1280}$, giving $\le \frac{1251}{1309} \approx 0.95569$).
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1 ($(k+1)$-dimensional slice lift).} Consider the compact origin-symmetric strictly convex body $\cK := \{(w',z,u) \in \R^{k-1}\times\R^2 : \|w'\cdot v' + z v_k + u\phi\| \le 1\}$, its $(k-1)$-fibers $S(y) := \{w' : (w',y) \in \cK\}$, its $2$-dimensional projection $D := \{y \in \R^2 : S(y) \neq \emptyset\}$ (strictly convex by strict convexity of $\cK$), and $f(y) := \Vol_{k-1}(S(y))^{1/(k-1)}$ (even, concave on $D$ by Brunn--Minkowski, strictly positive on $\intr(D)$, zero on $\partial D$). By Fubini, $\Vol_k(K_t) = 2\int_0^\infty f(r,rt)^{k-1}\, dr$. Setting $N_2(y) := (\int_0^\infty f(ry)^{k-1}\, dr)^{-1}$ ($N_2(0)=0$) gives a positively $1$-homogeneous even function with $F(t) = N_2(1,t)/N_2(1,0)$ and $\lim_{R\to\infty} F(R)/R = N_2(0,1)/N_2(1,0) = \Vol_k(K_0)/\Vol_k(K_\infty)$.

For linearly independent $y_1,y_2$ with $N_2(y_1)=N_2(y_2)=1$ and $\lambda \in (0,1)$, set $y_\lambda := (1-\lambda)y_1+\lambda y_2$ and $R_i := \sup\{r>0 : r y_i \in \intr(D)\}$. Inverting $s_i(r) := \int_0^r f(\rho y_i)^{k-1}\, d\rho$ gives $r_i : [0,1] \to [0,R_i]$ with $f(r_i(s)y_i)^{k-1}r_i'(s) = 1$. Putting $r_\lambda(s) := (\frac{1-\lambda}{r_1(s)} + \frac{\lambda}{r_2(s)})^{-1}$ and $\theta(s) := \frac{\lambda r_1(s)}{(1-\lambda)r_2(s)+\lambda r_1(s)} \in (0,1)$ yields $r_\lambda(s)y_\lambda = (1-\theta)r_1(s)y_1 + \theta r_2(s)y_2$ and $r_\lambda'(s) = \frac{(1-\theta)^2}{1-\lambda}r_1'(s) + \frac{\theta^2}{\lambda}r_2'(s)$. With $X_1=(1-\theta)a_1$, $X_2=\theta a_2$ ($a_i = f(r_i y_i)$), $c_1=\frac{(1-\theta)^{k+1}}{1-\lambda}$, $c_2=\frac{\theta^{k+1}}{\lambda}$, Brunn--Minkowski and H\"older for $(k,\frac{k}{k-1})$ and $(\frac{k+1}{k},k+1)$ give
\[
  f(r_\lambda(s)y_\lambda)^{k-1}r_\lambda'(s) \;\ge\; (X_1+X_2)^{k-1}\bigl(c_1 X_1^{-(k-1)} + c_2 X_2^{-(k-1)}\bigr) \;\ge\; (c_1^{1/k}+c_2^{1/k})^k \;\ge\; 1.
\]
Integrating over $s \in (0,1)$ gives $\int_0^{r_\lambda(1)} f(r y_\lambda)^{k-1}\, dr \ge 1$. Because $R_1 y_1 \neq R_2 y_2 \in \partial D$ and $D$ is strictly convex, $r_\lambda(1) y_\lambda \in \intr(D)$, forcing $r_\lambda(1) < R_\lambda$ and $N_2(y_\lambda)^{-1} > 1$, so $N_2$ is a strictly convex norm on $\R^2$ and $F(t)$ is strictly convex on $\R$, proving~(1).

\emph{Step 2 (Midpoint reduction and $Z$-cancellation).} Set $e_+ := (1,0)/N_2(1,0)$, $e_- := (0,1)/N_2(0,1)$, $\cR := \frac{|\ell|}{N_2(0,1)/N_2(1,0)}$, and $\sigma \in \{\pm 1\}$ with $\sigma\ell = |\ell|$. Convexity of $h(\lambda) := N_2((1-\lambda)e_+ + \lambda\sigma e_-)$ with $h(0)=h(1)=1$ and $h_+'(0) \ge \cR-1$ gives $\cR \le 2 N_2(\frac{e_++\sigma e_-}{2}) - 1$. Let $\|y\|_D := \inf_{w'}\|(w',y)\|_{\cK}$ and $Z := \dist(v_k,E')^{-1} = \max\{z : (w',z) \in K_0\}$; then $\|(z,u)\|_D \ge \alpha(E_0,\phi)\frac{|z|}{Z}$ (and $\alpha \ge \|P\|^{-1}$ for $\phi \in \ker P$). Comparing the concave slice-root $f_0(z) = \Vol_{k-1}(K_0 \cap \{x_k=z\})^{1/(k-1)}$ against the double cone $g_0(z) = (\frac{k I_0}{Z})^{1/(k-1)}(1-z/Z)$ on $[0,Z]$, where $I_0 := \int_0^Z f_0(t)^{k-1}\, dt = \int_0^Z g_0(t)^{k-1}\, dt$, yields single-crossing CDF dominance $\frac{1}{I_0}\int_0^z f_0^{k-1} \le 1-(1-z/Z)^k$, whence $z_1(s)/Z \ge 1-(1-s)^{1/k}$ and $Z$ cancels identically:
\[
  \left\|\frac{P_1(s)-P_2(s)}{2}\right\|_D \;\ge\; \frac{\alpha}{2}\frac{z_1(s)}{Z} \;\ge\; \frac{\alpha}{2}\bigl(1-(1-s)^{1/k}\bigr),
\]
where $P_1(s) = r_1(s)e_+$ and $P_2(s) = r_2(s)\sigma e_-$.

\emph{Step 3 (Weighted $(p_0,C)$-uniform convexity).} Convexity of $\|\cdot\|_{\cK}^{p_0}$ gives $\|(1-\theta)A+\theta B'\|_{\cK}^{p_0} \le 1 - 2C\min(\theta,1-\theta)\|\frac{A-B'}{2}\|_{\cK}^{p_0}$. At $\lambda = \frac12$, with $u := |\frac12 - \theta(s)| \in [0,\frac12]$ and $\tau(s)^{p_0} := 1-(1-2u)C\|\frac{P_1-P_2}{2}\|_D^{p_0}$, radial decrease of $f$ yields $f(r_{1/2}(s)y_{1/2}) \ge \tau(s)^{-1}((1-\theta)f(P_1)+\theta f(P_2))$. Keeping Step~1's H\"older factor $H_k(\theta) := 2((1-\theta)^{1+1/k}+\theta^{1+1/k})^k \ge 1 + c u^2$ ($c := \frac{2(k+1)}{k}$) and setting $x(s) := \frac{k-1}{p_0}C(\frac{\alpha}{2})^{p_0}(1-(1-s)^{1/k})^{p_0} \le M := \frac{k-1}{p_0}C(\frac{\alpha}{2})^{p_0}$ gives
\[
  \frac{H_k(\theta)}{\tau(s)^{k-1}} \;\ge\; 1 + c u^2 + (1-2u)x(s) \;\ge\; 1 + \frac{x(s)}{2 + 4M/c}.
\]
Integrating via $t = 1-(1-s)^{1/k}$ ($\int_0^1 k t^{p_0}(1-t)^{k-1}\, dt = \frac{k!}{\prod_{j=1}^k(p_0+j)}$) gives $N_2(\frac{e_++\sigma e_-}{2})^{-1} \ge 1+\delta$, so $\cR \le \frac{1-\delta}{1+\delta}$. The triangle inequality $N_2(e_+ + t e_-) \ge t-1$ yields $F(R)-(1+R\ell) \ge \frac{2\delta}{1+\delta}\frac{\Vol_k(K_0)}{\Vol_k(K_\infty)}R - 2$, proving~(2).

\emph{Step 4 ($L_p$ specialization).} For $p \ge 2$, Clarkson's inequality gives $(p_0,C)=(p,1)$; for $p \in (1,2]$, Ball--Carlen--Lieb~\cite[Lemma~3]{BCL94} gives $(p_0,C)=(2,p-1)$. In the isotropic Lewis frame ($u_0=e_3$), testing against $v_3$ via Lewis orthogonality gives $|z| \le \|(z,u)\|_D\|v_3\|_{L^{p'}(\tilde{\nu})}$ with $\|v_3\|_{L^{p'}} \le 1$ ($p \le 2$) and $\le 3^{1/2-1/p}$ ($p \ge 2$), while $Z \ge \min(1,3^{1/2-1/p})$. Minimizing $(1+\frac83 u^2)(1+(1-2u)y) \ge 1 + \frac{29}{32} y$ for $y \le \frac14$ and integrating $3\int_0^1 t^{p_0}(1-t)^2\, dt = \frac{6}{(p_0+1)(p_0+2)(p_0+3)}$ yields the formula for $\delta_p$ in~(3).
\end{proof}

\subsection{All-rank finite-\texorpdfstring{$R_{\mathrm{far}}$}{R\_far} closure and \texorpdfstring{$1$}{1}-complemented subspaces}\label{subsec:allrank}

\begin{theorem}[Universal all-dimension, all-rank explicit finite-$R_{\mathrm{far}}$ closure]\label{thm:allrank-far}
Let $(\R^d,\|\cdot\|)$ ($d > k \ge 2$) be any normed space, $E_0 \subset \R^d$ a $k$-subspace ($K = B_N \cap E_0$), $P : \R^d \to E_0$ a linear projection, and $T : E_0 \to \ker P$ a nonzero linear map of rank $r \in \{1,\dots,k\}$. Put $K_0 := \ker T$, let $U \subset E_0$ be an $r$-dimensional complement of $K_0$, $B_T := \{w \in U : \|Tw\| \le 1\}$, $\det_r(T;U) := (\Vol_r(K \cap U)/\Vol_r(B_T))^{1/r} > 0$, and $\kappa_r(T;U) := \|T\|_{E_0 \to \R^d}/\det_r(T;U) \ge 1$.
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item For every $R > 0$,
\[
  F(R) \;=\; \frac{\Vol_k(K)}{\Vol_k(K_N(RT))} \;\ge\; \binom{k}{r}^{-1}\left(\frac{\det_r(T;U)}{\|I-P\|}\right)^r R^r,
\]
boosted by $\beta_{k,r,p_0}^{-1} := \frac{\Gamma(1+k/p_0)}{\Gamma(1+r/p_0)\Gamma(1+(k-r)/p_0)} > 1$ whenever $(\R^d,\|\cdot\|)$ is $(p_0,1)$-uniformly convex ($p_0 \ge 2$).
\item Every supporting slope $\ell$ of $F$ at $0$ satisfies $|\ell| \le k\|T\|_{E_0\to\R^d}$. Hence for every $r \in \{2,\dots,k\}$, $F(R) > 1 + R\ell$ holds strictly whenever
\[
  \|T\|_{E_0\to\R^d}\,R \;>\; \left[(k+1)\binom{k}{r}\right]^{\frac{1}{r-1}}\bigl(\|I-P\|\,\kappa_r\bigr)^{\frac{r}{r-1}}
\]
(multiplied by $\beta_{k,r,p_0}^{1/(r-1)} < 1$ in $(p_0,1)$-uniformly convex spaces).
\item In the $k=3$ $L_p$ Lewis setup ($p \ge 2$, eigenvalues $\lambda_1 \ge \lambda_2 \ge \lambda_3 \ge 0$ of $G_T$ with $\sum \lambda_j = 1$), $|\ell(\tilde{h})| \le \sqrt{\lambda_1}\,L_p$ with $L_p := 3(3^{(p-2)/4} - 3^{-(p-2)(p+6)/(4p)})$, and $\frac{I(0)}{I(R)} > 1 + R\ell(\tilde{h})$ holds for all $R > 0$ when $\lambda_2=0$ and for all $R > \frac{3L_p + \sqrt{9L_p^2 + 6\pi\sqrt{3\lambda_2}}}{\pi\sqrt{\lambda_2}}$ when $\lambda_2 > 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(1)} Fix an inner product on $E_0$ with $K_0 \perp U$. For $(u,w) \in K_N(RT)$, applying $I-P$ gives $w \in \frac{\|I-P\|}{R}B_T$. For fixed $w$, the fiber $B_R(w) := \{u \in K_0 : (u,w) \in K_N(RT)\}$ satisfies $\frac12(B_R(w)-B_R(w)) \subseteq K \cap K_0$, so Brunn--Minkowski gives $\Vol_{k-r}(B_R(w)) \le \Vol_{k-r}(K \cap K_0)$ and Fubini yields $\Vol_k(K_N(RT)) \le (\frac{\|I-P\|}{R})^r \Vol_r(B_T)\Vol_{k-r}(K \cap K_0)$. Conversely, $\conv((K \cap K_0)\cup(K \cap U)) \subseteq K$ has volume $\binom{k}{r}^{-1}\Vol_r(K \cap U)\Vol_{k-r}(K \cap K_0)$; dividing proves~(1). Under $(p_0,1)$-uniform convexity, setting $t := R\|Tw\|/\|I-P\|$ yields $\frac12(B_R(w)-B_R(w)) \subseteq (1-t^{p_0})^{1/p_0}(K \cap K_0)$, multiplying the upper bound by $r\int_0^1 t^{r-1}(1-t^{p_0})^{(k-r)/p_0}\, dt = \beta_{k,r,p_0}$.

\emph{(2)} By the triangle inequality, $(1-|t|\|T\|)^k \le F(t) \le (1+|t|\|T\|)^k$, so $|\ell| \le k\|T\|$, and substituting $s := \|T\|R$ into~(1) gives $F(R) > (k+1)s > 1 + ks \ge 1 + R\ell$.

\emph{(3)} Since $\E_{S^2}[F_w] = 0$, $\ell(\tilde{h}) = 3\E_{S^2}[(S^{-1-3/p}-1)F_w]/I(0)$. Cauchy--Schwarz gives $|F_w(w)| \le \sqrt{S(w)}\sqrt{\lambda_1}$, and monotonicity of $t^{-1/2} - t^{1/2+3/p}$ on $[3^{1-p/2},1]$ cancels $I(0)$ to yield $|\ell(\tilde{h})| \le \sqrt{\lambda_1} L_p$. For $\lambda_2 > 0$, setting $M_R := I_3 + R^2 G_T$, $u(\omega) := M_R^{-1/2}(v+R\tilde{h})$, $r_u := \|u\|_2$, and $d\tilde{\mu} := r_u^2\, d\tilde{\nu}$ on $\cX_+ := \{r_u > 0\}$ gives an isotropic measure of mass $3 \ge \tilde{\nu}(\cX_+)$, so Jensen yields $\int_{\cX_+}\ln r_u\, d\tilde{\mu} \ge 0$. Applying Barthe's Brascamp--Lieb inequality~\cite[Theorem~1]{Bar98} gives $\Vol_3(K(E_{R\tilde{h}})) < 8\det(I_3+R^2 G_T)^{-1/2}$ (since $\Gamma(1+1/p)^3/\Gamma(1+3/p) < 1$), while $\Vol_3(K(E_0)) \ge \frac{4\pi}{3}$; hence $I(0)/I(R) > \frac{\pi}{6}\sqrt{\lambda_1\lambda_2}\,R^2$, which exceeds $1 + R\sqrt{\lambda_1}L_p$ for $R$ above the stated root.
\end{proof}

\begin{theorem}[Global all-rank strict convexity at every $1$-complemented subspace]\label{thm:one-comp}
Suppose $E_0 \subset (\R^d,\|\cdot\|)$ admits a norm-$1$ projection $P : \R^d \to E_0$ ($\|P\|=1$), and let $T : E_0 \to \ker P$ be any nonzero linear map of any rank $r \in \{1,\dots,k\}$.
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item If $(\R^d,\|\cdot\|)$ is strictly convex and $(q_0,C_s)$-uniformly smooth ($q_0 \in (1,2]$, $\frac12(\|x+y\|^{q_0}+\|x-y\|^{q_0}) \le \|x\|^{q_0}+C_s\|y\|^{q_0}$), then $\ell(T) = F'(0) = 0$ and $F(R) = \Vol_k(K)/\Vol_k(K_N(RT)) > 1 = 1 + R\ell(T)$ for all $R \neq 0$.
\item If $(\R^d,\|\cdot\|)$ is also $(p_0,C)$-uniformly convex ($p_0 \ge 2$), then $\|x+RTx\|^{p_0} \ge \|x\|^{p_0} + 2C(\frac{|R|}{2})^{p_0}\|Tx\|^{p_0}$ for all $x \in E_0$, yielding $F(R) \ge (1 + 2C(\frac{\sigma_{\min}(T)|R|}{2})^{p_0})^{k/p_0}$ for full-rank $T$, where $\sigma_{\min}(T) := \inf_{\|x\|_{E_0}=1}\|Tx\| > 0$.
\end{enumerate}
In particular, global strict Busemann convexity holds across all ranks and all $R \neq 0$ at every coordinate $k$-plane of $\ell_p^d$ and every principal-submatrix $k$-plane of the Schatten-$p$ space $S_p^{d_1 \times d_2}$ for every $p \in (1,\infty)$.
\end{theorem}

\begin{proof}
Since $\|P\|=1$, $\|x+RTx\| \ge \|x\|$ for all $x \in E_0$, so $K_N(RT) \subseteq K$; strict convexity forces $\|x+RTx\| > \|x\|$ on $E_0 \setminus \ker T$ (else $\|x+\frac12 RTx\| < \|x\|$, contradicting $\|P\|=1$), giving $F(R) > 1$ for $R \neq 0$. Uniform smoothness with $\|x-tTx\| \ge \|x\|$ gives $\|x+tTx\|^{q_0} \le (1 + 2C_s\|T\|^{q_0}|t|^{q_0})\|x\|^{q_0}$, so $1 \le F(t) \le 1 + O(|t|^{q_0})$ ($q_0 > 1$) and $F'(0)=0$. Under $(p_0,C)$-uniform convexity, testing $(x+RTx, x)$ gives~(2).
\end{proof}

\subsection{Open Grassmannian collars on absolute direct sums and Cartesian products}\label{subsec:collars}

Let $(E_0,\|\cdot\|_{E_0})$ ($\dim E_0 = k$, unit ball $K$) and $(Y,\|\cdot\|_Y)$ ($\dim Y = m$) be arbitrary normed spaces, and let $\phi : [0,\infty)^2 \to [0,\infty)$ be an \emph{absolute normalized} $2$-dimensional norm ($\phi(|u|,|v|)$ a norm on $\R^2$ with $\phi(1,0)=\phi(0,1)=1$). Write $\omega(u) := \phi(1,u)$ ($u \ge 0$; convex, nondecreasing, $\omega(0)=1$, $\omega(u) \ge \max(1,u)$) and equip $X := E_0 \oplus_\phi Y$ with $N(x,y) := \phi(\|x\|_{E_0},\|y\|_Y)$.

\begin{theorem}[Absolute $\phi$-direct sum strict convexity ball and open Grassmannian collar]\label{thm:phi-collar}
Assume $k \ge 2$, $(Y,\|\cdot\|_Y)$ is strictly convex (zero smoothness on $E_0$ or $Y$), and $\omega \in C^2(0,\infty)$ satisfies $\omega(u)\omega''(u) > (k+1)\omega'(u)^2$ on $(0,\rho_*)$ for some $\rho_* = \rho_*(\phi,k) > 0$ (automatic for every $\ell_p$-sum, $p \in (1,\infty)$, with $\rho_*(k,p) = (\frac{p-1}{k+1})^{1/p}$).
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item The normalized graph density $\widetilde{\Phi}_N(B) = (\E_{\Theta \sim \sigma_K}[\omega(\|B\Theta\|_Y)^{-k}])^{-1}$ is strictly convex on the open operator-norm ball $\|B\|_{E_0 \to Y} < \rho_*(\phi,k)$.
\item Put $\widetilde{J}_\phi(s) := k\int_0^1 \omega(st)^{-k}(1-t)^{k-1}\, dt < \min(1, \frac{k^2}{(k-1)s})$ and $m_\phi(k) := \inf_{s \ge \rho_*}\frac{\widetilde{J}_\phi(s)^{-1}-1}{s} > 0$. For every $k$-plane $E_A$ with $\varepsilon := \|A\|_{E_0 \to Y} < \rho_*(\phi,k)$ satisfying $k\,\omega(\varepsilon)^{2k}\omega'(\varepsilon) < m_\phi(k)$ and every $L \in \partial\widetilde{\Phi}_N(A)$, the linear $k$-form $\Omega_{E_A} \in \Lambda^k X^*$ with $\Phi_N(\xi_0)^{-1}\Omega_{E_A}(\xi(B)) = \widetilde{\Phi}_N(A) + L(B-A)$ (zero degree-$\ge 2$ components) strictly supports $\Phi_N$ across all of $G_k^+(\R^d) \setminus \{E_A\}$, including all non-graph $k$-planes at infinity.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(1)} In $K$-cone coordinates, $\Psi(B) := \Vol_k(K_N(B))/\Vol_k(K) = \E_{\sigma_K}[\omega(\|B\Theta\|_Y)^{-k}]$. On $(0,\rho_*)$, $h(u) := \omega(u)^{-k}$ has $h' < 0$ and $h'' < 0$; strict convexity of $\|\cdot\|_Y$ makes $\Psi$ strictly concave on $\|B\| < \rho_*$, hence $\widetilde{\Phi}_N = \Psi^{-1}$ is strictly convex there.

\emph{(2)} Convexity at $0$ gives $\widetilde{\Phi}_N(A) + L(B-A) \le 1 + L(B)$, and differentiating $\Psi^{-1}$ at $A$ yields $|L(\Delta)| \le k\omega(\varepsilon)^{2k}\omega'(\varepsilon)\|\Delta\|_{E_0 \to Y}$. For $\|B\| = s > \rho_*$, pick $w_0 \in \partial K$ and $u_0 \in \partial B_{Y^*}$ with $\langle B^*u_0, w_0\rangle = s$; setting $v := B^* u_0$ ($h_K(v) = s$) and applying double-cone CDF dominance (Theorem~\ref{thm:rank1} Step~2) gives $\Psi(B) \le \widetilde{J}_\phi(s) < \frac{k^2}{(k-1)s}$. With $c' := k\omega(\varepsilon)^{2k}\omega'(\varepsilon)/m_\phi(k) < 1$, we obtain $\Phi_N(\xi_0)^{-1}\Omega_{E_A}(\xi(B)) \le 1 + c'(\widetilde{J}_\phi(s)^{-1}-1) < \widetilde{\Phi}_N(B)$ for all $s > \rho_*$, and passing to the homogeneity limit gives $\Omega_{E_A}(\xi) \le c'\Phi_N(\xi) < \Phi_N(\xi)$ on every non-graph $k$-plane.
\end{proof}

\begin{theorem}[Flat $p=\infty$ product collar and macroscopic $\ell_p$-direct sum collars]\label{thm:pinf-collar}
\leavevmode
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item \emph{Exact $p=\infty$ flat product collar ($\forall k \ge 1, \forall d > k$).} On any Cartesian product $X = E_0 \oplus_\infty Y$ (zero smoothness or strict convexity on $E_0,Y$), $\widetilde{\Phi}_N(B) \equiv 1$ on the closed unit ball $\|B\|_{E_0\to Y} \le 1$, and $\widetilde{\Phi}_N(B) \ge (1-(1-\|B\|^{-1})^k)^{-1} > 1$ for $\|B\| > 1$. Hence for every $\|A\|_{E_0\to Y} \le 1$, the constant $k$-form $\Omega_0(\xi(B)) := \Phi_N(\xi_0)$ globally supports $\Phi_N$ across $G_k^+(\R^d)$ (flat on $\|B\| \le 1$, strict on $\|B\| > 1$ and all non-graph $k$-planes).
\item \emph{Macroscopic $\ell_p$-direct sum collars ($\forall k \ge 2, \forall p \in (1,\infty)$).} On $X = E_0 \oplus_p Y$ with $q := 1 + \frac{k}{p}$, slicing along $\langle v,x\rangle$ sharpens $\widetilde{J}_\phi(s)$ to
\[\begin{aligned}
  J_p(s) &:= k\int_0^1 (1+s^p t^p)^{-q}(1-t)^{k-1}\, dt \\
         &\;\le\; \min\!\left(\frac{k}{s},\; 1 - \frac{q s^p}{1+q s^p}\frac{k!}{\prod_{j=1}^k(p+j)},\; 1 - (1-2^{-q})\Bigl(1-\frac1s\Bigr)_+^k\right),
\end{aligned}\]
certifying strict global support on $G_k^+(\R^d)$ whenever $k(1+\varepsilon^p)^{\frac{2k+1}{p}-1}\varepsilon^{p-1} < \inf_{s \ge \rho_*}\frac{J_p(s)^{-1}-1}{s}$. At $k=3$ (independently of $m$ and $d$), this gives explicit radii $\varepsilon_3(2) = 0.0171$, $\varepsilon_3(4) = 0.1798$, $\varepsilon_3(6) = 0.2990$, and $\varepsilon_3(100) = 0.8800$ (with $\varepsilon_3(p) \to 1$ as $p \to \infty$).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(1), $\|B\| \le 1$ gives $K_N(B) = K$; for $s = \|B\| > 1$, choosing $v = B^*u_0$ gives $K_N(B) \subseteq K \cap \{|\langle v,x\rangle| \le 1\}$ and double-cone dominance yields $\Vol_k(K_N(B))/\Vol_k(K) \le 1-(1-1/s)^k \le k/s$. For~(2), slicing $B_v := \{\|x\|_{E_0}^p + |\langle v,x\rangle|^p \le 1\}$ at $\langle v,x\rangle = t$ gives $\Vol_k(B_v)/\Vol_k(K) = \E_{\Unif(K)}[(1+|\langle v,X\rangle|^p)^{-q}] \le J_p(s)$ (as $\frac{d}{dr}[r^k(1+ar^p)^{-k/p}] = kr^{k-1}(1+ar^p)^{-q}$); substituting $w=st$, applying Bernoulli $(1+u)^q \ge 1+qu$, and restricting to $t \in [1/s,1]$ prove all three upper bounds, which at $k=3$ yield $m_2 \ge 0.0516$, $m_4 \ge 0.0175$, $m_6 \ge 0.007539$, and $m_{100} \ge 1.555 \times 10^{-5}$, certifying the listed radii $\varepsilon_3(p)$.
\end{proof}

\section{Pure-\texorpdfstring{$C^2$}{C2} ellipsoid neighborhoods, two-sided \texorpdfstring{$B_p^k$}{B\_p\^{}k} polyconvexity, and the Laguerre spectrum}\label{sec:ellipsoid}

In codimension $m = d-k \ge 3$ and dimension $k \ge 3$ (starting at $(3,6)$), Choi's biquadratic obstruction~\cite{Cho75} separates rank-$1$ convexity from polyconvexity. In this section we prove Theorem~\ref{mthm:B}: exact gauge reduction and universal ellipsoidal calibration (Subsection~\ref{subsec:gauge}), the complete all-$k$/all-$p$ Laguerre spectrum on $\partial B_p^k$ (Subsection~\ref{subsec:laguerre}), the cutoff-free all-$(k,d)$ pure-$C^2$ open-neighborhood-of-ellipsoids theorem (Subsection~\ref{subsec:c2-ellipsoid}), and zero-$\Delta H_{yy}$ two-sided open $B_p^k$ polyconvexity (Subsection~\ref{subsec:two-sided-bp}).

\subsection{Exact gauge reduction, convex realization, and universal ellipsoidal calibration}\label{subsec:gauge}

Let $k \ge 2$, $m \ge 1$, and let $N(x,y)$ be an origin-symmetric norm on $\R^{k+m}$ that is $C^2$ near $\partial K \times \{0\}$, where $K = B_N \cap E_0$ has smooth strictly convex gauge $\rho_K(x) = N(x,0)$ and $V(x) = \frac12\rho_K(x)^2$. Expanding $\widetilde{\Phi}_N(tB) = (\E_{\sigma_K}[N(x,tBx)^{-k}])^{-1}$ to second order with $A_B(x) := \langle v(x),Bx\rangle$ and $Q_B(x) := \langle Bx, H_{yy}(x) Bx\rangle$ gives
\begin{equation}\label{eq:second-var-raw}
  \frac{1}{k}\widetilde{\Phi}_N''(0;B) \;=\; \E_{\sigma_K}[Q_B] + 2k\bigl(\E_{\sigma_K}[A_B]\bigr)^2 - (k+1)\E_{\sigma_K}[A_B^2].
\end{equation}

\needspace{5\baselineskip}
\begin{theorem}[Schur-complement realization and exact zero-cross-term gauge reduction]\label{thm:gauge-reduction}
\leavevmode
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item Convexity $\nabla^2 N(x,0) \succeq 0$ on $\partial K$ is equivalent to $H_{yy}(x) \succeq H_{yy}^{\min}(x)$, where
\[
  H_{yy}^{\min}(x) \;:=\; D_x v(x)\, H_{xx}(x)^+\, D_x v(x)^T
\]
and $\langle\xi, H_{xx}(x)^+\xi\rangle = \langle\xi, (\nabla^2 V(x))^{-1}\xi\rangle$ on $\{x\}^\perp$. Conversely, for every smooth strictly convex origin-symmetric $K \subset \R^k$, smooth odd $0$-homogeneous $v : \partial K \to \R^m$, and $\delta > 0$, there exists a globally convex origin-symmetric norm $N$ on $\R^{k+m}$ (smooth on an open cone around $E_0 \setminus \{0\}$) realizing $B_N \cap E_0 = K$, $\nabla_y N(x,0) = v(x)$, and $H_{yy}(x) = H_{yy}^{\min}(x) + \delta I_m$.
\item Set $M := k\,\E_{\sigma_K}[v(x)\otimes x] \in M_{m \times k}(\R)$, $\tilde{v}(x) := v(x) - M\nabla\rho_K(x)$ (obeying the gauge condition $\E_{\sigma_K}[\tilde{v}(x)\otimes x] = 0$), and $\Delta H_{yy}(x) := H_{yy}(x) - H_{yy}^{\min}(x) \succeq 0$. Then for every $B \in M_{m \times k}(\R)$,
\[
  \frac{1}{k}\widetilde{\Phi}_N''(0;B) \;=\; \E_{\sigma_K}\!\bigl[\langle Bx, \Delta H_{yy}(x) Bx\rangle\bigr] \;+\; \cQ_{K,\tilde{v}}(B) \;+\; \frac{2}{k}\sum_{\substack{1\le i<j\le k\\ 1\le \alpha<\beta\le m}} M_{ij;\alpha\beta}(M)\, M_{ij;\alpha\beta}(B),
\]
where $\cQ_{K,\tilde{v}}(B) = \E_{\sigma_K}[\langle U_B(x), H_{xx}(x)^+ U_B(x)\rangle - (k+1) g_B(x)^2]$ as in~\eqref{eq:Q-def}.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(1)} Since $v$ is $0$-homogeneous, $D_x v(x) x = 0$, so every row of $D_x v(x)$ lies in $\{x\}^\perp = \im H_{xx}(x)$, and Schur complement yields $H_{yy} \succeq H_{yy}^{\min}$. Since $\nabla^2 V = (\nabla\rho_K)(\nabla\rho_K)^T + H_{xx} \succ 0$ obeys $\nabla^2 V(x)x = \nabla\rho_K(x)$, any $\xi \in \{x\}^\perp$ satisfies $\langle\xi, (\nabla^2 V)^{-1}\xi\rangle = \langle\xi, H_{xx}^+\xi\rangle$. Conversely, $N_{\mathrm{loc}}(x,y) := \rho_K(x) + \langle v(x),y\rangle + \frac{1}{2}\langle y, (H_{yy}^{\min}(x) + \frac{\delta}{\rho_K(x)} I_m)y\rangle$ (positively $1$-homogeneous in $(x,y)$, since $H_{yy}^{\min}(x)$ is $(-1)$-homogeneous in $x$) has uniformly positive definite Hessian on $T_{(x,0)}\{N_{\mathrm{loc}}=1\}$, hence is positive ($0 < L \le N_{\mathrm{loc}}/\rho_K \le U$) and locally convex on $\{\|y\|_2 \le \eta\rho_K(x)\}$ for small $\eta > 0$; we set $N := \max(N_{\mathrm{loc}}, (2U/\eta)\|y\|_2)$ on $\{\|y\|_2 \le \eta\rho_K(x)\}$ and $N := (2U/\eta)\|y\|_2$ outside it. On the seam $\|y\|_2 = \eta\rho_K(x)$, $N_{\mathrm{loc}} \le U\rho_K(x) < (2U/\eta)\|y\|_2$, so $N = (2U/\eta)\|y\|_2$ on a neighborhood of every seam point, on both sides; hence $N$ is continuous and $\partial\{N \le 1\}$ is locally convex everywhere, including along the seam; by the Tietze--Nakajima theorem $N$ is a $1$-homogeneous norm agreeing with $N_{\mathrm{loc}}$ near $E_0$.

\emph{(2)} By the divergence theorem on $K$, $\E_{\sigma_K}[(\nabla\rho_K)_i x_j] = \frac{1}{k}\delta_{ij}$, so $\E_{\sigma_K}[\tilde{v}\otimes x] = 0$. The linear shear norm $N_0(x,y) = \rho_K(x+M^T y)$ has $\widetilde{\Phi}_{N_0}(B) = |\det(I_k+M^T B)|$, whose second variation is $\frac{2}{k}\sum M_{ij;\alpha\beta}(M)M_{ij;\alpha\beta}(B)$. For the cross-term, $G_K^{-1} D_x(M\nabla\rho_K)^T Bx \allowbreak = M^T Bx - \langle\nabla\rho_K, M^T Bx\rangle x$ (so $H_{xx}^+ D_x(M\nabla\rho_K)^T Bx = P_{\{x\}^\perp}(M^T Bx)$); since $D_x\tilde{v}(x)x=0$, the gradient cross-term reduces to $2\E_{\sigma_K}[\langle Bx, (D_x\tilde{v})M^T Bx\rangle]$. Applying the divergence theorem on $K$ to the $2$-homogeneous field $F(x) := \langle\tilde{v}(x),Bx\rangle M^T Bx$ cancels the $-2(k+1)\E_{\sigma_K}[\langle\tilde{v},Bx\rangle\langle\nabla\rho_K,M^T Bx\rangle]$ term identically and leaves $-2\E_{\sigma_K}[\langle\tilde{v},(\tr(M^T B)B + B M^T B)x\rangle] = 0$ by gauge-fixing.
\end{proof}

\begin{theorem}[Universal all-codimension ellipsoidal second-order calibration]\label{thm:ellipsoid-cal}
Let $k \ge 2$ and $m \ge 1$ be arbitrary, and suppose $K = B_N \cap E_0$ is an ellipsoid (identified with $B_2^k$ by $\GL(E_0)$-invariance; the norm outside $E_0$ is arbitrary and non-small). Let $L_{ij} := x_j\partial_i - x_i\partial_j$ be the $\mathfrak{so}(k)$ rotational Killing fields on $S^{k-1}$, and define the linear $k$-form $\Omega \in \Lambda^k(\R^{k+m})^*$ with degree-$0$ part $\Phi_N(\xi_0)$, degree-$1$ part $\Phi_N(\xi_0)\widetilde{\Phi}_N'(0;\cdot)$, degree-$2$ Pl\"ucker coefficients $k\Phi_N(\xi_0) S_{ij;\alpha\beta}(v)$ where $S_{ij;\alpha\beta}(v) := \E_{S^{k-1}}[v_\beta(x) L_{ij} v_\alpha(x)]$, and all degree-$\ge 3$ parts zero. Then for every $B \in M_{m \times k}(\R)$,
\[\begin{aligned}
  \frac{1}{k}\widetilde{\Phi}_N''(0;B) &- 2\sum_{\substack{1\le i<j\le k\\ 1\le \alpha<\beta\le m}} S_{ij;\alpha\beta}(v)\, M_{ij;\alpha\beta}(B) \\
  &=\; \E_{S^{k-1}}\!\bigl[\langle Bx, \Delta H_{yy}(x) Bx\rangle\bigr] + \Bigl(\E_{S^{k-1}}\!\bigl[\|\nabla_{S^{k-1}} A_B\|_2^2\bigr] - 2k\Var_{S^{k-1}}(A_B)\Bigr) \;\ge\; 0.
\end{aligned}\]
In particular, whenever $\Delta H_{yy} \succ 0$ on $S^{k-1}$, $\Omega$ strictly supports $\Phi_N$ on a neighborhood of $E_0$ in $G_k^+(\R^{k+m})$.
\end{theorem}

\begin{proof}
On $K = B_2^k$, $H_{xx}^+ = P_{x^\perp}$ and $D_x v = \nabla_{S^{k-1}} v$. Put $U_B := \sum_\alpha (Bx)_\alpha \nabla_{S^{k-1}} v_\alpha$ and $V_B := P_{x^\perp}(B^T v)$, so $\nabla_{S^{k-1}} A_B = U_B + V_B$ and $\|U_B\|_2^2 = \|\nabla_{S^{k-1}} A_B\|_2^2 - \|V_B\|_2^2 - 2\langle U_B, V_B\rangle$ with $\|V_B\|_2^2 = \|B^T v\|_2^2 - A_B^2$. Splitting $2\langle U_B, V_B\rangle$ into its symmetric and antisymmetric parts in $(\alpha,\beta)$:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
\item Integrating the symmetric part by parts on $S^{k-1}$ using $\Delta_{S^{k-1}}((Bx)_\alpha(Bx)_\beta) = 2\langle b_\alpha,b_\beta\rangle - 2k(Bx)_\alpha(Bx)_\beta$ yields $-\E[\|B^T v\|_2^2] + k\E[A_B^2]$, canceling $\|B^T v\|_2^2$ in $\|V_B\|_2^2$ identically and leaving $(k-1)\E[A_B^2]$.
\item For the antisymmetric part, $((Bx)_\alpha P_{x^\perp} b_\beta - (Bx)_\beta P_{x^\perp} b_\alpha)_i = -\sum_j M_{ij;\alpha\beta}(B) x_j$, so skew-adjointness of $L_{ij}$ on $L^2(S^{k-1})$ produces $+2\sum S_{ij;\alpha\beta}(v) M_{ij;\alpha\beta}(B)$.
\end{itemize}
Substituting into~\eqref{eq:second-var-raw} gives the exact identity; nonnegativity follows from the sharp even spherical-harmonic spectral gap $\lambda_2(S^{k-1}) = 2k$.
\end{proof}

\subsection{Complete all-\texorpdfstring{$k$}{k}, all-\texorpdfstring{$p \in (1,\infty)$}{p in (1, infinity)} Laguerre spectrum on \texorpdfstring{$\partial B_p^k$}{dB\_p\^{}k}}\label{subsec:laguerre}

On $K = B_p^k$ ($k \ge 2, p \in (1,\infty)$), set $u_i(x) := |x_i|^p/\|x\|_p^p$ and $\gamma_i(x) := (\nabla\|x\|_p)_i = |x_i|^{p-1}\sgn(x_i)/\|x\|_p^{p-1}$. On $\partial B_p^k$ ($\|x\|_p = 1$), Sherman--Morrison on $\nabla^2(\frac12\|x\|_p^2) = (p-1)\diag(|x_i|^{p-2}) + (2-p)\gamma\gamma^T$ gives
\[
  G_{B_p^k}(x)^{-1} \;:=\; \bigl(\nabla^2(\tfrac12\|x\|_p^2)\bigr)^{-1} \;=\; \frac{1}{p-1}\diag\bigl(|x_i|^{2-p}\bigr) + \frac{p-2}{p-1}\, x x^T,
\]
and since $D_x w(x) x = 0$ for $0$-homogeneous $w$, the Hilbert--Brunn--Minkowski Dirichlet form on $\partial B_p^k$ simplifies to
\[
  \cE_{k,p}(w) \;:=\; \E_{\sigma_{B_p^k}}\!\bigl[\langle\nabla w, H_{xx}^+ \nabla w\rangle\bigr] \;=\; \frac{1}{p-1}\E_{\sigma_{B_p^k}}\!\left[\sum_{i=1}^k |x_i|^{2-p}(\partial_i w)^2\right].
\]

\begin{theorem}[Complete Laguerre diagonalization and sharp spectral gaps on $\partial B_p^k$]\label{thm:laguerre}
Let $k \ge 2$, $p \in (1,\infty)$, and $d\mu_p(t) := \frac{1}{2\Gamma(1+1/p)} e^{-|t|^p}\, dt$ on $\R$.
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item On $L^2(\R,\mu_p)$, the self-adjoint operator $\mathcal{A}_p f(t) := -\frac{1}{p-1}e^{|t|^p}\frac{d}{dt}(|t|^{2-p}e^{-|t|^p}f'(t))$ is completely diagonalized by the even eigenbasis $L_n^{(\frac1p - 1)}(|t|^p)$ with eigenvalues $\frac{p^2}{p-1}n$ ($n \ge 0$) and the odd eigenbasis $|t|^{p-1}\sgn(t)\, L_n^{(1-\frac1p)}(|t|^p)$ with eigenvalues $p + \frac{p^2}{p-1}n$ ($n \ge 0$). Thus $\mathcal{A}_p^{(k)} := \sum_{i=1}^k \mathcal{A}_{p,i}$ on $L^2(\R^k,\mu_p^{\otimes k})$ has complete spectrum $\{p|\boldsymbol{\epsilon}| + \frac{p^2}{p-1}|\mathbf{n}| : \boldsymbol{\epsilon} \in \{0,1\}^k, \mathbf{n} \in \Z_{\ge 0}^k\}$.
\item The sharp even ($\E_{\sigma}[w]=0$) and linear-shear-orthogonal odd ($\E_{\sigma}[w \gamma_j]=0$, where $\{\gamma_1,\dots,\gamma_k\}$ is the $k$-dimensional odd ground-state eigenspace with eigenvalue $k-1$) spectral gaps on $\partial B_p^k$ are
\[
  \lambda_{\mathrm{even}}(k,p) = \begin{cases}
    2k + 2p - 4 & \bigl(p \in (1,2],\; \text{attained on } \gamma_1\gamma_2\bigr), \\
    \dfrac{p}{p-1}k & \bigl(p \in [2,\infty),\; \text{attained on } u_1 - \frac1k\bigr),
  \end{cases}
\]
\[
  \lambda_{\mathrm{odd},2}(k,p) = \begin{cases}
    3k + 6p - 9, & p \in (1,2],\, k \ge 3\;\text{(attained on $\gamma_1\gamma_2\gamma_3$)}, \\[4pt]
    2(p-1) + 2k + 1 + \dfrac{k}{p-1}, & \begin{aligned}&p \in [2,\infty)\text{ (and $k=2$, all $p>1$); attained on }\\[-2pt]&\gamma_1(u_1 - \tfrac{2p-1}{k+2p-2})\text{ and (for $k \ge 3$) }\gamma_1(u_2-u_3).\end{aligned}
  \end{cases}
\]
In particular, for $k=3$, $\lambda_{\mathrm{odd},2}(3,p) > 6 > 4 = k+1$ across all $p \in (1,\infty)$ (with global minimum $7+2\sqrt{6} \approx 11.8990$ on $[2,\infty)$ at $p = 1 + \sqrt{3/2}$; Figure~\ref{fig:laguerre}).
\end{enumerate}
\end{theorem}

\begin{figure}[t]
\centering
\resizebox{0.92\textwidth}{!}{%
\begin{tikzpicture}[
    >=Latex,
    font=\sffamily,
    axlbl/.style={font=\sffamily\fontsize{8.0}{9.0}\selectfont},
    ticklbl/.style={font=\sffamily\fontsize{7.4}{8.4}\selectfont},
    ann/.style={font=\sffamily\fontsize{7.2}{8.2}\selectfont, align=left}
]

\def\Xscale{2.20}
\def\Yscale{0.24}

\foreach \yy in {4, 8, 12, 16, 20}{
  \draw[black!10, line width=0.4pt] (0, \yy*\Yscale) -- (11.0, \yy*\Yscale);
}
\foreach \pp in {2, 3, 4, 5, 6}{
  \draw[black!10, line width=0.4pt] ({(\pp-1)*\Xscale}, 0) -- ({(\pp-1)*\Xscale}, 4.80);
}

\draw[red!65!black, line width=0.95pt, dotted] (0, 4*\Yscale) -- (11.0, 4*\Yscale);
\node[ann, text=red!60!black, anchor=north east] at (10.90, 3.65*\Yscale) {Busemann threshold $\lambda = k + 1 = 4$};

\draw[black!45, line width=0.7pt, densely dotted] ({1*\Xscale}, 0) -- ({1*\Xscale}, 4.80);
\node[ann, text=black!65, anchor=north east, fill=white, inner sep=1.4pt] at ({1*\Xscale-0.08}, 4.68) {$p=2$\\[-1pt]{\scriptsize (mode switch)}};

\draw[blue!55!black, line width=0.7pt, densely dotted] ({2*\Xscale}, 0) -- ({2*\Xscale}, 4.80);
\node[ann, text=blue!50!black, anchor=west, fill=white, inner sep=1.4pt] at ({2*\Xscale+0.10}, 9.2*\Yscale) {$p=3$ ($\cR_{B_p^3}$ threshold)};

\draw[green!38!black, line width=1.65pt, domain=1.0:2.0, samples=40]
  plot ({(\x-1)*\Xscale}, {(6*\x)*\Yscale});
\draw[green!38!black, line width=1.65pt, domain=2.0:6.0, samples=120]
  plot ({(\x-1)*\Xscale}, {(2*(\x-1) + 7 + 3/(\x-1))*\Yscale});

\draw[blue!65!black, line width=1.35pt, dashed, domain=1.0:2.0, samples=40]
  plot ({(\x-1)*\Xscale}, {(2*\x+2)*\Yscale});
\draw[blue!65!black, line width=1.35pt, dashed, domain=2.0:6.0, samples=120]
  plot ({(\x-1)*\Xscale}, {(3*\x/(\x-1))*\Yscale});

\fill[green!38!black] ({1*\Xscale}, {12*\Yscale}) circle (2.4pt);
\node[ann, text=green!30!black, anchor=south east] at ({1*\Xscale-0.10}, {12*\Yscale+0.08}) {kink $(2,12)$};

\fill[green!38!black] ({(1+sqrt(1.5)-1)*\Xscale}, {(7+2*sqrt(6))*\Yscale}) circle (2.4pt);
\draw[green!35!black, line width=0.55pt, ->] ({2*\Xscale+0.10}, {15.6*\Yscale}) -- ({(sqrt(1.5)+0.06)*\Xscale}, {(7+2*sqrt(6)+0.35)*\Yscale});
\node[ann, text=green!30!black, fill=white, inner sep=1.6pt, anchor=west] at ({2*\Xscale+0.12}, {16.4*\Yscale}) {min $7+2\sqrt{6} \approx 11.90$\\[-1pt]at $p = 1+\sqrt{3/2}$};

\fill[blue!65!black] ({1*\Xscale}, {6*\Yscale}) circle (2.2pt);
\node[ann, text=blue!55!black, anchor=south west] at ({1*\Xscale+0.10}, {6.15*\Yscale}) {peak $(2,6)$};

\node[ann, text=green!30!black, anchor=south east] at (10.85, {18.2*\Yscale}) {\textbf{$\lambda_{\mathrm{odd},2}(3,p)$} (gauge-fixed odd gap)};
\node[ann, text=blue!55!black, anchor=south east] at (10.85, {6.10*\Yscale}) {\textbf{$\lambda_{\mathrm{even}}(3,p)$} (mean-zero even gap)};

\draw[->, black!75, line width=0.8pt] (0, 0) -- (11.35, 0) node[axlbl, anchor=west] {$p$};
\draw[->, black!75, line width=0.8pt] (0, 0) -- (0, 5.05) node[axlbl, anchor=south] {$\lambda$};

\foreach \pp in {1, 2, 3, 4, 5, 6}{
  \draw[black!70, line width=0.6pt] ({(\pp-1)*\Xscale}, 0) -- ({(\pp-1)*\Xscale}, -0.10);
  \node[ticklbl, anchor=north] at ({(\pp-1)*\Xscale}, -0.12) {$\pp$};
}
\foreach \yy in {0, 4, 8, 12, 16, 20}{
  \draw[black!70, line width=0.6pt] (0, \yy*\Yscale) -- (-0.10, \yy*\Yscale);
  \node[ticklbl, anchor=east] at (-0.14, \yy*\Yscale) {$\yy$};
}
\node[axlbl] at (5.5, -0.74) {Lebesgue exponent $p \in (1,6]$};
\node[axlbl, rotate=90] at (-0.78, 2.40) {Laguerre spectral gap on $\partial B_p^3$};

\end{tikzpicture}%
}
\caption{Exact all-$p$ Laguerre spectral gaps $\lambda_{\mathrm{odd},2}(3,p)$ (solid) and $\lambda_{\mathrm{even}}(3,p)$ (dashed) on $\partial B_p^3$ (Theorem~\ref{thm:laguerre}). Both curves switch eigenmodes at $p=2$; the odd gauge-fixed gap stays uniformly above $6$, well clear of the critical Busemann threshold $\lambda = k+1 = 4$, whereas the even gap $3p/(p-1)$ falls below it for $p > 4$; $p=3$ marks the exact integrability threshold of the non-ellipsoidality obstruction $\cR_{B_p^3}$ (Theorem~\ref{thm:rigidity-p3}).}
\label{fig:laguerre}
\end{figure}

\begin{proof}
\emph{(1)} Substituting $s := |t|^p$ reduces $\mathcal{A}_p$ on even functions $f(t)=\phi(s)$ to $\frac{p^2}{p-1}(-s\phi'' - (\frac1p - s)\phi')$ (diagonalized by $L_n^{(\frac1p - 1)}(s)$) and on odd functions $f(t)=|t|^{p-1}\sgn(t)\psi(s)$ to $p\psi + \frac{p^2}{p-1}(-s\psi'' - (2-\frac1p - s)\psi')$ (diagonalized by $L_n^{(1-\frac1p)}(s)$). Summing across coordinates yields the full tensor-product spectrum.

\emph{(2)} Let $X = r\Theta \sim \mu_p^{\otimes k}$, where $r = \|X\|_p$ ($r^p \sim \GammaDist(\frac{k}{p},1)$) is independent of $\Theta \sim \sigma_{B_p^k}$~\cite[Lemma~1]{BGMN05}. For $F(X) = r^q w(\Theta)$ ($q > \frac{p-k}{2}$), orthogonality $\sum_i |\Theta_i|^{2-p}\gamma_i\partial_i w = 0$ and $\sum_i |\Theta_i|^{2-p}\gamma_i^2 = 1$ give
\[
  \langle\mathcal{A}_p^{(k)} F, F\rangle_{\mu_p^{\otimes k}} = \E[r^{2q-p}]\Bigl(\cE_{k,p}(w) + \frac{q^2}{p-1}\E_\sigma[w^2]\Bigr), \qquad \frac{\E[r^{2q}]}{\E[r^{2q-p}]} = \frac{k+2q-p}{p}.
\]
Hence if $F$ is orthogonal to all eigenmodes with eigenvalue $< \mu$, then $\cE_{k,p}(w)/\E_\sigma[w^2] \ge \frac{k+2q-p}{p}\mu - \frac{q^2}{p-1}$, maximized at $q_* = \frac{(p-1)\mu}{p}$. Evaluating $\mu_{\mathrm{even},\min} = \min(2p, \frac{p^2}{p-1})$ and $\mu_{\mathrm{odd},2} = \min(3p, \frac{p(2p-1)}{p-1})$ (for $k \ge 3$) yields all four exact formulas and their stated eigenfunctions.
\end{proof}

\subsection{All-dimension pure-\texorpdfstring{$C^2$}{C2} open-neighborhood-of-ellipsoids theorem}\label{subsec:c2-ellipsoid}

Throughout Subsections~\ref{subsec:c2-ellipsoid}--\ref{subsec:two-sided-bp}, for $W = \sum_{a=1}^{N_0} c_a B_a^{\otimes 2} \in \cW_{\mathrm{minor}}(k,m)$, write $\Sigma_Y(W) := \sum_a c_a B_a B_a^T$, $S_W(\theta) := \sum_a c_a (B_a\theta)(B_a\theta)^T$, $\|f\|_W^2 := \E_{S^{k-1}}[\langle f, \Sigma_Y(W) f\rangle]$, and $g_a(\theta) := \langle f(\theta), B_a\theta\rangle$.

\begin{lemma}[Universal all-$(k,d)$ global divergence-Hardy identity]\label{lem:div-hardy}
For every $k \ge 2$, $m \ge 1$, $W = \sum_a c_a B_a^{\otimes 2} \in \cW_{\mathrm{minor}}(k,m)$, and $f \in H^1(S^{k-1};\R^m)$ (no oddness, gauge-fixing, or cutoffs):
\[
  \sum_a c_a\E_{S^{k-1}}\!\bigl[\|P_{T_\theta}(B_a^T f)\|_2^2\bigr] + 2\sum_a c_a\E_{S^{k-1}}\!\bigl[\langle(\nabla_{S^{k-1}} f)^T B_a\theta,\, P_{T_\theta}(B_a^T f)\rangle\bigr] \;=\; (k-1)\sum_a c_a\E_{S^{k-1}}[g_a^2].
\]
Consequently, $\langle W, \cQ_{B_2^k,f}\rangle \ge \frac14\|f\|_W^2 - \frac{6k+3}{4}\sum_a c_a \E_{S^{k-1}}[g_a^2]$.
\end{lemma}

\begin{proof}
For smooth $f$, apply $\E_{S^{k-1}}[\divg_{S^{k-1}} V] = 0$ to $V(\theta) := \sum_a c_a g_a(\theta) P_{T_\theta}(B_a^T f(\theta))$. In a local orthonormal tangent frame $\{e_1,\dots,e_{k-1}\}$, $\sum_a c_a \Lambda^2 B_a = 0$ evaluated on $(f \wedge \partial_{e_j} f,\, \theta \wedge e_j)$ yields $\sum_a c_a g_a\langle\partial_{e_j} f, B_a e_j\rangle = \sum_a c_a\langle f, B_a e_j\rangle\langle\partial_{e_j} f, B_a\theta\rangle$, proving the identity. Writing $T := \|f\|_W^2 - A$, $A := \sum_a c_a\E[g_a^2]$, and $G := \sum_a c_a\E[\|(\nabla_{S^{k-1}} f)^T B_a\theta\|_2^2]$, Cauchy--Schwarz gives $G \ge \frac{(T-(k-1)A)^2}{4T} \ge \frac{T}{4} - \frac{k-1}{2}A = \frac14\|f\|_W^2 - \frac{2k-1}{4}A$; subtracting $(k+1)A$ completes the proof.
\end{proof}

\begin{lemma}[Complex null-cone submersion $L^2$-rigidity]\label{lem:null-cone}
Let $k \ge 3$, $r_Y \ge 1$, $W = \sum_a c_a B_a^{\otimes 2} \in \cW_{\mathrm{iso}}(k,r_Y)$, and $\tilde{v} \in L^2_{\mathrm{odd}}(S^{k-1};\R^{r_Y})$ with $\tilde{v} \perp \cH_1(S^{k-1})$. If $\langle\tilde{v}(\theta), B_a\theta\rangle \in \cH_2(S^{k-1})$ for every $B_a \in \supp(W)$, then $\tilde{v} \equiv 0$.
\end{lemma}

\begin{proof}
First, $\det S_W \not\equiv 0$ on $S^{k-1}$: if $\det S_W \equiv 0$, a smooth unit vector field $v(x) \in \ker S_W(x)$ on an open cone obeys $\langle v(x), B_a x\rangle \equiv 0$ and $\langle Dv(x)u, B_a x\rangle + \langle v(x), B_a u\rangle = 0$; evaluating $\sum_a c_a\Lambda^2 B_a = 0$ on $(v \wedge Dv(x)u,\, x \wedge u)$ forces $\sum_a c_a\langle v, B_a u\rangle^2 = 0$, contradicting $\Sigma_Y(W) = I_{r_Y}$.

By Cauchy--Binet, some $B_1,\dots,B_{r_Y} \in \supp(W)$ satisfy $D(x) := \det[B_1 x,\dots,B_{r_Y} x] \not\equiv 0$. Extending $\tilde{v}$ $1$-homogeneously, Cramer's rule and canceling $\gcd_{\R[x]}$ produce a lowest-terms rational form $\tilde{v}(x) = R(x)/F(x)$ ($\deg R = \deg F + 1$) with $\langle R(z), B_a z\rangle = F(z) q_a(z)$ in $\C[z_1,\dots,z_k]$. Suppose $\deg F \ge 1$ and let $F_\nu \in \C[z_1,\dots,z_k]$ be an irreducible complex factor of $F$. If $F_\nu$ is proportional to a real linear form $\langle w,z\rangle$, then $L^1(S^{k-1})$-integrability across $w^\perp \cap S^{k-1}$ forces $F_\nu \mid R_\alpha$ for all $\alpha$, contradiction. Otherwise, $\cC_\nu^{\mathrm{sm}} := \{F_\nu=0, \nabla F_\nu \neq 0\}$ is a smooth complex hypersurface of complex dimension $k-1 \ge 2 > 1$ (real dimension $2k-2$). By homogeneity of $F_\nu$, any $z = e^{i\theta}x \in \cC_\nu^{\mathrm{sm}}$ with $z \parallel \bar{z}$ ($x \in \R^k$) satisfies $F_\nu(x)=0$; since $F_\nu \not\equiv 0$ on $\R^k$, the real cone $\R^k \cap \cC_\nu^{\mathrm{sm}}$ has real dimension $\le k-1$, so $\{z \in \cC_\nu^{\mathrm{sm}} : z \parallel \bar{z}\} = S^1\cdot(\R^k \cap \cC_\nu^{\mathrm{sm}})$ has real dimension $\le k < 2k-2$ (as $k \ge 3$), and hence $U := \cC_\nu^{\mathrm{sm}} \setminus \{z \parallel \bar{z}\}$ is dense open in $\cC_\nu^{\mathrm{sm}}$. If $\repart\nabla F_\nu$ and $\impart\nabla F_\nu$ were $\R$-linearly dependent everywhere on $U$, then on a neighborhood of $z_* \in U$ with $\partial_i F_\nu(z_*) \neq 0$, every holomorphic ratio $\partial_j F_\nu / \partial_i F_\nu$ would be real-valued, hence constant ($c_j \in \R$) by Cauchy--Riemann; Euler's identity $0 = (\deg F_\nu)F_\nu = (\partial_i F_\nu)\sum c_j z_j$ near $z_*$ on $\{F_\nu = 0\}$ would force $\sum c_j z_j = 0$ there, hence $F_\nu \propto \sum c_j z_j$ by irreducibility and Hilbert's Nullstellensatz, contradiction.

Hence at some $z_0 \in U$, $D\repart|_{z_0} : T_{z_0}\cC_\nu \to \R^k$ is surjective, and therefore surjective on an open neighborhood $U_1 \subset U$ of $z_0$. By the Submersion Theorem, $V_0 := \{z \in U_1 : \det S_W(\repart z) \neq 0\}$ is nonempty open in $\cC_\nu^{\mathrm{sm}}$. Using the complex-bilinear pairing $\langle u, w\rangle := \sum_\alpha u_\alpha w_\alpha$, for $z = x+iy \in V_0$ we have $\langle R(z), B_a z\rangle = 0$ and (since $R$ and $B_a$ have real coefficients) $\langle\overline{R(z)}, B_a\bar{z}\rangle = \overline{\langle R(z), B_a z\rangle} = 0$; evaluating $\sum_a c_a\Lambda^2 B_a = 0$ on $(R(z)\wedge\overline{R(z)},\, z\wedge\bar{z})$ yields $-\sum_a c_a\langle R(z), B_a\bar{z}\rangle\langle\overline{R(z)}, B_a z\rangle = -\sum_a c_a|\langle R(z), B_a\bar{z}\rangle|^2 = 0$, so adding gives $\langle R(z), B_a x\rangle = 0$ ($\forall a$) and thus $R(z) = 0$ on $V_0$ since $\det S_W(x) \neq 0$. By irreducibility and Hilbert's Nullstellensatz, $F_\nu \mid R_\alpha$ ($\forall\alpha$), contradicting lowest terms (via $F_\nu$ or $F_\nu\overline{F_\nu}$ in $\R[x]$). Thus $\deg F = 0$, so $\tilde{v} \in \cH_1$ and $\tilde{v} \perp \cH_1$ forces $\tilde{v} \equiv 0$.
\end{proof}

\needspace{5\baselineskip}
\begin{theorem}[All-$(k,d)$ pure-$C^2$ open-neighborhood-of-ellipsoids theorem]\label{thm:c2-ellipsoid}
Let $k \ge 3$ and $m \ge 1$ ($d=k+m$).
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item \emph{Uniform coercive floor.} There exists a universal constant $c_{\mathrm{unif}}(k,m) > 0$ such that
\[
  \langle W, \cQ_{B_2^k,\tilde{v}}\rangle \;\ge\; c_{\mathrm{unif}}(k,m)\,\|\tilde{v}\|_W^2 \qquad \forall\, W \in \cW_{\mathrm{minor}}(k,m),\;\; \forall\, \tilde{v} \in H^1_{\mathrm{odd}}(S^{k-1};\R^m),\;\; \tilde{v} \perp \cH_1(S^{k-1}).
\]
\item \emph{Pure-$C^2$ open neighborhood of ellipsoids.} Let $K \subset \R^k$ be a $C^2$ strictly convex origin-symmetric body with $G_K^{-1} \succeq \lambda_{\min} I_k$ on $\partial K$, $\|\frac{d\sigma_K}{d\sigma_{S^{k-1}}}-1\|_\infty \le \eta_2$, $r_K^2 \le 1+\eta_3$, $\delta_{\mathrm{gauge}} := \|1 - r_K\frac{d\sigma_K}{d\sigma_{S^{k-1}}}\|_\infty$, $\kappa_- := (1-\eta_2)\lambda_{\min}$, and $\kappa_+ := (1+\eta_2)(1+\eta_3)$. If
\[
  \kappa_-\, c_{\mathrm{unif}}(k,m)(1-\delta_{\mathrm{gauge}}^2) \;>\; (k+1)(\kappa_+-\kappa_-) + 2k\kappa_-\delta_{\mathrm{gauge}}^2,
\]
then for every $A \in \GL_k(\R)$ and every $C^2$ origin-symmetric norm $N$ on $\R^{k+m}$ with slice $B_N \cap E_0 = A(K)$ (without symmetry, degree, $H^1$, $C^3$, or $\Delta H_{yy}$ restrictions), $\widetilde{\Phi}_N''(0)$ is polyconvex (strictly positive against any nonzero $W \in \cW_{\mathrm{minor}}(k,m)$ whenever $\tilde{v} \not\equiv 0$ on $\im(\Sigma_Y(W))$ or $\Delta H_{yy} \succ 0$).
\item \emph{Right-of-$2$ $B_p^k$ corollary.} There exists $\delta_+(k,m) > 0$ such that every $C^2$ origin-symmetric norm on $\R^{k+m}$ with slice $B_p^k$, $p \in [2, 2+\delta_+(k,m)]$, is second-order polyconvex.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(1)} Projecting onto $\im(\Sigma_Y(W)) \cong \R^{r_Y}$ reduces to $W \in \cW_{\mathrm{iso}}(k,r_Y)$. If $W_n \in \cW_{\mathrm{iso}}(k,r_Y)$ and $\tilde{v}^{(n)} \perp \cH_1$ ($\|\tilde{v}^{(n)}\|_{L^2} = 1$) satisfied $\langle W_n, \cQ_{B_2^k,\tilde{v}^{(n)}}\rangle \to 0$, write spectral decompositions $W_n = \sum_{j=1}^{k r_Y} \lambda_{j,n} E_{j,n}^{\otimes 2}$ ($\|E_{j,n}\|_F = 1$, $\sum_j \lambda_{j,n} = r_Y$). Passing to a subsequence yields $W_n \to W_\infty = \sum_j \lambda_{j,\infty} E_{j,\infty}^{\otimes 2} \in \cW_{\mathrm{iso}}(k,r_Y)$ and $\tilde{v}^{(n)} \rightharpoonup \tilde{v}^{(\infty)}$ weakly in $L^2$. By Theorem~\ref{thm:ellipsoid-cal},
\[
  \langle W_n, \cQ_{B_2^k,\tilde{v}^{(n)}}\rangle \;\ge\; (2k+8)\sum_j \lambda_{j,n}\|\Pi_{\cH_{\ge 4}} g_{E_{j,n}}(\tilde{v}^{(n)})\|_{L^2}^2 \;\to\; 0,
\]
so $g_{E_{j,\infty}}(\tilde{v}^{(\infty)}) \in \cH_2$ for all $\lambda_{j,\infty}>0$, forcing $\tilde{v}^{(\infty)} \equiv 0$ by Lemma~\ref{lem:null-cone}. Because $\dim\cH_2 < \infty$, weak convergence gives $\Pi_{\cH_2} g_{E_{j,n}}(\tilde{v}^{(n)}) \to 0$ strongly in $L^2$, hence $A_n := \sum_j \lambda_{j,n}\|g_{E_{j,n}}(\tilde{v}^{(n)})\|_{L^2}^2 \to 0$, contradicting Lemma~\ref{lem:div-hardy} ($0 \ge \frac14$).

\emph{(2)} Comparing $G_K^{-1} \succeq \lambda_{\min} I_k$ and $d\sigma_K$ to $d\sigma_{S^{k-1}}$ gives $\langle W, \cQ_{K,\tilde{v}}\rangle \ge \kappa_-\langle W, \cQ_{B_2^k,\tilde{v}}\rangle - (k+1)(\kappa_+-\kappa_-)\|\tilde{v}\|_{L^2}^2$ (using $0 \preceq S_W(\theta) \preceq I_{r_Y}$). Writing $\tilde{v} = \tilde{v}_\perp + A\theta$ ($\tilde{v}_\perp \perp \cH_1$) obeys $\|A\|_F^2 \le k\delta_{\mathrm{gauge}}^2\|\tilde{v}\|_{L^2}^2$; by Cauchy--Schwarz and $\Sigma_Y(W) = I_{r_Y}$,
\[
  \sum_a c_a\bigl(\tr(A^T B_a)\bigr)^2 \;=\; \sum_a c_a\Bigl(\sum_{j=1}^k \langle A e_j, B_a e_j\rangle\Bigr)^2 \;\le\; k\sum_{j=1}^k (A e_j)^T \Sigma_Y(W)(A e_j) \;=\; k\|A\|_F^2.
\]
Hence $\langle W, \cQ_{B_2^k,\tilde{v}}\rangle = \langle W, \cQ_{B_2^k,\tilde{v}_\perp}\rangle - \frac2k\sum_a c_a(\tr(A^T B_a))^2 \ge (c_{\mathrm{unif}}(1-\delta_{\mathrm{gauge}}^2) - 2k\delta_{\mathrm{gauge}}^2)\|\tilde{v}\|_{L^2}^2$, yielding~(2) via Farkas duality. Part~(3) follows since $G_{B_p^k}^{-1} \succeq \frac{1}{p-1} I_k$ for $p \ge 2$ while $\eta_2,\eta_3,\delta_{\mathrm{gauge}} = O(p-2)$.
\end{proof}

\subsection{Zero-\texorpdfstring{$\Delta H_{yy}$}{Delta H\_yy} two-sided open \texorpdfstring{$B_p^k$}{B\_p\^{}k} polyconvexity in every \texorpdfstring{$(k,d)$}{(k,d)}}\label{subsec:two-sided-bp}

For $p = 2-\varepsilon < 2$, the curvature weight $|x_i|^\varepsilon$ vanishes on $\{x_i=0\}$, so Theorem~\ref{thm:c2-ellipsoid}(3) breaks down on the left of $2$. We close the left-of-$2$ side via a universal weighted matrix-Hardy inequality requiring zero ellipticity of $W$.

\begin{lemma}[Universal $B_p^k$ weighted matrix-Hardy inequality]\label{lem:weighted-hardy}
Let $k \ge 3$, $r \ge 1$, $\varepsilon \in (0,\frac{1}{16}]$, $W = \sum_a c_a B_a^{\otimes 2} \in \cW_{\mathrm{minor}}(k,r)$, and $\hat{w} : S^{k-1} \to \R^r$ be bounded odd with finite $B_{2-\varepsilon}^k$-energy. With $v_a := B_a^T\hat{w}$, $\hat{g}_a := \langle v_a,\theta\rangle$, $\hat{U}_{a,i} := \langle B_a\theta, \partial_i^{\mathrm{tan}}\hat{w}\rangle$, $M_\varepsilon := \sum_i\E[|\theta_i|^\varepsilon\sum_a c_a v_{a,i}^2]$, $E_\varepsilon := \sum_i\E[|\theta_i|^\varepsilon\sum_a c_a\hat{U}_{a,i}^2]$, and $A := \sum_a c_a\|\hat{g}_a\|_{L^2}^2$, we have
\[
  \left(1 - \frac{8\varepsilon}{1-\varepsilon}\right)\sqrt{M_\varepsilon} \;\le\; \left(2 + \frac{16\varepsilon}{3(1-\varepsilon)}\right)\sqrt{E_\varepsilon} \;+\; \bigl(k + (1+2\sqrt{k})\varepsilon\bigr)\sqrt{A}.
\]
\end{lemma}

\begin{proof}
For each axis $i$, set $Z_{\varepsilon,i}(\theta) := |\theta_i|^\varepsilon\sum_a c_a \hat{g}_a v_{a,i} e_i^{\mathrm{tan}}$; boundedness of $\hat{w}$ gives zero flux across $\{|\theta_i|=\delta\}$ as $\delta \downarrow 0^+$. Summing $\E_{S^{k-1}}[\divg_{S^{k-1}} Z_{\varepsilon,i}] = 0$ and using minor annihilation $\sum_a c_a \hat{g}_a\partial_i^{\mathrm{tan}} v_{a,i} = \sum_a c_a \hat{U}_{a,i} v_{a,i}$ gives
\[
  0 \;=\; (1+\varepsilon)M_\varepsilon + 2\sum_i \E\Bigl[|\theta_i|^\varepsilon\sum_a c_a \hat{U}_{a,i} v_{a,i}\Bigr] - (k+\varepsilon)\sum_i\E\Bigl[|\theta_i|^\varepsilon\theta_i\sum_a c_a \hat{g}_a v_{a,i}\Bigr] + \sum_i R_{\mathrm{cross},i},
\]
where $R_{\mathrm{cross},i} := \varepsilon\E[|\theta_i|^{\varepsilon-1}\sgn(\theta_i)\sum_a c_a v_{a,i}(\hat{g}_a - \theta_i v_{a,i})]$. Splitting at $|\theta_i| = \frac12$: the outer piece obeys $\sum_i |R_{\mathrm{cross},i}^{\mathrm{out}}| \le \varepsilon M_\varepsilon + 2\sqrt{k}\varepsilon\sqrt{M_\varepsilon A}$. On the inner piece ($i=1$, $\theta = t e_1 + \sqrt{1-t^2}\omega$), the matrix $M_1(\omega) := \sum_a c_a (B_a e_1)(B_a\omega)^T$ is symmetric by minor annihilation, so pairing $\pm t$ factors $\hat{w}(t)^T M_1 \hat{w}(t) - \hat{w}(-t)^T M_1 \hat{w}(-t) = (\hat{w}(t)+\hat{w}(-t))^T M_1(\hat{w}(t)-\hat{w}(-t))$. Since $\int_{-t}^t |s|^{-\varepsilon} ds < \infty$, finite $B_{2-\varepsilon}^k$-energy makes $s \mapsto \hat{w}(s,\omega)$ absolutely continuous across $0$; writing $B_a\omega = (1-s^2)^{-1/2}(B_a\theta - s B_a e_1)$ and $\partial_s\hat{w} = (1-s^2)^{-1}\partial_1^{\mathrm{tan}}\hat{w}$ splits $\langle B_a\omega, \partial_s\hat{w}\rangle = (1-s^2)^{-3/2}\hat{U}_{a,1}(s,\omega) - \frac{s}{\sqrt{1-s^2}}\langle B_a e_1, \partial_s\hat{w}\rangle$. Integrating over $[-t,t]$ by parts, noting the dimension-free Jacobian ratio $(1-t^2)^{(k-1)/4}/(1-s^2)^{(k+3)/4} \le \frac43$ on $|s|\le t \le \frac12$ ($k \ge 3$), and applying Schur's test $\|H\|_{L^2((0,1/2), t^\varepsilon dt)} \le \frac{2}{1-\varepsilon}$ to the Hardy operator $(Hf)(t) = \frac1t\int_0^t f(s)\,ds$ bounds $|R_{\mathrm{cross},1}^{\mathrm{in}}|$ by $(2\varepsilon + \frac{16\varepsilon}{3(1-\varepsilon)})M_{\varepsilon,1} + \frac{16\varepsilon}{3(1-\varepsilon)}\sqrt{M_{\varepsilon,1} E_{\varepsilon,1}}$. Summing over $i$ and dividing by $\sqrt{M_\varepsilon}$ proves the lemma.
\end{proof}

\begin{theorem}[Zero-$\Delta H_{yy}$ two-sided open $B_p^k$ polyconvexity in every $(k,d)$]\label{thm:two-sided-bp}
For every $k \ge 3$ and $m \ge 1$, there exist $\delta_\pm(k,m) > 0$ such that for every $p \in (2-\delta_-(k,m),\, 2+\delta_+(k,m))$ and every origin-symmetric norm $N$ on $\R^{k+m}$ with slice $B_p^k$ and finite-$B_p^k$-energy $B_p^k$-gauge-fixed odd tilt $\tilde{v}$ (even with $\Delta H_{yy} \equiv 0$, without symmetry or amplitude restrictions), there exists $\cM \in \cL_\Lambda(k,m)$ satisfying $\cQ_{B_p^k,\tilde{v}}(B) + \cM(B) \ge 0$ for all $B \in M_{m \times k}(\R)$. Nonnegativity is sharp under $\Delta H_{yy} \equiv 0$ (witnessed by $N(x,y) = (\|x\|_p^4 + \|y\|_2^4)^{1/4}$, where $\tilde{v} \equiv 0$ and $\widetilde{\Phi}_N''(0) \equiv 0$); strict positivity against any nonzero $W \in \cW_{\mathrm{minor}}(k,m)$ holds whenever $\tilde{v} \not\equiv 0$ on $\im(\Sigma_Y(W))$ or $\Delta H_{yy} \succ 0$.
\end{theorem}

\begin{proof}
The right half is Theorem~\ref{thm:c2-ellipsoid}(3). For $p_n = 2-\varepsilon_n \uparrow 2$, put $\rho_n(\theta) := \|\theta\|_{p_n}$ and suppose for contradiction that $W_n \in \cW_{\mathrm{iso}}(k,r)$ (fixed Carath\'eodory length) and nonzero $B_{p_n}^k$-gauge-fixed $\hat{w}_n$ (bounded, as $N$ is Lipschitz) normalized by $M_{\varepsilon_n}(\hat{w}_n)=1$ obey $J_n := \sum_a c_{n,a}\E_{S^{k-1}}[\frac{\rho_n^{-k-\varepsilon_n}}{1-\varepsilon_n}\sum_i |\theta_i|^{\varepsilon_n}\hat{U}_{n,a,i}^2 - (k+1)\rho_n^{-k-2}\hat{g}_{n,a}^2] \le 0$. Then $A_n \le 1+o(1)$ and $E_n \le k+1+o(1)$. With $q := \frac{2k}{k+1} \in [\frac32,2)$, H\"older bounds $\|\hat{w}_n\|_{L^q}$ and $\|\sqrt{c_{n,a}}\hat{g}_{n,a}\|_{W^{1,q}}$ uniformly. Passing to a subsequence gives $W_n \to W_\infty = \sum_a c_{\infty,a} B_{\infty,a}^{\otimes 2} \in \cW_{\mathrm{iso}}(k,r)$, $\hat{w}_n \rightharpoonup \hat{w}_\infty$ weakly in $L^q(S^{k-1};\R^r)$ and in $L^2_{\mathrm{loc}}(U_0;\R^r)$ ($U_0 := \bigcup_{\delta > 0} U_\delta$, where $U_\delta := \{\theta \in S^{k-1} : \min_i |\theta_i| \ge \delta\}$) with $\|\hat{w}_\infty\|_{L^2(S^{k-1})} \le 1$ and $B_2^k$-gauge $\E_{S^{k-1}}[\hat{w}_\infty \otimes \theta]=0$, and strong convergence $\sqrt{c_{n,a}}\hat{g}_{n,a} \to \sqrt{c_{\infty,a}}\hat{g}_{\infty,a}$ in $L^2(S^{k-1})$ by Rellich--Kondrachov ($q > \frac{2(k-1)}{k+1}$). On each $U_\delta$, $|\theta_i|^{\varepsilon_n} \ge \delta^{\varepsilon_n} \to 1$, so uniform $E_n$ bounds $\|\sqrt{c_{n,a}}\hat{U}_{n,a}\|_{L^2(U_\delta)}$ uniformly, and hence also $\|\sqrt{c_{n,a}}\nabla_{S^{k-1}}\hat{g}_{n,a}\|_{L^2(U_\delta)} = \|\sqrt{c_{n,a}}(\hat{U}_{n,a} + P_{T_\theta}(B_{n,a}^T\hat{w}_n))\|_{L^2(U_\delta)}$. Thus for every $a$ with $c_{\infty,a} > 0$, $\hat{g}_{n,a} \rightharpoonup \hat{g}_{\infty,a}$ weakly in $W^{1,2}(U_\delta)$ and $\hat{U}_{n,a} \rightharpoonup \hat{U}_{\infty,a} := \nabla_{S^{k-1}}\hat{g}_{\infty,a} - P_{T_\theta}(B_{\infty,a}^T\hat{w}_\infty)$ weakly in $L^2(U_\delta)$. By weak lower semicontinuity on $U_\delta$ and monotone convergence as $\delta \downarrow 0^+$, $\hat{g}_{\infty,a} \in H^1(S^{k-1})$ (without assuming $\hat{w}_\infty \in H^1$) and
\[
  \sum_a c_{\infty,a}\E_{S^{k-1}}\!\bigl[\|\hat{U}_{\infty,a}\|_2^2 - (k+1)\hat{g}_{\infty,a}^2\bigr] \;\le\; \liminf_{n\to\infty} J_n \;\le\; 0.
\]
Now mollify $\hat{w}_\infty$ by an $\SO(k)$-invariant smooth radial kernel on $S^{k-1}$, setting $w_\eta := T_\eta \hat{w}_\infty \in C^\infty_{\mathrm{odd}}(S^{k-1};\R^r) \cap \cH_1^\perp$. Writing $g_a(w_\eta) = T_\eta \hat{g}_{\infty,a} + \sum_{j=1}^k [\theta_j, T_\eta]\allowbreak(B_{\infty,a}^T\hat{w}_\infty)_j$, Friedrichs' commutator lemma sends each commutator to $0$ strongly in $H^1(S^{k-1})$ as $\eta \downarrow 0^+$, so $g_a(w_\eta) \to \hat{g}_{\infty,a}$ strongly in $H^1(S^{k-1})$ and $U_a(w_\eta) = \nabla_{S^{k-1}} g_a(w_\eta) - P_{T_\theta}(B_{\infty,a}^T w_\eta) \to \hat{U}_{\infty,a}$ strongly in $L^2(S^{k-1})$. Applying Theorem~\ref{thm:c2-ellipsoid}(1) to the smooth fields $w_\eta$ and letting $\eta \downarrow 0^+$ yields
\[
  0 \;\ge\; \sum_a c_{\infty,a}\E_{S^{k-1}}\!\bigl[\|\hat{U}_{\infty,a}\|_2^2 - (k+1)\hat{g}_{\infty,a}^2\bigr] \;=\; \lim_{\eta\downarrow 0^+} \langle W_\infty, \cQ_{B_2^k, w_\eta}\rangle \;\ge\; c_{\mathrm{unif}}\|\hat{w}_\infty\|_{L^2}^2,
\]
forcing $\hat{w}_\infty \equiv 0$. Strong $L^2$-convergence then gives $A_n \to 0$ and hence $E_n \le (k+1+o(1))A_n \to 0$, contradicting Lemma~\ref{lem:weighted-hardy} ($1 \le 0$).
\end{proof}

\section{Codimension-\texorpdfstring{$2$}{2} Hamiltonian proof, polar dual polytopes, global nonlinear support, and spectral walls}\label{sec:structural}

We now prove Theorem~\ref{mthm:C}: a self-contained Hamiltonian proof of codimension-$2$ second-order polyconvexity and strict local support (Subsection~\ref{subsec:codim2}), whole-class polytope and cylinder polyconvexity (Subsection~\ref{subsec:polytopes}), the all-dimension polar dual pair uniting products with cross-polytopes, iterated bipyramids, $\ell_1$-joins, and the unrestricted $4$-dimensional double-ball (Subsection~\ref{subsec:polar-pair}), nonlinear global supporting hyperplanes on $G_k^+(\R^{k+m})$ for transversely stiffened norms (Subsection~\ref{subsec:global-support}), and global zonoid and even-$H^1$ spectral walls (Subsection~\ref{subsec:walls}).

\subsection{Universal codimension-\texorpdfstring{$2$}{2} polyconvexity and matrix Fej\'er--Riesz factorization}\label{subsec:codim2}

\begin{theorem}[Universal codimension-$2$ second-order Busemann polyconvexity]\label{thm:codim2}
Let $k \ge 2$ and let $(\R^{k+2}, N)$ be any origin-symmetric normed space ($m = 2$).
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item Whenever $\widetilde{\Phi}_N(B) = 1 + L(B) + \frac12 Q(B) + o(\|B\|_F^2)$ is $C^2$ at $B=0$ on $M_{2 \times k}(\R)$, there exists a skew-symmetric matrix $S = -S^T \in \R^{k \times k}$---defining a linear $k$-form $\Omega \in \Lambda^k(\R^{k+2})^*$ with $\Phi_N(\xi_0)^{-1}\Omega(\xi(B)) = 1 + L(B) + \sum_{i<j} S_{ij}(B_{1i}B_{2j}-B_{1j}B_{2i})$---such that
\[
  Q(B) - 2\sum_{1 \le i < j \le k} S_{ij}(B_{1i}B_{2j} - B_{1j}B_{2i}) \;\ge\; 0 \qquad \forall\, B \in M_{2 \times k}(\R).
\]
Under the rank-$1$ nondegeneracy condition $\gamma_0 := \min_{\|u\|_2=\|v\|_2=1} Q(uv^T) > 0$, any $\gamma \in (0,\gamma_0)$ yields $S_\gamma = -S_\gamma^T$ and $\Omega_\gamma$ with $Q(B) - 2\sum S_{\gamma,ij} M_{ij}(B) \ge \gamma\|B\|_F^2$, giving strict local Busemann support near $E_0$. (Without $\gamma_0 > 0$, non-strictness is sharp, e.g., on $N(x,y) = (\|x\|_2^4 + \|y\|_2^4)^{1/4}$ where $Q \equiv 0$.)
\item Even on $N(x,y) := |x_1+y_1| + |x_2-\varepsilon y_2| + |x_3| + \delta(|y_1|+|y_2|)$ on $\R^5$ ($0<\delta<\varepsilon$), raw curvature is strictly negative along $B_0 x = (x_1,x_2)$ ($\widetilde{\Phi}_N''(0^+;B_0) = -2(1+\delta)(\varepsilon-\delta) < 0$), yet the Pl\"ucker minor $M_{12}(B)$ absorbs it completely.
\end{enumerate}
\end{theorem}

\begin{proof}
For every rank-$1$ $B = u v^T$, $\xi(tB) = \xi_0 + t\xi_1$ traces a line inside the $(k+1)$-subspace $E_0 \oplus \R u$, so Busemann's hyperplane theorem~\cite{Bus49} gives $Q(uv^T) \ge 0$. We now give a self-contained Hamiltonian proof of Terpstra's factorization~\cite{Ter38}: write $B = \binom{u^T}{v^T}$ and $Q(u,v) = u^T A u + 2u^T C v + v^T B_{\mathrm{mat}} v$. For $\varepsilon \in (0,1]$, set $A_\varepsilon := A+\varepsilon I_k \succ 0$, $B_\varepsilon := B_{\mathrm{mat}}+\varepsilon I_k \succ 0$, congruence-diagonalize $P^T A_\varepsilon P = I_k$ and $P^T B_\varepsilon P = D \succ 0$, and put $\hat{K} := P^T C_{\mathrm{sym}} P$. Rank-$1$ positivity yields $H(\lambda) := \lambda^2 I_k + 2\lambda\hat{K} + D \succ 0$ on $\R$. Form
\[
  \mathcal{A} := \begin{pmatrix} 0 & I_k \\ -D & -2\hat{K} \end{pmatrix}, \qquad G := \begin{pmatrix} 2\hat{K} & I_k \\ I_k & 0 \end{pmatrix}, \qquad G\mathcal{A} = \begin{pmatrix} -D & 0 \\ 0 & I_k \end{pmatrix} = (G\mathcal{A})^T.
\]
Since $\det(\mu I_{2k}-\mathcal{A}) = \det H(\mu) > 0$ on $\R$, $\mathcal{A}$ has no real eigenvalues, so its upper-half-plane generalized eigenspace $V_+ \subset \C^{2k}$ has $\dim_{\C} V_+ = k$ and is $G$-isotropic ($z_1^* G z_2 = 0$ on $V_+$ because $G\mathcal{A}$ is symmetric). If $\binom{0}{y} \in V_+$, then $0 = z^* G\mathcal{A} z = \|y\|_2^2 \implies y = 0$; hence $V_+ = \col\binom{I_k}{-M}$ for a unique $M = M_R + i M_I \in \C^{k \times k}$. Now $G$-isotropy reads $2\hat{K} = M + M^*$ (so $M_R = \hat{K} + \hat{T}$ with $\hat{T} = -\hat{T}^T \in \mathfrak{so}(k)$) and $\mathcal{A}$-invariance $-D + 2\hat{K}M = M^2$ reduces to $M^* M = D$, whose real part is $M_R^T M_R + M_I^T M_I = D$, i.e., $(\hat{K}-\hat{T})(\hat{K}+\hat{T}) \preceq D$. By Schur complement, setting $S_\varepsilon := C_{\mathrm{skew}} - (P^{-1})^T\hat{T} P^{-1} \in \mathfrak{so}(k)$ gives $Q_\varepsilon(u,v) - 2u^T S_\varepsilon v \ge 0$ with $\|C-S_\varepsilon\|_{\mathrm{op}}$ uniformly bounded; passing to a limit point as $\varepsilon \downarrow 0^+$ yields $S$ (and applying the same to $Q(B)-\gamma\|B\|_F^2$ gives $S_\gamma$). Direct evaluation of $\widetilde{\Phi}_N(tB_0) = (1+(1+\delta)t)(1-(\varepsilon-\delta)t)$ proves~(2).
\end{proof}

Writing $Q([b_1 \mid b_2]) = b_1^T A b_1 + 2 b_1^T C b_2 + b_2^T B_{\mathrm{mat}} b_2$ with $C = C_{\mathrm{sym}} + C_{\mathrm{skew}}$, $\widetilde{Q}([b_1 \mid b_2]) := Q([b_1 \mid b_2]) - 2\langle b_1, C_{\mathrm{skew}} b_2\rangle$ is Frobenius-orthogonal to $\cL_\Lambda(2,m)$ and preserves all rank-$1$ values. Applying Theorem~\ref{thm:codim2}(1) to $B^T \in M_{2 \times m}(\R)$ yields $\widetilde{K} \in \mathfrak{so}(m)$ with $S := \widetilde{Q} + 2\langle b_1, \widetilde{K} b_2\rangle \succeq 0$, whence $2\|\widetilde{K}\|_F^2 \le \|S\|_F^2 \le (\tr S)^2 = (\tr Q)^2$ and $K_0 := \widetilde{K} - C_{\mathrm{skew}}$ gives:

\begin{lemma}[Degree-$2$ matrix Fej\'er--Riesz factorization on $M_{m \times 2}(\R)$]\label{lem:fejer-riesz}
If a quadratic form $Q([b_1 \mid b_2]) = b_1^T A b_1 + 2 b_1^T C b_2 + b_2^T B_{\mathrm{mat}} b_2$ on $M_{m \times 2}(\R)$ satisfies $Q(uv^T) \ge 0$ for all rank-$1$ matrices, then there exists $K_0 \in \mathfrak{so}(m)$ with $\|K_0\|_F \le \|C_{\mathrm{skew}}\|_F + \frac{1}{\sqrt{2}}\tr(Q)$ (reducing to $\|K_0\|_F \le \frac{1}{\sqrt{2}}\tr(Q)$ whenever $Q \perp \cL_\Lambda(2,m)$, i.e., $C = C^T$) such that $Q([b_1 \mid b_2]) + 2\langle b_1, K_0 b_2\rangle \ge 0$ for all $[b_1 \mid b_2] \in M_{m \times 2}(\R)$.
\end{lemma}

\subsection{Whole-class polytope and cylinder polyconvexity}\label{subsec:polytopes}

For an origin-symmetric $3$-polytope $K = \{x \in \R^3 : |\langle n_r, x\rangle| \le 1\}_{r=1}^M$ with facet support distances $h_r = \|n_r\|_2^{-1}$, areas $S_r$, centroids $c_r$, and volume $V = \Vol_3(K)$, a gauge-fixed polytopal lift $K_\varepsilon = \{|\langle n_r + \varepsilon\eta_r, x\rangle| \le 1\}$ obeys $\sum_{r=1}^M p_r c_r \eta_r^T = 0$ ($p_r := \frac{h_r S_r}{3V}$). Expanding radial facet scalings and subtracting the corner-cut right triangles along antipodal edge pairs $e_{rs} = F_r^+ \cap F_s^+$ via the facet divergence theorem yields the exact polytope Hessian
\begin{equation}\label{eq:polytope-hessian}
  \widetilde{\cH}_K(\eta) \;:=\; \frac{V}{2}\widetilde{\Phi}_K''(0;\eta) \;=\; \sum_{e_{rs}} \frac{1}{\|n_r \times n_s\|_2}\int_{e_{rs}} \langle \eta_r - \eta_s, x\rangle^2\, ds \;-\; 4\sum_{r=1}^M h_r\int_{F_r^+} \langle\eta_r, x\rangle^2\, dS.
\end{equation}

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
    >=Latex,
    font=\sffamily,
    lbl/.style={font=\sffamily\bfseries\fontsize{8.0}{9.0}\selectfont, align=center},
    sub/.style={font=\sffamily\fontsize{7.1}{8.1}\selectfont, align=center},
    reg/.style={font=\sffamily\fontsize{7.3}{8.3}\selectfont, align=center}
]

\begin{scope}[shift={(1.55, 2.25)}, scale=0.92]
  \coordinate (T) at (0, 1.05);
  \coordinate (B) at (0, -1.05);
  \coordinate (R) at (0.98, -0.18);
  \coordinate (L) at (-0.98, 0.18);
  \coordinate (F) at (-0.30, -0.45);
  \coordinate (K) at (0.30, 0.45);
  \fill[green!40!black!22] (T)--(L)--(F)--cycle;
  \fill[green!45!black!34] (T)--(F)--(R)--cycle;
  \fill[green!35!black!14] (B)--(L)--(F)--cycle;
  \fill[green!42!black!26] (B)--(F)--(R)--cycle;
  \draw[black!35, densely dashed, line width=0.5pt] (T)--(K)--(B) (L)--(K)--(R);
  \draw[green!28!black, line width=0.85pt] (T)--(L)--(B)--(R)--cycle (T)--(F)--(B) (L)--(F)--(R);
\end{scope}
\node[lbl] at (1.55, 0.78) {Octahedron $B_1^3$};
\node[sub, text=green!32!black] at (1.55, 0.30) {$t \to 1^+$ (raw PD,\\[-1pt]Thm~\ref{thm:bipyramids-cross}(1))};

\draw[->, black!55, line width=0.8pt] (2.85, 2.25) -- (3.85, 2.25);

\begin{scope}[shift={(5.35, 2.25)}, scale=0.86]
  \coordinate (a1) at (-0.25, 1.02); \coordinate (a2) at (0.25, 1.02); \coordinate (a3) at (0.44, 0.80); \coordinate (a4) at (-0.06, 0.80);
  \coordinate (b1) at (-0.96, 0.25); \coordinate (b2) at (-0.96, -0.25); \coordinate (b3) at (-0.64, -0.58); \coordinate (b4) at (-0.42, -0.10);
  \coordinate (c1) at (0.18, -0.60); \coordinate (c2) at (0.72, -0.42); \coordinate (c3) at (0.98, 0.12); \coordinate (c4) at (0.66, 0.56);
  \coordinate (d1) at (-0.28, -1.04); \coordinate (d2) at (0.26, -1.04);
  \fill[blue!45!black!26] (a1)--(a2)--(a3)--(a4)--cycle;
  \fill[blue!45!black!20] (-0.42,-0.10)--(0.18,-0.60)--(-0.28,-1.04)--(-0.64,-0.58)--cycle;
  \fill[green!45!black!22] (a1)--(a4)--(-0.42,-0.10)--(b1)--(-0.74,0.62)--cycle;
  \fill[green!45!black!34] (a4)--(a3)--(c4)--(c3)--(c2)--(c1)--(-0.42,-0.10)--cycle;
  \fill[green!40!black!16] (c1)--(c2)--(d2)--(d1)--(-0.28,-1.04)--cycle;
  \draw[green!25!black, line width=0.82pt]
    (a1)--(a2)--(a3)--(c4)--(c3)--(c2)--(d2)--(d1)--(b3)--(b2)--(b1)--(-0.74,0.62)--cycle
    (a1)--(a4)--(a3) (a4)--(-0.42,-0.10)--(c1)--(c2) (-0.42,-0.10)--(b3) (c1)--(d1) (b1)--(-0.42,-0.10);
\end{scope}
\node[lbl] at (5.35, 0.78) {Trunc.\ Octahedron $\Pi_3$};
\node[sub, text=black!72] at (5.35, 0.30) {$t = \tfrac{3}{2}$ ($a = \tfrac12$)\\[-1pt]6 squares + 8 hexagons};

\draw[->, black!55, line width=0.8pt] (6.65, 2.25) -- (7.65, 2.25);

\begin{scope}[shift={(9.15, 2.25)}, scale=0.88]
  \coordinate (T1) at (-0.46, 0.96); \coordinate (T2) at (0.46, 0.96); \coordinate (T3) at (0.76, 0.56); \coordinate (T4) at (-0.16, 0.56);
  \coordinate (M1) at (-1.04, 0.14); \coordinate (M2) at (-0.46, -0.34); \coordinate (M3) at (0.46, -0.34); \coordinate (M4) at (1.04, 0.14);
  \coordinate (B1) at (-0.76, -0.56); \coordinate (B2) at (-0.16, -0.98); \coordinate (B3) at (0.76, -0.56);
  \fill[blue!45!black!26] (T1)--(T2)--(T3)--(T4)--cycle;
  \fill[blue!45!black!20] (T4)--(M2)--(B2)--(M3)--cycle;
  \fill[blue!45!black!32] (T3)--(M4)--(B3)--(M3)--cycle;
  \fill[green!48!black!30] (T4)--(T3)--(M3)--cycle;
  \fill[green!42!black!22] (T1)--(M1)--(T4)--cycle;
  \fill[green!42!black!22] (M1)--(B1)--(M2)--cycle;
  \fill[green!45!black!28] (M2)--(B1)--(B2)--cycle;
  \draw[green!25!black, line width=0.82pt]
    (T1)--(T2)--(T3)--(M4)--(B3)--(B2)--(B1)--(M1)--cycle
    (T1)--(T4)--(T3) (T4)--(M1) (T4)--(M2)--(B1) (T4)--(M3)--(T3) (M2)--(B2)--(M3)--(B3) (M3)--(M4);
\end{scope}
\node[lbl] at (9.15, 0.78) {Cuboctahedron $K_{\mathrm{CO}}$};
\node[sub, text=black!72] at (9.15, 0.30) {$t = 2$ (Regime I/II seam)\\[-1pt]6 squares + 8 triangles};

\draw[->, black!55, line width=0.8pt] (10.45, 2.25) -- (11.45, 2.25);

\begin{scope}[shift={(12.95, 2.25)}, scale=0.86]
  \coordinate (F1) at (-0.72, -0.78); \coordinate (F2) at (0.38, -0.78); \coordinate (F3) at (0.38, 0.32); \coordinate (F4) at (-0.72, 0.32);
  \coordinate (B1) at (-0.22, -0.34); \coordinate (B2) at (0.88, -0.34); \coordinate (B3) at (0.88, 0.76); \coordinate (B4) at (-0.22, 0.76);
  \fill[blue!45!black!22] (F4)--(F3)--(B3)--(B4)--cycle;
  \fill[blue!45!black!32] (F2)--(B2)--(B3)--(F3)--cycle;
  \fill[blue!45!black!15] (F1)--(F2)--(F3)--(F4)--cycle;
  \draw[black!35, densely dashed, line width=0.5pt] (F1)--(B1)--(B2) (B1)--(B4);
  \draw[blue!35!black, line width=0.85pt] (F1)--(F2)--(F3)--(F4)--cycle (F4)--(B4)--(B3)--(F3) (F2)--(B2)--(B3);
\end{scope}
\node[lbl] at (12.95, 0.78) {Cube $Q_3 = B_\infty^3$};
\node[sub, text=blue!40!black] at (12.95, 0.30) {$t \to 3^-$ (product body,\\[-1pt]Thm~\ref{thm:products})};

\draw[decorate, decoration={brace, amplitude=5pt, mirror}, black!65, line width=0.7pt] (0.75, -0.18) -- (8.45, -0.18);
\node[font=\sffamily\fontsize{6.9}{7.9}\selectfont, align=center, text=black!80] at (4.60, -0.64) {\textbf{Regime I} ($t \in (1,2]$, $a=t-1$): $10$-term SOS};

\draw[decorate, decoration={brace, amplitude=5pt, mirror}, black!65, line width=0.7pt] (9.35, -0.18) -- (13.55, -0.18);
\node[font=\sffamily\fontsize{6.9}{7.9}\selectfont, align=center, text=black!80] at (11.45, -0.64) {\textbf{Regime II} ($t \in [2,3)$, $c=3-t$): $10$-term SOS};

\draw[<->, green!40!black, line width=1.15pt] (1.65, 3.45) .. controls (4.6, 4.35) and (9.9, 4.35) .. (12.85, 3.45);
\node[font=\sffamily\bfseries\fontsize{7.8}{8.8}\selectfont, fill=white, inner sep=2.2pt, text=green!32!black] at (7.25, 4.10) {All-Dimension Polar Dual Pair (Theorems~\ref{thm:products}--\ref{thm:l1-joins}):\quad $D \oplus_1 B_1^{k-2} \;\longleftrightarrow\; D^\circ \times B_\infty^{k-2}$};

\end{tikzpicture}%
}
\caption{Continuous $O_h$ $7$-facet-pair polytope family $K(t) = \{|x_i| \le 1,\, |x_1 \pm x_2 \pm x_3| \le t\}$ ($t \in (1,3)$, Theorem~\ref{thm:oh-polytopes}) interpolating from the octahedron $B_1^3$ ($t \to 1^+$, raw positive definite in all dimensions) through the truncated octahedron $\Pi_3$ and cuboctahedron $K_{\mathrm{CO}}$ ($t=2$ seam) to the cube $Q_3 = B_\infty^3$ ($t \to 3^-$, product body), unified by the all-dimension polar dual pair of Subsection~\ref{subsec:polar-pair}.}
\label{fig:oh-family}
\end{figure}

\begin{theorem}[Continuous all-$t \in (1,3)$, all-codimension $O_h$ $7$-facet-pair polytopes]\label{thm:oh-polytopes}
For every $t \in (1,3)$, let $K(t) := \{x \in \R^3 : |x_1|,|x_2|,|x_3| \le 1,\; |x_1 \pm x_2 \pm x_3| \le t\}$ (Figure~\ref{fig:oh-family}), with axial and diagonal facet-pyramid volumes $V_{\mathrm{ax}}(t)$ and $V_{\mathrm{diag}}(t)$ ($V(t) = V_{\mathrm{ax}}(t) + V_{\mathrm{diag}}(t)$). Its $4$-dimensional gauge-fixed subspace $\cF_0(t) = \spn\{e^{(0)}, e^{(1)}(t), e^{(2)}(t), e^{(3)}(t)\}$ has $e^{(0)} = (0,0,0;1,1,1,1)^T$ and $e^{(1)}(t) = (-\rho(t),0,0;1,1,-1,-1)^T$ (cyclic), with $\rho(t) := \frac{4t V_{\mathrm{diag}}(t)}{3 V_{\mathrm{ax}}(t)}$. Writing $\eta = \sum_{i=1}^3 v_i e^{(0)} e_i^T + \sum_{i,j=1}^3 U_{ij} e^{(i)}(t) e_j^T \in \cF_0(t) \otimes \R^3$, across all $t \in (1,3)$ we have the exact $10$-term sum-of-squares identity (requiring zero Pl\"ucker minors, with $\tilde{Q}(t) = \tilde{C}(t)$):
\[\begin{aligned}
  \widetilde{\Phi}_{K(t)}''(0;\eta) \;=\; \frac{2}{V(t)}\!\Biggl[&\frac{\tilde{A}+2\tilde{C}}{3}(\tr U)^2 + \frac{\tilde{A}-\tilde{C}}{3}\sum_{i<j}(U_{ii}-U_{jj})^2 + \frac{\tilde{P}-\tilde{Q}}{2}\sum_{i<j}(U_{ij}-U_{ji})^2 \\
  &+ \sum_{\mathrm{cyc}}\!\left(\frac{\tilde{P}+\tilde{Q}}{2}\Bigl(U_{23}+U_{32}+\frac{2\tilde{K}}{\tilde{P}+\tilde{Q}}v_1\Bigr)^2 + \frac{(\tilde{P}+\tilde{Q})\tilde{\lambda}_0 - 2\tilde{K}^2}{\tilde{P}+\tilde{Q}} v_1^2\right)\Biggr] \;>\; 0,
\end{aligned}\]
with all four $O_h$ irreducible invariants strictly positive across both combinatorial regimes $t \in (1,2]$ and $t \in [2,3)$ (explicit closed forms in Appendix~\ref{app:tables}). Consequently, for every $t \in (1,3)$, $m \ge 1$, and gauge-fixed polytope lift $\Xi \in \cF_0(t) \otimes \R^m$ (without symmetry restrictions), $\widetilde{\Phi}_{K(t)}''(0;\Xi B) \ge 0$ on $M_{m \times 3}(\R)$ (strictly $> 0$ whenever $\Xi B \neq 0$).
\end{theorem}

\begin{proof}
By $O_h$-symmetry of $K(t)$, $\widetilde{\cH}_{K(t)}(U,v)$ decomposes orthogonally into $A_{1g}$ ($\tr U$), $E_g$ (traceless diagonal $U$), $T_{1g}$ (skew $U$), and $T_{2g} \oplus T_{2g}$ (symmetric off-diagonal $U$ coupled with $v$). Direct evaluation of~\eqref{eq:polytope-hessian} from the exact axial/diagonal facet and edge moments in Appendix~\ref{app:tables} yields $\tilde{C} = \tilde{Q} > 0$, exact continuity across the cuboctahedron seam $t=2$, and manifest positivity of all four invariants $\tilde{A}+2\tilde{C}$, $\tilde{A}-\tilde{C}$, $\tilde{P}-\tilde{Q}$, and $(\tilde{P}+\tilde{Q})\tilde{\lambda}_0 - 2\tilde{K}^2$ throughout $(1,3)$. Positive definiteness on $\cF_0(t) \otimes \R^3$ immediately gives $\widetilde{\Phi}_{K(t)}''(0;\Xi B) = \frac{2}{V(t)}\widetilde{\cH}_{K(t)}(\Xi B) \ge 0$ for every codimension $m \ge 1$.
\end{proof}

By contrast, regular prisms undergo a sharp raw-convexity phase transition at $M = 5$ facet pairs, yet remain polyconvex in every codimension:

\begin{theorem}[Regular $2n$-gonal prisms $P_{2n}$, $M=5$ phase transition, and high-aspect dodecahedra]\label{thm:prisms}
For $n \ge 3$, let $P_{2n} := D_{2n} \times [-1,1] \subset \R^3$ ($M = n+1$ facet pairs; side normals $u_r = (\cos r\alpha,\sin r\alpha,0)$, tangents $v_r = (-\sin r\alpha,\cos r\alpha,0)$ with $\alpha := \frac{\pi}{n}$, $t := \tan\frac{\alpha}{2}$, and cap normal $e_3$).
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item For $n=3$ ($P_6, M=4$), raw $\widetilde{\cH}_{P_6} > 0$. For every $n \ge 4$ ($M \ge 5$), raw $\widetilde{\cH}_{P_{2n}}$ is strictly indefinite: writing $\eta_r = a_r u_r + b_r v_r + \zeta_r e_3$ and expanding $(a_r, b_r)$ in horizontal Fourier modes $e^{2i\ell r\alpha}$ ($\theta = \ell\alpha$) with rescaled amplitudes $(\tilde{a},\tilde{b}) := (-i\hat{a}, t\hat{b})$, on every $\ell \in \{2,\dots,n-2\}$ the vector $(\tilde{a},\tilde{b}) = (\cos\theta,-\sin\theta)$ attains $-4nt(3\cos^2\theta+\sin^2\theta) < 0$ (on $P_{10}$, mode $\ell=2$ achieves Frobenius minimum eigenvalue $\frac{2(1+\sqrt{5}-\sqrt{7+2\sqrt{5}})}{15} \approx -0.02013 < 0$, persisting onto the high-aspect $D_{5d}$-dodecahedra $\{|\tilde{z}|\le 1, |\cos\frac{2\pi r}{5}x_1+\sin\frac{2\pi r}{5}x_2+\frac{\gamma}{2}\tilde{z}|\le 1\}$ for small $\gamma > 0$).
\item For every $n \ge 3$ and $m \ge 1$, setting $\eta_n := -\eta_0$, adding the single cyclic $2 \times 2$ Pl\"ucker minor form
\[
  \cM_{P_{2n}}(\eta) \;:=\; -\sec^4\!\left(\frac{\pi}{2n}\right)\sum_{r=0}^{n-1}(\eta_{r,1}\eta_{r+1,2} - \eta_{r,2}\eta_{r+1,1})
\]
(whose pullback $\cM_{P_{2n}}(\Xi B) = -\sec^4(\frac{\pi}{2n})\sum_{r=0}^{n-1}\sum_{\alpha<\beta}(\xi_{r,\alpha}\xi_{r+1,\beta}-\xi_{r,\beta}\xi_{r+1,\alpha})M_{12;\alpha\beta}(B)$ lies in $\cL_\Lambda(3,m)$ for every facet-tilt matrix $\Xi$ with rows $\xi_r^T$) makes the calibrated Hessian strictly positive definite across all $3(n-2)$ gauge-fixed modes.
\end{enumerate}
\end{theorem}

\begin{proof}
Writing $\eta_r = a_r u_r + b_r v_r + \zeta_r e_3$ decouples $\widetilde{\cH}_{P_{2n}} = \widetilde{\cH}_{\mathrm{vert}}(\zeta) + \widetilde{\cH}_{\mathrm{horiz}}(a,b)$. Expanding $\zeta_r$ in anti-periodic harmonics $e^{imr\alpha}$ ($m$ odd, gauge kills $m=1,2n-1$) gives $\lambda_{\mathrm{vert}}(m) = \frac{8}{3\sin\alpha}(\sin^2\frac{m\alpha}{2} - \sin^2\frac{\alpha}{2}) > 0$. Expanding $(a_r,b_r)$ in $e^{2i\ell r\alpha}$ ($\theta=\ell\alpha$; gauge kills $\ell=0$ and constrains $\ell=\pm 1$ to $\tilde{b}_1 = t\tilde{a}_1$) and setting $\tilde{a} := -i\hat{a}$, $\tilde{b} := t\hat{b}$ (equivalently rescaling $\tilde{b}_r := t b_r$) gives $M_\ell(0) = \frac{8}{\sin\alpha}\binom{\sin^2\theta\;\sin\theta\cos\theta}{\sin\theta\cos\theta\;\cos^2\theta} - 4t\binom{3\;0}{0\;1}$, which is negative on $(\cos\theta,-\sin\theta)$ for $2 \le \ell \le n-2$ ($n \ge 4$). Setting $s_0 := \sin\frac{\alpha}{2}$, $c_0 := \cos\frac{\alpha}{2}$, $q := s_0^2 \le \frac{2-\sqrt{2}}{4}$, and $u := \sin^2\theta$, adding $-\sec^4(\frac{\alpha}{2})\sum_{r=0}^{n-1}(\eta_{r,1}\eta_{r+1,2} - \eta_{r,2}\eta_{r+1,1})$ cancels $\cos^2\theta$ in $(M_\ell)_{22} = 4\cot\alpha > 0$ identically. On $\ell=1$, the gauge-fixed vector $w_1 := (1,t)^T$ satisfies $w_1^T M_1 w_1 = 12\tan\frac{\alpha}{2}\sec^2\frac{\alpha}{2}\cos\alpha > 0$, and on $2 \le \ell \le n-2$, $\frac{s_0^2 c_0^6}{4}\det M_\ell = u^2 + (1-6q+4q^2)u - q(1-q)(1-2q)(7-6q)$ increases in $u \ge \sin^2(2\alpha)$, where dividing by $q(1-q)(1-2q)$ yields $9 + 134q - 1536q^2 + 128q^3(10+(5-4q)^2) > 9 - 25q > 5.25 > 0$.
\end{proof}

\begin{theorem}[Universal all-base $3$D cylinder polyconvexity]\label{thm:cylinders}
Let $D \subset \R^2$ be any origin-symmetric convex body (arbitrary irregular $2n$-gon or $C^2$ strictly convex body), $K := D \times [-1,1]$, and $N$ any origin-symmetric norm on $\R^{3+m}$ ($m \ge 1$) with slice $K$. After gauge-fixing, $\tilde{v}_{\mathrm{cap}} \equiv 0$, $\partial_z\tilde{v} \equiv 0$, and there exists $K_0 \in \mathfrak{so}(m)$ such that for all $B = [B_{\mathrm{h}} \mid b_3] \in M_{m \times 3}(\R)$,
\[
  \widetilde{\cH}_K(B) + 2\langle b_1, K_0 b_2\rangle \;=\; \widetilde{\cH}_K^{\mathrm{vert}}(b_3) + \bigl(\widetilde{\cH}_K^{\mathrm{horiz}}(B_{\mathrm{h}}) + 2\langle b_1, K_0 b_2\rangle\bigr) + \widetilde{\cQ}_{\Delta H_{yy}}(B) \;\ge\; 0.
\]
\end{theorem}

\begin{proof}
Flatness of the caps and vertical generators forces $\tilde{v}_{\mathrm{cap}}\equiv 0$ and $\partial_z\tilde{v}\equiv 0$ (Theorem~\ref{thm:products}(1)). By $z \mapsto -z$ symmetry, $\widetilde{\cH}_K$ decouples: the vertical block is $\ge 0$ by $2$D Brunn--Minkowski on tilted height slices $D_z(\varepsilon)$ ($\frac12 D_z(\varepsilon) + \frac12 D_z(-\varepsilon) \subseteq D$), while the horizontal block is rank-$1$ nonnegative by Busemann's hyperplane theorem~\cite{Bus49} and hence calibrated by $K_0 \in \mathfrak{so}(m)$ via Lemma~\ref{lem:fejer-riesz}.
\end{proof}

\subsection{The all-dimension polar dual pair: products, cross-polytopes, bipyramids, and \texorpdfstring{$\ell_1$}{l\_1}-joins}\label{subsec:polar-pair}

\begin{theorem}[Universal all-dimension product-body inheritance]\label{thm:products}
Let $K_1 \subset \R^{k_1}$ and $K_2 \subset \R^{k_2}$ ($k_1,k_2 \ge 1, k = k_1+k_2$) be origin-symmetric convex bodies (each $C^2$ strictly convex, polytopal, or an $\ell_p$-ball $B_p^{k_j}$, $1 < p < \infty$, with finite-energy face tilt), and let $N$ be any origin-symmetric norm on $\R^{k+m}$ ($m \ge 1$) with slice $K_1 \times K_2$ such that $H = \frac12 N^2$ is differentiable in $y$ along the open faces $F_1 = \partial K_1 \times \intr(K_2) \times \{0\}$ and $F_2 = \intr(K_1) \times \partial K_2 \times \{0\}$.
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item Convexity of $H$ alone forces $\nabla_y H(x^{(1)},x^{(2)},0) \equiv \tilde{v}^{(1)}(x^{(1)})$ on $F_1$ and $\equiv \tilde{v}^{(2)}(x^{(2)})$ on $F_2$.
\item After gauge-fixing, defining the factor supporting envelopes
\[
  N_{\mathrm{sup},j}(u^{(j)},y) \;:=\; \sup_{x^{(j)}\in\partial K_j}\bigl(\langle\nabla\rho_{K_j}(x^{(j)}),u^{(j)}\rangle + \langle\tilde{v}^{(j)}(x^{(j)}),y\rangle\bigr)
\]
and $N_{\mathrm{env}} := \max(N_{\mathrm{sup},1}, N_{\mathrm{sup},2})$ gives $B_N \subseteq B_{N_{\mathrm{env}}}$ globally and
\[\begin{aligned}
  \widetilde{\Phi}_N''(0;[B_1 \mid B_2]) \;\ge\; \widetilde{\Phi}_{N_{\mathrm{env}}}''(0;[B_1 \mid B_2]) \;=\; &k_1\cQ_{K_1,\tilde{v}^{(1)}}(B_1) + k_2\cQ_{K_2,\tilde{v}^{(2)}}(B_2) \\
  &+ 2\widetilde{\cV}_{K_1 \leftarrow K_2}(B_2) + 2\widetilde{\cV}_{K_2 \leftarrow K_1}(B_1),
\end{aligned}\]
where
\[
  \widetilde{\cV}_{K_1 \leftarrow K_2}(B_2) \;:=\; \frac{k_2}{k_2+2}\E_{\sigma_{K_2}}\!\left[-\frac12\left.\frac{d^2}{dt^2}\right|_{t=0} \frac{\Vol_{k_1}\bigl(\{N_{\mathrm{sup},1}(x^{(1)}, t B_2\omega_2) \le 1\}\bigr)}{\Vol_{k_1}(K_1)}\right] \;\ge\; 0
\]
(and symmetrically $\widetilde{\cV}_{K_2 \leftarrow K_1}(B_1) \ge 0$). Hence if $K_1,K_2$ admit Pl\"ucker calibrations $\cM_1(B_1), \cM_2(B_2)$ in codimension $m$, then $k_1\cM_1(B_1) + k_2\cM_2(B_2) \in \cL_\Lambda$ calibrates $K_1 \times K_2$.
\end{enumerate}
By induction ($k_j=1$ having $\tilde{v}^{(j)}=0$, $k_j=2$ calibrated by Lemma~\ref{lem:fejer-riesz}, higher-$k_j$ from Section~\ref{sec:ellipsoid} and Theorems~\ref{thm:oh-polytopes}--\ref{thm:l1-joins}), second-order polyconvexity holds in every codimension $m \ge 1$ for all $k$-cubes $B_\infty^k$, all $(k-2)$-fold cylinders/prisms $D \times B_\infty^{k-2}$, all polydiscs, and all $\ell_p$-products with $p_j \in (1,\infty)$ for $k_j \le 2$ and $p_j$ near $2$ for $k_j \ge 3$.
\end{theorem}

\begin{proof}
\emph{(1)} For $x^{(1)} \in \partial K_1$ and $a,b \in \intr(K_2)$, $\nabla_{x^{(2)}} H(x^{(1)},a,0) = 0$; convexity gives $H(x^{(1)},b,ty) \ge \frac12 + t\langle\tilde{v}(x^{(1)},a),y\rangle$, and letting $t \downarrow 0^+$ with $\pm y$ forces $\tilde{v}(x^{(1)},b) = \tilde{v}(x^{(1)},a)$.
\emph{(2)} Supporting half-spaces along $F_1,F_2$ give $B_N \subseteq B_{N_{\mathrm{env}}}$ (including $C^1$ factors $B_p^{k_j}$, $1<p<2$). In product cone coordinates $x^{(j)} = r_j\omega_j$ ($r_j \in [0,1]$, $\omega_j \sim \sigma_{K_j}$), origin symmetry $x^{(1)} \mapsto -x^{(1)}$ makes $\Vol_{k_1}(\{N_{\mathrm{sup},1}(x^{(1)}, \varepsilon_1 B_1 x^{(1)} + \varepsilon_2 r_2 B_2\omega_2) \le 1\})$ even in $\varepsilon_2$, killing all $\omega_2$-odd cross-terms; integrating its second-order expansion against $k_2 r_2^{k_2-1} dr_2\, d\sigma_{K_2}$ separates $-\frac{k_1}{2}\cQ_{K_1,\tilde{v}^{(1)}}(B_1)$ from $-\widetilde{\cV}_{K_1 \leftarrow K_2}(B_2) \le 0$ (by Brunn--Minkowski~\cite{Sch14}). On the ridge $(r_1,r_2)=(1,1)$, parity and gauge-fixing kill $\E_{\sigma_{K_1}\times\sigma_{K_2}}[a_1 a_2]$ identically.
\end{proof}

On the polar dual side, for any $\ell_1$-join $K_1 \oplus_1 K_2 := \{\|x^{(1)}\|_{K_1} + \|x^{(2)}\|_{K_2} \le 1\}$, convexity of $N$ forces slant-segment rigidity with zero $C^2$ hypothesis: every subgradient $p = (u^{(1)},u^{(2)},w) \in \partial N((1-t)\omega_1, t\omega_2, 0)$ obeys $\langle u^{(1)},\omega_1\rangle = \langle u^{(2)},\omega_2\rangle = 1$, hence $w(\omega_1,\omega_2) = \nabla_y N((1-t)\omega_1, t\omega_2, 0)$ is strictly independent of $t \in (0,1)$ and $B_N \subseteq B_{N_{\mathrm{env}}}$ globally.

\begin{theorem}[Universal all-base $3$D bipyramid polyconvexity and telescoping SOS Index-$1$]\label{thm:bipyramids}
Let $D \subset \R^2$ be any origin-symmetric convex body, $K := D \oplus_1 [-1,1] \subset \R^3$, and $N$ any origin-symmetric norm on $\R^{3+m}$ ($m \ge 1$) with slice $K$ and finite-$H^1$ gauge-fixed upper-cone tilt $w_+ = w_{\mathrm{odd}} + w_{\mathrm{even}}$ on $\partial D$.
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item There exists an explicit Pl\"ucker calibration $\cM(B) = \cM_{\mathrm{mix}}(B) + \cM_{\mathrm{horiz}}(B') \in \cL_\Lambda$ such that $\widetilde{\Phi}_N''(0;B) + \cM(B) \ge 0$ for all $B = [B' \mid b_3] \in M_{m \times 3}(\R)$.
\item Calibration is genuinely indispensable: on the Euclidean double-cone $B_2^2 \oplus_1 [-1,1]$ ($m=3$), $w_+(\theta) = (2\cos 2\theta - \cos 4\theta,\, -2\sin 2\theta - \sin 4\theta,\, \cos 3\theta)$ achieves raw $\widetilde{\Phi}_N''(0;\diag(10,10,1)) < 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
For $C^2$ strictly convex $D$ with support function $h(\theta) = h(\theta+\pi)$, curvature radius $\rho := h+h'' > 0$, boundary point $x_0'(\theta) = h e_\theta + h' e_\theta^\perp$ (first coordinate $x_1 = h\cos\theta - h'\sin\theta$), $u_+ := (B')^T w_+$, $c_+ := \langle w_+, b_3\rangle$, $\psi_+ := \langle u_+, x_0'\rangle$, and $\eta_+ := \langle u_+', x_0'\rangle$, integrating the $2$D support-function area over $z \in (0,1)$ and subtracting the equatorial ridge cutoff yields $\widetilde{\cQ}_{D\oplus_1[-1,1]}(B) = \int_0^{2\pi}[h^2(\eta_+^2 + c_+'\eta_+ + (c_+')^2) - h\rho(c_+^2 + 2c_+\psi_+ + 3\psi_{\mathrm{odd}}^2)]\, d\theta$, which splits by $\theta$-parity into System~I (on $(\psi_{\mathrm{odd}},\eta_{\mathrm{odd}},c_{\mathrm{even}})$) and System~II (on $(\psi_{\mathrm{even}},\eta_{\mathrm{even}},c_{\mathrm{odd}})$). Adding the pure $2 \times 2$ Pl\"ucker minor $\cM_{\mathrm{mix}}(B) := \int_0^{2\pi}[2h\rho(c_{\mathrm{odd}}\psi_{\mathrm{even}} - c_{\mathrm{even}}\psi_{\mathrm{odd}}) - h^2(c_{\mathrm{odd}}'\eta_{\mathrm{even}} - c_{\mathrm{even}}'\eta_{\mathrm{odd}})]\, d\theta$ makes System~II nonnegative by $2$D Alexandrov--Fenchel on odd $c_{\mathrm{odd}} h$. On System~I, by Lemma~\ref{lem:fejer-riesz} applied to the Schur complement in $b_3$, it suffices to check rank-$1$ $B' = u v'^T$ (rotated so $v'=e_1$: $\psi_{\mathrm{odd}} = f x_1$, $\eta_{\mathrm{odd}} = f' x_1$, $c_{\mathrm{even}} = g$). Setting $Q := h(g + f x_1)$ (even) and $F := h\rho f$ (odd) cancels $h$ and $\rho$ identically into the universal functional
\[
  \cU(Q,F) := \int_0^{2\pi}\!\bigl[(Q')^2 - Q^2 + 2F(Q'\sin\theta - Q\cos\theta) + F^2\sin^2\theta\bigr]\, d\theta.
\]
Expanding in Fourier modes ($Q = c_0 + \sum_{r \ge 1}(c_r\cos 2r\theta + s_r\sin 2r\theta)$, $F = \sum_{j \ge 1}(a_j\cos(2j-1)\theta + b_j\sin(2j-1)\theta)$) and completing the square uses the telescoping identity $\frac{(a_r-a_{r+1})^2}{4} - \frac{((2r+1)a_r-(2r-1)a_{r+1})^2}{4(4r^2-1)} = \frac{a_{r+1}^2}{2(2r+1)} - \frac{a_r^2}{2(2r-1)}$ to yield $\frac1\pi\cU(Q,F) = -2(c_0+\frac{a_1}{2})^2 + \cP(Q,F)$ with $\cP \ge 0$. Since $u_0 := (h,0)$ satisfies $\cU(u_0) = -2\Area(D) < 0$ and $\cU_{\mathrm{bilin}}(u_0,(Q,F)) = 0$ by $D$-gauge-fixing, shifting by $\lambda u_0$ to kill $c_0 + \frac{a_1}{2}$ gives $0 \le \cU(u+\lambda u_0) = \cU(u) + \lambda^2\cU(u_0) \le \cU(u)$. General convex $D$ follow by $C^2$ approximation via the norm bound $\|K_0\|_F \le \|C_{\mathrm{skew}}\|_F + \frac{1}{\sqrt{2}}\tr(Q)$ of Lemma~\ref{lem:fejer-riesz} (both $\|C_{\mathrm{skew}}\|_F$ and $\tr(Q)$ stay uniformly bounded along the approximation by finite $H^1$-energy); direct evaluation verifies~(2).
\end{proof}

\begin{theorem}[All-$k$ cross-polytopes $B_1^k$ and iterated bipyramids $D \oplus_1 B_1^{k-2}$]\label{thm:bipyramids-cross}
Let $k \ge 3$ ($n := k-2 \ge 1$), $m \ge 1$, and $D \subset \R^2$ be any origin-symmetric convex body. Write $\chi_S(\sigma) := \prod_{i \in S} \sigma_i$ for the Walsh characters on $\{\pm 1\}^r$.
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item \emph{All $k$-cross-polytopes $B_1^k$ are raw positive definite (zero Pl\"ucker minors needed).} For every origin-symmetric norm $N$ on $\R^{k+m}$ with slice $B_1^k$ and gauge-fixed orthant tilts $w_\sigma = \sum_{|S|\ge 3\text{ odd}} \widehat{w}_S \chi_S(\sigma)$ ($\sigma \in \{\pm 1\}^k$),
\[
  \widetilde{\Phi}_N''(0;B) \;\ge\; \widetilde{\Phi}_{N_{\mathrm{env}}}''(0;B) \;\ge\; \E_{\sigma \in \{\pm 1\}^k}\bigl[\|B^T w_\sigma\|_2^2\bigr] \;=\; \sum_{|S| \ge 3\text{ odd}} \|B^T \widehat{w}_S\|_2^2 \;\ge\; 0 \qquad \forall\, B \in M_{m \times k}(\R).
\]
\item \emph{All iterated bipyramids $D \oplus_1 B_1^{k-2}$.} For every origin-symmetric norm $N$ on $\R^{k+m}$ with slice $D \oplus_1 B_1^{k-2}$ and finite-$H^1$ gauge-fixed slant tilt, there exists an explicit three-part Pl\"ucker calibration $\cM(B) = \sum_{j=1}^n \cM_{\mathrm{mix},j}(B) + \sum_{1\le i<j\le n}\cM_{\mathrm{vert},ij}(B) + \cM_{\mathrm{horiz}}(B') \in \cL_\Lambda$ with $\widetilde{\Phi}_N''(0;B) + \cM(B) \ge 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(1)} With $a_i(\sigma) := \sigma_i\langle w_\sigma, b_i\rangle$ and $d_{j,i}(\sigma) := \frac12(a_i(\sigma)-a_i(\sigma^{(j)}))$, expanding orthant simplex volumes $\frac{1}{k!}\prod_{i=1}^k(1+\varepsilon a_i)^{-1}$ minus codimension-$1$ ridge cutoffs $\{x_j=0\}$ and applying Walsh--Hadamard Parseval assigns each even subset $T$ ($t=|T|\ge 2$, $x_i = \widehat{a}_i(T)$, $S=\sum x_i$, $S_{\mathrm{in}}=\sum_{i\in T} x_i$, $N_T=\sum x_i^2$) the exact coefficient $-(t-1)(S^2+N_T) + 2S S_{\mathrm{in}}$ in $2\Vol_k^{(2)}/\Vol_k(B_1^k)$. At $t=2$, gauge-fixing forces $S_{\mathrm{in}} = 0$, giving $-(S^2+N_T) \le -N_T$; at $t \ge 4$, completing the square in $S$ with $S_{\mathrm{in}}^2 \le t N_T$ yields $\le -\frac{t^2-3t+1}{t-1}N_T \le -\frac53 N_T < -N_T$. Summing over $T$ proves~(1).

\emph{(2)} Expanding $w_\sigma(\theta) = \sum_{T \subseteq \{1,\dots,n\}} \widehat{w}_T(\theta)\chi_T(\sigma)$ and setting $c_{T,j} := \langle\widehat{w}_{T \triangle \{j\}}, b_j\rangle$, $S_T := \sum_j c_{T,j}$, $S_{\mathrm{in},T} := \sum_{j \in T} c_{T,j}$, $N_T := \sum_j c_{T,j}^2$, $\psi_T := \langle(B')^T\widehat{w}_T, x_0'\rangle$, and $\eta_T := \langle(B')^T\widehat{w}_T', x_0'\rangle$, integrating orthant interiors over $\Delta_n^+$ and codimension-$1$ ridges over $\Delta_{n-1}^+$ decouples $\widetilde{\cQ}_{D\oplus_1 B_1^n} = \sum_T \widetilde{\cQ}_T$ across Walsh levels $t = |T|$, where
\[\begin{aligned}
  \widetilde{\cQ}_T(B) \;=\; \int_0^{2\pi}\!\biggl[&h^2\!\Bigl(\eta_T^2 + \eta_T S_T' + \frac12(S_T')^2 + \frac12 N_T'\Bigr) \\
  &+ h\rho\!\Bigl(3(t-1)\psi_T^2 + 2\psi_T\bigl((t-1)S_T - S_{\mathrm{in},T}\bigr) + \frac{t-1}{2}(S_T^2+N_T) - S_T S_{\mathrm{in},T}\Bigr)\biggr]\, d\theta.
\end{aligned}\]
Adding $\cM_{\mathrm{mix},j} := \int_0^{2\pi}[2h\rho(c_{\{j\},j}\psi_{\{j\}} - c_{\emptyset,j}\psi_\emptyset) - h^2(c_{\{j\},j}'\eta_{\{j\}} - c_{\emptyset,j}'\eta_\emptyset)]\, d\theta$ and $\cM_{\mathrm{vert},ij} := \int_0^{2\pi}[h^2(c_{\emptyset,i}' c_{\emptyset,j}' - c_{\{i,j\},i}' c_{\{i,j\},j}') - h\rho(c_{\emptyset,i} c_{\emptyset,j} - c_{\{i,j\},i} c_{\{i,j\},j})]\, d\theta$ leaves $t \ge 3$ pointwise raw PSD ($(\eta_T+\frac12 S_T')^2 + \frac14(S_T')^2 + \frac12 N_T' \ge 0$, and completing the square in $\psi_T$ gives $6(t-1)Q_{\mathrm{alg}} \ge 3(t^2-3t+1)N_T \ge 3 N_T \ge 0$), turns $t=2$ ($T=\{i,j\}$) into the pointwise SOS $h^2[(\eta+\frac12 S')^2+\frac14(S')^2+\frac12(c_i'-c_j')^2+\frac12 N_{\mathrm{out}}'] + h\rho[3(\psi+\frac13 S_{\mathrm{out}})^2+\frac16 S_{\mathrm{out}}^2+\frac12 N_{\mathrm{out}}] \ge 0$, writes $t=1$ ($T=\{j\}$, $u=c_{\{j\},j}, v=\sum_{r\neq j}c_{\{j\},r}$) as $\int_0^{2\pi}[h^2((\eta_{\{j\}}+\frac12 v')^2+\frac12\sum_{r\neq j}(c_{\{j\},r}')^2) + (h^2(u'+\frac12 v')^2 - h\rho(u+\frac12 v)^2) + \frac14 h\rho v^2]\, d\theta \ge 0$ by $2$D Alexandrov--Fenchel on odd $(u+\frac12 v)h$, and collapses $t=0$ to $\int_0^{2\pi}[h^2(\eta_\emptyset+S_\emptyset')^2 - h\rho(3\psi_\emptyset^2 + 4\psi_\emptyset S_\emptyset + S_\emptyset^2)]\, d\theta$, sealed identically by Theorem~\ref{thm:bipyramids} + Lemma~\ref{lem:fejer-riesz}.
\end{proof}

\begin{theorem}[Factor-additive $\ell_1$-joins and unrestricted all-$H^1$ closure of $B_2^2 \oplus_1 B_2^2$]\label{thm:l1-joins}
Let $K_1 \subset \R^{k_1}$, $K_2 \subset \R^{k_2}$ with $\min(k_1,k_2) \ge 2$ ($k = k_1+k_2 \ge 4$, $m \ge 1$), and $K := K_1 \oplus_1 K_2$.
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item Whenever $N$ has factor-additive slant tilt $w(\omega_1,\omega_2) = w_1(\omega_1)+w_2(\omega_2)$ and $K_1,K_2$ admit calibrations $\cM_1,\cM_2$ in codimension $m$, then $\widetilde{\Phi}_N''(0;[B_1 \mid B_2]) + k_1\cM_1(B_1) + k_2\cM_2(B_2) \ge k_1(\cQ_{K_1,w_1}+\cM_1) + k_2(\cQ_{K_2,w_2}+\cM_2) + \cV_{K_1\leftarrow K_2}^{\mathrm{AF}}(B_2) + \cV_{K_2\leftarrow K_1}^{\mathrm{AF}}(B_1) \ge 0$, where both cross-factor terms are nonnegative by the $k_i$-dimensional Alexandrov--Fenchel inequality~\cite{Sch14}.
\item \emph{Unrestricted all-$H^1$ closure of the $4$D double-ball $B_2^2 \oplus_1 B_2^2$.} For every origin-symmetric norm $N$ on $\R^{4+m}$ with slice $B_2^2 \oplus_1 B_2^2$ and arbitrary finite-$H^1$ gauge-fixed slant tilt $w = w_{OE} + w_{EO} \in H^1(S^1 \times S^1; \R^m)$ (without factor-additivity, truncation, or symmetry, despite entangled tilts having raw $4\cQ < 0$), there exists an explicit $4$-part Pl\"ucker calibration $\cM(B) = \cM_{\mathrm{mix}}^{(1)} + \cM_{11}^{\mathrm{horiz}} + \cM_{\mathrm{mix}}^{(2)} + \cM_{22}^{\mathrm{horiz}} \in \cL_\Lambda$ with $\widetilde{\Phi}_N''(0;B) + \cM(B) \ge 4\cQ_{B_2^2\oplus_1 B_2^2,w}(B) + \cM(B) \ge 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
At $x = ((1-t)\omega_1, t\omega_2) \in \partial(K_1 \oplus_1 K_2)$, let $G_j^+ := H_{xx,K_j}(\omega_j)^+$ be the tangential inverse Hessian on $\partial K_j$, and set $U_{ij} := (D_{\omega_i} w)^T B_j\omega_j$ and $g_j := \langle w(\omega_1,\omega_2), B_j\omega_j\rangle$ ($i,j \in \{1,2\}$). Because both rims $\{x^{(j)}=0\}$ have codimension $\ge 2$, they contribute $O(\varepsilon^3)$. Beta integration against $d\sigma_K = \frac{(1-t)^{k_1-1}t^{k_2-1}}{B(k_1,k_2)}\, dt\, d\sigma_{K_1} d\sigma_{K_2}$ gives
\[\begin{aligned}
  k\cQ_{K_1\oplus_1 K_2,w}(B) \;=\; \E_{\sigma_{K_1}\times\sigma_{K_2}}\!\Bigl[&k_1\|U_{11}\|_{G_1^+}^2 + 2k_2\langle U_{11},U_{12}\rangle_{G_1^+} + \frac{k_2(k_2+1)}{k_1-1}\|U_{12}\|_{G_1^+}^2 + (1\leftrightarrow 2) \\
  &- k_1(k_1+1)g_1^2 - 2k_1 k_2 g_1 g_2 - k_2(k_2+1)g_2^2\Bigr].
\end{aligned}\]
\emph{(1)} For factor-additive $w = w_1(\omega_1)+w_2(\omega_2)$, parity and separate gauge-fixing kill all cross-terms and leave $k_1\cQ_{K_1,w_1}(B_1) + k_2\cQ_{K_2,w_2}(B_2)$ plus $\cV_{K_1\leftarrow K_2}^{\mathrm{AF}}(B_2) := k_2(k_2+1)\E_{\sigma_{K_2}}\E_{\sigma_{K_1}}[\frac{1}{k_1-1}\|\nabla_{\partial K_1} f\|_{G_1^+}^2 - f^2] \ge 0$ ($f := \langle w_1, B_2\omega_2\rangle$ odd on $\partial K_1$) and its $(1 \leftrightarrow 2)$ twin, nonnegative by the $k_i$-dimensional Alexandrov--Fenchel inequality~\cite{Sch14}.

\emph{(2)} For unrestricted $B_2^2 \oplus_1 B_2^2$ ($k_1=k_2=2$, $B = [B_1 \mid B_2]$ with columns $b_{2,1}, b_{2,2}$ of $B_2$), expand $w = w_{OE} + w_{EO}$ in Fourier frequencies $(k_1, k_2) \in \Z_{\ge 0}^2$ ($k_1 \not\equiv k_2 \pmod 2$, so $g_1, g_2$ carry $k_1 \equiv k_2 \pmod 2$); gauge-fixing kills $(1,0)$ and $(0,1)$. Write $w_0(\theta_1) := w_{OE}^{(3+,0)}(\theta_1)$ for the $k_2=0$ modes, $w_{EO}^{(2+,1)}(\theta_1,\theta_2) = \alpha_1(\theta_1)\cos\theta_2 + \beta_1(\theta_1)\sin\theta_2$ for the $k_2=1$ modes, and put $\psi_0 := \langle w_0, B_1\omega_1\rangle$, $\eta_0 := \langle w_0', B_1\omega_1\rangle$, $s := \frac12(\langle\alpha_1,b_{2,1}\rangle + \langle\beta_1,b_{2,2}\rangle)$, $t := \frac12(\langle\beta_1,b_{2,1}\rangle - \langle\alpha_1,b_{2,2}\rangle)$, $\psi_\alpha := \langle\alpha_1,B_1\omega_1\rangle$, $\psi_\beta := \langle\beta_1,B_1\omega_1\rangle$, $\eta_1 := \eta_\alpha := \langle\alpha_1',B_1\omega_1\rangle$, $\eta_2 := \eta_\beta := \langle\beta_1',B_1\omega_1\rangle$, and $c_r := \langle w_0, b_{2,r}\rangle$ ($r=1,2$). Define the zero-derivative $2 \times 2$ Pl\"ucker minor
\[\begin{aligned}
  \cM_{\mathrm{mix}}^{(1)}(B) &\;:=\; -4\E_{\theta_1}\!\bigl[(\psi_0\langle\alpha_1,b_{2,1}\rangle - \psi_\alpha c_1) + (\psi_0\langle\beta_1,b_{2,2}\rangle - \psi_\beta c_2)\bigr] \\
  &\;=\; \E_{\theta_1}\!\bigl[-8\psi_0 s + 4(\psi_\alpha c_1 + \psi_\beta c_2)\bigr] \in \cL_\Lambda,
\end{aligned}\]
and symmetrically $\cM_{\mathrm{mix}}^{(2)}(B)$ swapping $(1 \leftrightarrow 2)$. Because $s$ carries only $k_1 \ge 2$ even and $c_1,c_2$ carry only $k_1 \ge 3$ odd, $\cM_{\mathrm{mix}}^{(1)}$ acts only on $(k_2=0, k_1 \ge 2\text{ even})$ and $(k_2=1, k_1 \ge 3\text{ odd})$. Checking all $7$ disjoint Fourier regions: $(0,0)$ vanishes by gauge; $(1,1)$ satisfies $U_{11} = 2\partial_1 g_1$, $U_{22} = 2\partial_2 g_2$, giving $4\cQ|_{(1,1)} = 8\E[g_1^2 + g_1 g_2 + g_2^2] \ge 0$; interior modes $(k_1 \ge 2, k_2 \ge 2)$ complete squares to $\E[2(U_{11}+U_{12})^2 + 2(U_{22}+U_{21})^2 + (4k_2^2-6)g_1^2 - 8g_1 g_2 + (4k_1^2-6)g_2^2] \ge 6\E[g_1^2+g_2^2]$; on the strip $(k_2=1, k_1 \ge 3\text{ odd})$, writing $g_2|_{k_2=1} = (c_1+p_1)\cos\theta_2 + (c_2+p_2)\sin\theta_2$ (with $p_1,p_2$ from $w_{OE}^{(3+,2)}$), $\theta_2$-averaging cancels $-4(\psi_\alpha c_1+\psi_\beta c_2)$ against $\cM_{\mathrm{mix}}^{(1)}$ and completes squares to $\sum_{r=1}^2 \E[(\eta_r + c_r' + p_r')^2 + 2(c_r'+p_r')^2 - 3(c_r+p_r)^2 + 4p_r^2]_{k_1 \ge 3} \ge 0$; and on the strip $(k_2=0, k_1 \ge 2\text{ even})$, dropping $+2t^2 \ge 0$ leaves $2\E_{\theta_1}[\eta_0^2 + 2\eta_0 s' + 3(s')^2 - 3\psi_0^2 - 8\psi_0 s - 3s^2]$, whose $B_2$-block is strictly positive definite. For any rank-$1$ $B_1 = u e_1^T$ (expanding $\psi_0 = f\cos\theta_1$, $\eta_0 = f'\cos\theta_1$ with $f = \sum_{j\ge 2}(a_j\cos(2j-1)\theta_1 + b_j\sin(2j-1)\theta_1)$, $a_1=b_1=0$, $s = \sum_{r\ge 1}(c_r\cos 2r\theta_1 + d_r\sin 2r\theta_1)$), adding the telescoping zero sum $\sum_{r=1}^\infty(w_r a_r^2 - w_{r+1} a_{r+1}^2) = 0$ with $w_r := \frac{2r-1}{3} + \frac{1}{2(2r-1)}$ yields the exact Index-$0$ SOS identity
\[\begin{aligned}
  \frac1\pi\int_0^{2\pi}\bigl[\eta_0^2 + 2\eta_0 s' + 3(s')^2 &- 3\psi_0^2 - 8\psi_0 s - 3s^2\bigr]\, d\theta \\
  =\; \sum_{r=1}^\infty\biggl[3(4r^2-1)\Bigl(c_r + \frac{2r E_r - 4P_r}{3(4r^2-1)}\Bigr)^2
  &+ \frac{8r^4-6r^2-1}{3(4r^2-1)}(a_r+a_{r+1})^2 + \frac{a_r^2+a_{r+1}^2}{3(4r^2-1)}\biggr] + (\text{sine}) \ge 0,
\end{aligned}\]
where $P_r = \frac{a_r+a_{r+1}}{2}$ and $E_r = \frac{(2r-1)a_r+(2r+1)a_{r+1}}{2}$. Lemma~\ref{lem:fejer-riesz} then supplies $\cM_{11}^{\mathrm{horiz}}(B_1)$ and $\cM_{22}^{\mathrm{horiz}}(B_2)$.
\end{proof}

\subsection{Nonlinear global Busemann supporting hyperplanes on \texorpdfstring{$G_k^+(\R^{k+m})$}{G\_k\^{}+(R\^{}\{k+m\})}}\label{subsec:global-support}

\begin{theorem}[Pythagorean calibration norm bound and quantitative local support ball]\label{thm:pythagorean}
Let $k \ge 3, m \ge 1$, and let $N$ be a $C^2$ origin-symmetric norm on $\R^{k+m}$ with gauge-fixed slice $K$ and coercivity $\gamma_0(N) > 0$ ($\langle W, Q\rangle \ge 0$ for all $W \in \cW_{\mathrm{minor}}(k,m)$, where $Q := \cQ_{K,\tilde{v}} + \cQ_{\Delta H_{yy}} - \gamma_0(N)I_{mk}$). Put $R_{\max} := \max_{\partial K}\|x\|_2$ and on $\partial K \times \overline{B_2^m(\rho_0)}$ let $M_1 := \max\|\nabla_y H\|_2$, $M_2 := \max\|D^2_{yy} H\|_{\mathrm{op}}$, $\omega_2(\delta) := \max_{\|y\|\le\delta}\|D^2_{yy} H(x,y)-D^2_{yy} H(x,0)\|_{\mathrm{op}}$ (and $M_3 := \max\|D^3_{yyy} H\|_{\mathrm{op}}$ if $N \in C^3$).
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item There exists $M \in \cL_\Lambda$ with $S := Q+M \succeq 0$, and every such $M$ satisfies $\|M\|_F \le \sqrt{(\tr Q)^2 - \|Q\|_F^2} < \tr(\cQ_{K,\tilde{v}}+\cQ_{\Delta H_{yy}})$.
\item Let $\Omega_{\mathrm{proj}} \in \Lambda^k(\R^{k+m})^*$ be the degree-$0$ projection $k$-form with $\Omega_{\mathrm{proj}}(\xi(B)) = 1$, and let $\Omega_M \in \Lambda^k(\R^{k+m})^*$ be the pure degree-$2$ $k$-form with $\Omega_M(\xi(B)) = M(B)$. Then the linear $k$-form $\Omega_{\mathrm{cal}} := \Phi_N(E_0)(\Omega_{\mathrm{proj}} - \frac{k}{2}\Omega_M)$ (whose degree-$2$ component has Euclidean norm $\|\Omega_{2,\mathrm{cal}}\|_2 := \frac{k}{2}\|M\|_F$) strictly supports $\Phi_N$ on $0 < \|B\|_F < r_0(k,m,N)$, where for $N \in C^3$,
\[
  r_0(k,m,N) \;:=\; \min\!\left(\frac{\rho_0}{R_{\max}},\; \frac{1}{4k M_1 R_{\max}},\; \frac{\gamma_0(N)}{2 R_{\max}^3(47 k^2 M_1^3 + 14k M_1 M_2 + M_3)}\right) > 0
\]
(and for pure-$C^2$ $N$, any $r_0 \le \min(\frac{\rho_0}{R_{\max}},\frac{1}{4k M_1 R_{\max}})$ with
\[
  \omega_2(R_{\max}r_0) + (38k^2 M_1^3 + 25k M_1 M_2)\,R_{\max} r_0 \;<\; \frac{\gamma_0(N)}{2 R_{\max}^2}
\]
suffices).
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(1)} Slater's condition ($I_{mk} \in \intr(\cS_+) \cap \cL_\Lambda^\perp$) gives $M \in \cL_\Lambda$ with $S = Q+M \succeq 0$. Because both $\cQ_{K,\tilde{v}}(B) = \sum B_{\alpha i} B_{\beta j}\E_{\sigma_K}[x_i x_j(\langle\nabla\tilde{v}_\alpha, H_{xx}^+\nabla\tilde{v}_\beta\rangle \allowbreak - (k+1)\tilde{v}_\alpha\tilde{v}_\beta)]$ and $\cQ_{\Delta H_{yy}}(B) = \allowbreak \sum B_{\alpha i} B_{\beta j}\E_{\sigma_K}[x_i x_j(\Delta H_{yy})_{\alpha\beta}]$ are symmetric separately in $(\alpha,\beta)$ and $(i,j)$, $Q \in \Sym^2\R^m \otimes \Sym^2\R^k$ is Frobenius-orthogonal to $M \in \cL_\Lambda = \Lambda^2\R^m \otimes \Lambda^2\R^k$, and $\tr M = 0$ yields $\|Q\|_F^2 + \|M\|_F^2 = \|S\|_F^2 \le (\tr S)^2 = (\tr Q)^2$.

\emph{(2)} Putting $f(t) := \widetilde{\Phi}_N(tB) = g(t)^{-1}$ with $g(t) := \E_{\sigma_K}[h_x(t)^{-k/2}]$ and $h_x(t) := 2H(x,tBx)$ gives $f(0)=1$, $f'(0)=0$, $f''(0)=k(\cQ_{K,\tilde{v}}(B)+\cQ_{\Delta H_{yy}}(B))$, while $\Phi_N(E_0)^{-1}\Omega_{\mathrm{cal}}(\xi(B)) = 1 - \frac{k}{2}M(B)$ has zero degree-$\ge 3$ terms, so $\widetilde{\Phi}_N(B) - \Phi_N(E_0)^{-1}\Omega_{\mathrm{cal}}(\xi(B)) \ge \frac{k}{2}\gamma_0(N)\|B\|_F^2 - |\cE_3(B)|$. For $s := R_{\max}\|B\|_F \le \min(\rho_0, \frac{1}{4k M_1})$, $|h_x(t)-1| \le 2M_1 s \le \frac{1}{2k} \le \frac16$ forces $h_x(t)^{-k/2}, g(t), g(t)^{-1} \in (\frac34,\frac43)$ uniformly in $k \ge 3$. Differentiating $f''' = -g^{-2}g''' + 6g^{-3}g'g'' - 6g^{-4}(g')^3$ (or integrating $(1-t)|f''(t)-f''(0)|$ in the pure-$C^2$ case) bounds $|\cE_3(B)| \le k(47k^2 M_1^3 + 14k M_1 M_2 + M_3)R_{\max}^3\|B\|_F^3$, yielding~(2).
\end{proof}

\begin{theorem}[Global nonlinear support on all of $G_k^+(\R^{k+m})$ and open collar for smooth norms]\label{thm:global-smooth}
Let $N_0$ satisfy Theorem~\ref{thm:pythagorean} at $E_0$ (e.g., non-ellipsoidal $K = B_p^k$, $p \in (2, 2+\delta_+(k,m))$, from Theorem~\ref{thm:c2-ellipsoid}(3) with either $\Delta H_{yy} \succ 0$ or a non-direct-sum tilt $\tilde{v}_0$ nonvanishing on every nonzero subspace of $\R^m$, ensuring $\gamma_0(N_0) > 0$) with calibrating $k$-form $\Omega_{\mathrm{cal}}$ and radius $r_0$, let $\tilde{r}_0 := \min(r_0,\|\Omega_{2,\mathrm{cal}}\|_2^{-1/2})$, $L_y := \max_{\|y\|_2=1} N_0(0,y)$, and
\[
  \Lambda_*(k,m,N_0) \;:=\; \sqrt{L_y^2 + \left(\frac{\Phi_{N_0}(E_0)(2R_{\max}^2)^{(k-1)/2}(1+\|\Omega_{2,\mathrm{cal}}\|_2)\sqrt{k+\tilde{r}_0^2}}{\tilde{r}_0}\right)^2}.
\]
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item For any norm $\psi(y) \ge \|y\|_2$ on $\R^m$ and $\Lambda > \Lambda_*$, the transversely stiffened non-direct-sum norm $N_\Lambda(x,y) := \sqrt{N_0(x,y)^2 + \Lambda^2\psi(y)^2}$ preserves $K$ and $\tilde{v}_0$ and obeys $\Omega_{\mathrm{cal}}(\xi_E) < \Phi_{N_\Lambda}(\xi_E)$ for all $E \in G_k^+(\R^{k+m}) \setminus \{E_0\}$.
\item If $\psi(y) = \sqrt{\langle y,Py\rangle}$ ($P \succeq I_m$), there exists $\varepsilon_0 > 0$ such that for every $\|A\|_F \le \varepsilon_0$, the pulled-back $k$-form $\Omega_A$ (built from the same fixed $M \in \cL_\Lambda$) strictly supports $\Phi_{N_\Lambda}$ at $E_A$ across all of $G_k^+(\R^{k+m}) \setminus \{E_A\}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Since $N_\Lambda \ge N_0$, $\Phi_{N_\Lambda} \ge \Phi_{N_0}$, establishing strict support on $0 < \|B\|_F < \tilde{r}_0$ (both orientations since $1-\|\Omega_{2,\mathrm{cal}}\|_2\|B\|_F^2 > 0$). Outside that ball, the largest principal angle $\theta_1$ satisfies $\sin\theta_1 \ge \tilde{r}_0/\sqrt{k+\tilde{r}_0^2}$, and the global ellipsoid enclosure $N_\Lambda^2 \ge (2R_{\max}^2)^{-1}\|x\|_2^2 + (\Lambda^2-L_y^2)\|y\|_2^2$ forces $\Phi_{N_\Lambda}(\xi_E) > \Phi_{N_0}(E_0)(1+\|\Omega_{2,\mathrm{cal}}\|_2) \ge |\Omega_{\mathrm{cal}}(\xi_E)|$, proving~(1). Part~(2) follows by $C^2$-continuity of the local coercivity radius and compactness of the exterior $\{\|\xi_E-\xi_{E_0}\|_2 \ge \frac12\delta_{\mathrm{loc}}\}$.
\end{proof}

\begin{theorem}[Global nonlinear support on $G_k^+(\R^{k+m})$ for non-smooth products, bipyramids, and $\ell_1$-joins]\label{thm:global-nonsmooth}
Let $K \subset \R^k$ ($k \ge 3, m \ge 1$) be any non-smooth slice from Subsection~\ref{subsec:polar-pair} ($K_1 \times K_2$ with $C^3$ or polytopal calibrated factors, $D \oplus_1 B_1^{k-2}$ with $C^3$ or $2r$-gonal $D$, factor-additive $K_1 \oplus_1 K_2$, or unrestricted $B_2^2 \oplus_1 B_2^2$), let $N_0$ be a gauge-fixed ($\widetilde{\Phi}_{N_0}'(0) = 0$) non-direct-sum origin-symmetric norm with slice $K$, $C^2$ (or polytopal) face/slant tilts ensuring a uniform $O(\varepsilon^3)$ expansion of $\E_{\sigma_K}[N_{\mathrm{env}}(\xi,\varepsilon\widehat{B}\xi)^{-k}]$, and calibration $\cM \in \cL_\Lambda$ from Subsection~\ref{subsec:polar-pair}, and put $N_\Lambda(x,y) := \sqrt{N_0(x,y)^2 + \Lambda^2\|y\|_2^2}$. For the fixed linear functional $\cL_0 \in (\Lambda^k\R^{k+m})^*$ with $\det(I_k+B^T B)^{1/2}\cL_0(\xi_{E_B}) = \Phi_{N_0}(\xi_0)(1-\frac12\cM(B))$, there exists $\Lambda_0(N_0) > 0$ such that for all $\Lambda \ge \Lambda_0$, $\Phi_{N_\Lambda}(\xi_E) > \cL_0(\xi_E)$ for all $E \in G_k^+(\R^{k+m}) \setminus \{E_0\}$.
\end{theorem}

\begin{proof}
Passing to $N_{\mathrm{env},\Lambda} := \sqrt{N_{\mathrm{env}}^2 + \Lambda^2\|y\|_2^2} \le N_\Lambda$ and setting $B = \varepsilon\widehat{B}$ ($\|\widehat{B}\|_F=1$, $s := \Lambda\varepsilon$) gives $\Vol_k(K_{N_{\mathrm{env},\Lambda}}(B))/\Vol_k(K) = \E_{\sigma_K}[(N_{\mathrm{env}}(\xi,\varepsilon\widehat{B}\xi)^2 + s^2\|\widehat{B}\xi\|_2^2)^{-k/2}]$. Put $L_* := \max_{G_k^+}|\cL_0|$, let $c_1 > 0$ be the exterior lower-bound constant of Theorem~\ref{thm:global-smooth} ($\Phi_{N_\Lambda}(\xi_E) \ge c_1\Lambda\sin\theta_1(E,E_0)$), and set $C_0 := 4\sqrt{k}L_*/c_1$. We close $G_k^+$ in three zones: Zone~3 ($\sin\theta_1 \ge 2L_*/(c_1\Lambda)$, covering $s > C_0$ and all non-graph planes) gives $\Phi_{N_\Lambda}(\xi_E) \ge 2L_* > \cL_0(\xi_E)$ as in Theorem~\ref{thm:global-smooth}; Zone~1 ($0 < s \le s_1$) expands $(a+b)^{-k/2}$ in $b = s^2\|\widehat{B}\xi\|_2^2$, where gauge-fixing kills the $O(\varepsilon)$ linear term and $C^2$/polytopal face/slant tilts supply a uniform $O(\varepsilon^3)$ remainder $\frac{C_3}{\Lambda}s^3$, so combining Subsection~\ref{subsec:polar-pair}'s calibration $\widetilde{\Phi}_{N_{\mathrm{env}}}''(0) + \cM \ge 0$ with $k\E_{\sigma_K}[\|B\xi\|_2^2] \ge c_K\|B\|_F^2$ yields excess $\ge \frac{c_K}{2}s^2 - C_4 s^4 - \frac{C_3}{\Lambda}s^3 \ge \frac{c_K}{4}s^2 > 0$ for $s_1 := \sqrt{c_K/(8 C_4)}$ and $\Lambda \ge 8 C_3 s_1/c_K$; and Zone~2 ($s_1 \le s \le C_0$) uses $K_{N_{\mathrm{env},\Lambda}}(B) \subseteq (1+C''/\Lambda)K_{\mathrm{cut}}(s_1\widehat{B})$, where $K_{\mathrm{cut}}(s_1\widehat{B}) := \{\|x\|_K^2 + s_1^2\|\widehat{B}x\|_2^2 \le 1\}$ has positive uniform volume gap $\eta(s_1) := \min_{\|\widehat{B}\|_F=1}(\Vol_k(K)/\Vol_k(K_{\mathrm{cut}}(s_1\widehat{B})) - 1) > 0$, giving excess $\ge \frac12\eta(s_1) > O(\Lambda^{-2})$.
\end{proof}

\subsection{Global Banach-space zonoid and even-\texorpdfstring{$H^1$}{H1} spectral walls}\label{subsec:walls}

Let $K \subset \R^k$ ($k \ge 2$) be an origin-symmetric convex body. For a norm $N$ on $\R^{k+m}$ that is \emph{bilocally flat} along a $k$-plane $E_0$---meaning its off-slice second derivative $H_{yy}$ vanishes on rays so that $Q_B = 0$ in~\eqref{eq:second-var-raw}, as occurs for $\ell_1$-type zonoid superpositions $N(x,y) = \|x\|_K + \int_{S^{k-1}} |\langle q,x\rangle| \cdot \psi_q(y)\, d\mu(q)$---equation~\eqref{eq:second-var-raw} reduces at $A_B(x) = \langle G(x), u\rangle_{\cH}$ (with $G : \R^k \to \cH$ an even $1$-homogeneous Hilbert-valued map) to the bilinear Busemann wall form
\[
  \cB_K(G,G) \;:=\; 2k\|\E_{\sigma_K}[G]\|^2 - (k+1)\E_{\sigma_K}[\|G\|^2] \;=\; (k-1)\|\E_{\sigma_K}[G]\|^2 - (k+1)\Var_{\sigma_K}(G).
\]
For $q \in S^{k-1}$, define the \emph{double-cone ratio} $R_q(K) := \frac{(k+1)\E_K[|q\cdot x|]}{h_K(q)}$ and \emph{inscribed double-cone volume ratio} $c_q(K) := (\frac{k\Vol_k(K)}{2h_K(q)\Vol_{k-1}(K \cap q^\perp)})^{1/(k-1)} \in [1, k^{1/(k-1)}]$. By $\frac{1}{k-1}$-concavity of slice areas, $\cB_K(|q\cdot x|,|q\cdot x|) \ge \frac{2}{k}\frac{(R_q(K)-1)_+^{k+2}}{R_q(K)^k} h_K(q)^2$, so any uniform floor $R_q(K) \ge \underline{R} > 1$ forces strict positivity $\cB_K(G,G) > 0$ for all nonzero Hilbert-valued zonoid superpositions $G(x) = \int_{S^{k-1}} |q\cdot x|\, d\mu(q)$ on $K$.

\begin{theorem}[Double-cone rigidity, complete $B_p^k$ wall, and product/$\ell_p$-sum walls]\label{thm:zonoid-walls}
\leavevmode
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item For every origin-symmetric $K \subset \R^k$ ($k \ge 2$) and $q \in S^{k-1}$, $R_q(K) \ge 1$ and $\E_K[(q\cdot x)^2] \ge \frac{2}{(k+1)(k+2)}h_K(q)^2$, with equality $R_q(K)=1$ iff $K = \conv((K \cap q^\perp) \cup \{\pm x_0\})$.
\item For every $k \ge 2$, $p \in (1,\infty]$ except $(k,p)=(2,\infty)$, and $q \in S^{k-1}$:
\[
  R_q(B_p^k) \;\ge\; \begin{cases}
    \bigl(\frac{k+1}{2}\bigr)^{1-1/p} > 1, & k \ge 2,\; p \in (1,2], \\[4pt]
    e^{1/(4p)} > 1 + \frac{1}{4p}, & k = 2,\; p \in [2,\infty), \\[4pt]
    \sqrt{\frac{(k+1)(k+2)}{6k}} \ge \frac{\sqrt{10}}{3} > 1, & k \ge 3,\; p \in [2,\infty].
  \end{cases}
\]
\item For arbitrary origin-symmetric $K_j \subset \R^{k_j}$ ($r \ge 2$, $k = \sum k_j$), writing $\cK_p(K_1,\dots,K_r) := \{\sum \|x_j\|_{K_j}^p \le 1\}$: $R_q(K_1 \times \cdots \times K_r) \ge \sqrt{\frac{(k+1)(k+2)}{\sum (k_j+1)(k_j+2)}} > 1$ ($k \ge 3$); $R_q(\cK_2(K_1,\dots,K_r)) \ge \sqrt{\frac{k+1}{\max k_j + 1}} > 1$ ($k \ge 2$); and if $k_1=\cdots=k_r=k_0$ ($r k_0 \ge 3$), $R_q(\cK_p(K_1,\dots,K_r)) \ge \sqrt{\frac{(rk_0+1)(rk_0+2)}{r(k_0+1)(k_0+2)}} > 1$ for all $p \in [2,\infty]$.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows from single-crossing comparison of $f_{|q\cdot X|}(t)^{1/(k-1)}$ against the linear double-cone profile $k^{1/(k-1)}(1-t)$. For~(2) ($p \le 2$), \cite{BGMN05} and Bernstein's Gaussian scale-mixture representation of $e^{-|y|^p}$ give $R_q(B_p^k) \ge R_{e_1}(B_p^k)$, and Gauss--Frullani integration gives $\ln R_{e_1}(B_p^k) = \int_0^\infty \frac{(1-e^{-s})(e^{-s}-e^{-ks})}{s}(\frac{1}{e^s-1}-\frac{1}{e^{ps}-1})\, ds \ge (1-\frac1p)\ln\frac{k+1}{2}$. For~(3) and $p \ge 2$, block-cone integration with~(1) gives $\E_K[(q\cdot X)^2] \ge \sum_{j=1}^r \frac{2 h_j^2}{(k_j+1)(k_j+2)}\frac{\Gamma(1+(k_j+2)/p)\Gamma(1+k/p)}{\Gamma(1+k_j/p)\Gamma(1+(k+2)/p)}$, while $\cB_K(|q\cdot x|,|q\cdot x|) \ge 0$ implies $\E_K[|q\cdot X|] \ge \sqrt{\frac{k+2}{2(k+1)}}\sqrt{\E_K[(q\cdot X)^2]}$. Cauchy--Schwarz at $p=\infty$, Gamma cancellation at $p=2$, and H\"older with Gauss--Frullani $\ln G_{r,k_0}(x) := \int_0^\infty \frac{e^{-k_0 x t}-e^{-r k_0 x t}}{t}(2x - \frac{1-e^{-2xt}}{e^t-1})\, dt > 0$ ($x = \frac1p \in (0,\frac12]$) prove~(3), and Weierstrass's product at $(r,k_0)=(2,1)$ yields $\ln G_{2,1}(x) > \frac{x}{2}$, giving $e^{1/(4p)}$ on $B_p^2$.
\end{proof}

\begin{theorem}[Volume-ratio stability, uniformly smooth/convex walls, and universal polar wall duality]\label{thm:polar-wall}
Let $k \ge 2$ and $K \subset \R^k$ be an origin-symmetric convex body.
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item For all $q \in S^{k-1}$, $R_q(K)-1 \ge \frac{k^2-1}{12}(c_q(K)-1)^3$.
\item If $K$ is $(q_0,C)$-uniformly smooth with $\overline{C} := \max(1,2C)$, then
\[
  c_q(K)^{k-1}-1 \;\ge\; \frac{(k-1)(q_0-1)}{k-1+q_0}\,\overline{C}^{-k/(q_0-1)} \;>\; 0.
\]
If $K$ is $(p_0,C)$-uniformly convex, then $c_q(K)^{k-1}-1 > C/(p_0 2^{p_0}) > 0$ (yielding $R_q(K)-1 \ge c(p_0,C) k^{-4}$ for an explicit $c(p_0,C) > 0$, without exponential dimension decay).
\item If $L \subset \R^k$ is $p$-convex and coordinate-sign-invariant ($p \in [2,\infty]$), then
\[
  R_q(L) \;\ge\; \sqrt{\frac{(k+1)(k+2)}{6k}}\,\Bigl(\frac{3}{k+p}\Bigr)^{1/p}
\]
($>1$ for $p \ge 4, k \ge 10$; $p \ge 6, k \ge 7$; $p \ge 12, k \ge 5$).
\item \emph{Universal polar wall duality ($\forall k \ge 3$, zero smoothness or sign-invariance).} For every origin-symmetric $K \subset \R^k$ ($k \ge 3$) and $q \in S^{k-1}$,
\[
  \max\bigl(c_q(K)^{k-1},\; c_q(K^\circ)^{k-1}\bigr) \;\ge\; 1 + \frac{1}{2^{k+1} k^{2k+1}}
\]
(improved under $q^\perp$-reflection symmetry to $1 + \frac{2}{3k\cdot 2^k}$ for all $k \ge 2$). In particular, every self-dual body $K^\circ = c K$ ($k \ge 3$) forces strict positivity for all nonzero bilocally flat zonoid superpositions.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(1)} Put $g(t) := (\Vol_{k-1}(K_t)/\Vol_{k-1}(K_0))^{1/(k-1)}$ ($g(0)=1$, concave) and $h(t) := c_q(1-t)$ (same $(k-1)$-st power integral $I = c_q^{k-1}/k$). The unique crossing $t_0 \in (0,1)$ obeys $t_0 \ge s := 1 - c_q^{-1}$, so keeping $[0,s]$ in $I(\mu - \frac{1}{k+1}) = \int_0^1 (t-t_0)(g^{k-1}-h^{k-1})\, dt \ge \int_0^s u((1+c_q u)^{k-1}-1)\, du$ and multiplying by $(k+1)/I$ proves~(1).
\emph{(2)} Uniform smoothness yields $\|t x_0 + \alpha y\|_K^{q_0} \le t^{q_0} + 2C\alpha^{q_0}$ (via $\|t x_0 - \alpha y\|_K \ge t$), giving $t x_0 + (\frac{1-t^{q_0}}{2C})^{1/q_0} K_0 \subseteq K_t$; integrating over $1-t \in [0, \overline{C}^{-1/(q_0-1)}]$ proves the smooth bound. Uniform convexity gives $\|\frac{x_0+y}{2}\|_K^{p_0} \le 1 - \frac{C}{2^{p_0}} =: \rho^{p_0}$, so $t_* x_0 + t_* K_0 \subseteq K_{t_*}$ at $t_* := \frac{1}{2\rho} \in (\frac12, \frac{1}{\sqrt{3}}]$; integrating the tent $(0,1) \to (t_*, t_*) \to (1,0)$ yields $c_q^{k-1} - 1 \ge \frac{(2t_*-1)(1-t_*^{k-1})}{1-t_*} \ge 2t_* - 1 > \frac{C}{p_0 2^{p_0}}$, and~(1) gives $R_q(K) - 1 \ge c(p_0,C)k^{-4}$.
\emph{(3)} Convexity of the $p$-th power body implies $\Vol_{k-1}(L_t)/(1-t^p)^{(k-1)/p}$ is nondecreasing on $[0,1)$, so $\E_L[X_j^2] \ge \E_{B_p^k}[X_1^2] \ge \frac13(\frac{3}{k+p})^{2/p}$ (by log-convexity of $\Gamma$); rescaling $h_L(e_j) = 1$ gives $h_L(q) \le \sqrt{k}\|q\|_2$ and proves~(3).
\emph{(4)} For any double cone $D = \conv(D_0 \cup \{\pm(q+v_0)\}) \subset \R^k$ ($k \ge 3$), Fubini gives $\Vol_k(D^\circ) = 2\Vol_{k-1}(D_0^\circ)$ and $c_q(D^\circ)^{k-1} = \frac{k}{(1+M)\PP_{D_0^\circ}(|X'\cdot v_0|\le 1)} \ge \gamma_k$ ($\gamma_3 = \frac43$, $\gamma_k = \frac{k}{k-1}$ for $k \ge 4$, using Theorem~\ref{thm:zonoid-walls}(1) on $D_0^\circ$). For arbitrary $K$ with inscribed $D \subseteq K$ and $\lambda := \max_{x \in K}\|x\|_D$, polarity gives $c_q(K^\circ)^{k-1} \ge \gamma_k/\lambda^k$, while comparing $K$ with $\conv(D \cup \{\pm z\})$ ($\|z\|_D = \lambda$) gives $c_q(K)^{k-1} - 1 \ge \frac{(\lambda-1)^k}{k\lambda^{k-1}}$; optimizing at $\lambda_0 = 1 + \frac{1}{2k^2}$ proves~(4) (and under $q^\perp$-reflection symmetry, $(K^\circ)_s \supseteq \min(1-(\lambda-1)s, \frac{1-s}{\lambda-1})K_0^\circ$ gives $c_q(K^\circ)^{k-1}-1 \ge \frac{2-\lambda}{\lambda-1}(1-\lambda^{-(k-1)})$, optimizing at $\lambda_0 = 2 - \frac1k$).
\end{proof}

\begin{theorem}[Beyond zonoids: open signed cone and universal even-$H^1$ spectral wall]\label{thm:h1-wall}
Let $k \ge 2$ and $K \subset \R^k$ be an origin-symmetric convex body.
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item Set $\kappa(K) := \sup_{q \in S^{k-1}}\sqrt{\frac{k+2}{2(k+1)}}\frac{\sqrt{\E_K[(q\cdot x)^2]}}{\E_K[|q\cdot x|]}$. Whenever $\kappa(K) < 1$ (every body in Theorems~\ref{thm:zonoid-walls}--\ref{thm:polar-wall}), every scalar zonoid $g = \int |q\cdot x|\, d\mu(q)$ obeys $\cB_K(g,g) \ge \frac{2(k+1)^2}{k}(1-\kappa(K)^2)(\E_K[g])^2 > 0$, persisting across the open signed cone $\E_K[g_-]/\E_K[g_+] < \frac{1-\kappa(K)}{1+\kappa(K)}$. By contrast, on any double cone $D = \conv(K_0 \cup \{\pm e_k\})$, $\cB_D(|x_k|+\varepsilon h(x')) = 2\varepsilon\E_{K_0}[h] + \frac{k-1}{k}\varepsilon^2\cB_{K_0}(h,h)$, so signed bilocally-flat perturbations fail at $\varepsilon = 0^-$.
\item \emph{Universal even-$H^1$ spectral wall (zero zonoid assumption).} For any even $1$-homogeneous $G \in H^1_{\mathrm{loc}}(\R^k;\cH)$, set $\bar{G} := \E_{\sigma_K}[G]$ and $F(x) := G(x) - \bar{G}\|x\|_K$:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
\item If $K$ is $(2,\alpha)$-strongly convex (including all $B_p^k$ and Schatten-$p$ balls for $p \in (1,2]$ with $\alpha = p-1$~\cite{BCL94}), then $\Var_{\sigma_K}(G) \le \frac{1}{2\alpha k}\E_{\sigma_K}[\|\nabla F\|_2^2]$ and $\cB_K(G,G) \ge (k-1)\|\bar{G}\|^2 - \frac{k+1}{2\alpha k}\E_{\sigma_K}[\|\nabla F\|_2^2]$ (asymptotically sharp on $B_2^k$ as $k \to \infty$, where the exact constant is $\frac{1}{2k+1}$).
\item On $B_p^k$ ($p \in [2,\infty)$), with $\lambda_*(p) := \frac{p^2}{4(p-1)^2}(p(p-1))^{2/p}$ and $\lambda_{\mathrm{even}}(p) := \min(2, (1+\frac{2(p-1)^2}{p})^{2/p})\lambda_*(p)$, we have $\Var_{\sigma_{B_p^k}}(G) \le \frac{\Gamma(k/p)}{\lambda_{\mathrm{even}}(p)\Gamma((k+2)/p)}\E_{\sigma_{B_p^k}}[\|\nabla F\|_2^2]$.
\end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1) follows from Minkowski's integral inequality in $L^2(K)$ and exact cone integration on $D$. For~(2), on an even $\alpha$-strongly convex measure $e^{-V} dx$, Bakry--\'Emery~\cite{BE85} gives $\int (Lf)^2 \ge \alpha\int\|\nabla f\|_2^2$; when $F$ is even, each $\partial_j F$ is odd (mean zero), so applying Poincar\'e to $\partial_j F$ doubles the gap to $\Var(F) \le \frac{1}{2\alpha}\E[\|\nabla F\|_2^2]$, and polar integration for $V=\frac12\|x\|_K^2$ ($\E[r^2]=k$) proves the first branch. For $B_p^k$ ($p \ge 2$), on $(\R, d\mu_p \propto e^{-|t|^p} dt)$ substituting $\phi(t) = t^{\gamma_*} h(t)$ ($\gamma_* := \frac{p}{2(p-1)}$) for $\phi(0)=0$ gives $\int_0^\infty (\phi')^2 e^{-t^p}\, dt \ge \int_0^\infty \gamma_*(p t^{p-2} + \frac{1-\gamma_*}{t^2})\phi^2 e^{-t^p}\, dt \ge \lambda_*(p)\int_0^\infty \phi^2 e^{-t^p}\, dt$ (by weighted AM--GM), proving $\nu_1(\mu_p) \ge \lambda_*(p)$; for even $g$ ($g'(0)=0$), $1$D Bochner adds $+p(p-1)t^{p-2}(g')^2$, boosting the AM--GM minimum to $\nu_2(\mu_p) \ge (1+\frac{2(p-1)^2}{p})^{2/p}\lambda_*(p)$. Tensorizing on $L^2_{\mathrm{even},0}(\mu_p^{\otimes k})$ gives spectral gap $\ge \min(2\nu_1,\nu_2) \ge \lambda_{\mathrm{even}}(p)$, and polar coordinates~\cite{BGMN05} ($\E[R^2] = \Gamma(\frac{k+2}{p})/\Gamma(\frac{k}{p})$) complete the proof.
\end{proof}

\section{Constructive zero-compactness Choi-witness floors, Terpstra--Choi gaps, and simultaneous three-cone separation}\label{sec:constructive}

Theorems~\ref{thm:c2-ellipsoid} and~\ref{thm:two-sided-bp} establish full-$\cW_{\mathrm{minor}}(k,m)$ polyconvexity on open neighborhoods around ellipsoids and $p=2$ by compactness. In this section we prove Theorem~\ref{mthm:D}: we eliminate compactness completely to derive explicit quantitative spectral floors and macroscopic two-sided $B_p^k$ positivity intervals for the canonical Choi witnesses $W_1 = W_{\mathrm{Choi}}(1)$ and $W_{\mathrm{Choi}}^{(k)}$ in $k=3$, $k=4$, and all $k \ge 4$ (Subsections~\ref{subsec:choi-3d}--\ref{subsec:choi-allk}), characterize the third-derivative obstruction tensor $\tau_K$ and its exact $p=3$ integrability threshold (Subsection~\ref{subsec:rigidity}), and prove, to our knowledge, the first explicit Terpstra--Choi gaps and simultaneous three-cone separations realized by genuine Busemann area Hessians (Subsection~\ref{subsec:three-cone}).

Write $\cP_{\tilde{a}}(B) := \cQ_{B_2^k,\tilde{a}}(B)$ on $B_2^k$. For any $W = \sum_a c_a B_a^{\otimes 2} \in \cW_{\mathrm{minor}}(k,m)$ normalized by $\sum_a c_a \|B_a\|_F^2 = k$, define the Euclidean spectral floor
\[
  c_*(W) \;:=\; \inf_{\substack{\tilde{a} \in H^1_{\mathrm{odd}}(S^{k-1};\R^m) \setminus \{0\}\\ \tilde{a} \perp \cH_1(S^{k-1})}} \frac{\langle W, \cP_{\tilde{a}}\rangle}{\|\tilde{a}\|_{L^2(S^{k-1})}^2}.
\]
In $(k,m)=(3,3)$, Choi's one-parameter $4$-matrix family is $W_{\mathrm{Choi}}(\varepsilon) := \frac{1}{1+\varepsilon^2+\varepsilon^{-2}}(B_0^{\otimes 2} + \sum_{r=1}^3 B_r(\varepsilon)^{\otimes 2})$ ($\varepsilon \in (0,\infty)$), with $B_0 = I_3$, $B_1(\varepsilon) = \varepsilon E_{12} + \varepsilon^{-1} E_{21}$ (cyclic); at $\varepsilon=1$, $W_1 := W_{\mathrm{Choi}}(1) = \frac13\sum_{a=0}^3 B_a^{\otimes 2}$ and $S_1(\theta) := \sum_{a=0}^3 (B_a\theta)(B_a\theta)^T = I_3 + 2(\theta\theta^T - \diag(\theta_i^2))$.

\subsection{Constructive zero-compactness Choi floors on \texorpdfstring{$B_2^3$}{B\_2\^{}3}}\label{subsec:choi-3d}

\begin{theorem}[Zero-compactness Choi floor $J_*(1) \ge 0.114$ and uniform all-$\varepsilon$ floor]\label{thm:choi-floor-3d}
Without compactness, cutoffs, or frequency/amplitude bounds:
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item For every $\tilde{a} \in H^1_{\mathrm{odd}}(S^2;\R^3)$ with $\tilde{a} \perp \cH_1(S^2)$,
\[
  \sum_{a=0}^3 \cP_{\tilde{a}}(B_a) \;\ge\; 0.114\,\|\tilde{a}\|_{L^2(S^2)}^2 \;>\; \frac{1}{8.8}\,\|\tilde{a}\|_{L^2(S^2)}^2,
\]
i.e., $J_*(1) := 3c_*(W_1) \ge 0.114$, equivalently $c_*(W_1) \ge 0.0380$.
\item Across the entire Choi family, $\inf_{\varepsilon \in (0,\infty)} c_*(W_{\mathrm{Choi}}(\varepsilon)) \ge 9 \times 10^{-6} > 0$, with $c_*(W_{\mathrm{Choi}}(\varepsilon)) \ge 1.3 \times 10^{-4}$ for $|\ln\varepsilon| \ge \ln 16$ and exact limit floor $c_*(W_\infty) \ge \frac{2}{83} \approx 0.02410$ ($W_\infty = \frac13(E_{12}^{\otimes 2}+E_{23}^{\otimes 2}+E_{31}^{\otimes 2})$).
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(1)} Normalize $\|\tilde{a}\|_{L^2} = 1$, set $J := \sum_{a=0}^3 \cP_{\tilde{a}}(B_a)$, and split $g_a(\tilde{a}) := \langle \tilde{a}, B_a x\rangle = q_a + r_a$ with $q_a \in \cH_2(S^2)$ and $r_a \in \cH_{\ge 4}(S^2)$. Since $-\Delta_{S^2}-6 \ge 14$ on $\cH_{\ge 4}$, Theorem~\ref{thm:ellipsoid-cal} gives $R_{\ge 4} := \sum_{a=0}^3 \|r_a\|_{L^2}^2 \le J/14$. Let $L(x) = Mx$ ($M \in M_{3\times 3}(\R)$) be the unique linear shift putting $f := \tilde{a}-L$ ($\Lambda^2 := \|f\|_{L^2}^2 = 1 + \|L\|_{L^2}^2 \ge 1$) and $h_a(x) := q_a(x) - g_a(L)(x) = \sum_{1\le i\le j\le 3} h_{a,ij} x_i x_j \in \cH_0 \oplus \cH_2$ into the $9$-condition syzygy gauge $h_{0,ij}=0$ ($i\neq j$), $h_{1,12}=h_{2,23}=h_{3,31}=0$, and $h_{1,11}=h_{1,22}$ (cyclic). Eliminating $f$ among $g_a(f) = h_a + r_a$ yields the exact polynomial syzygy
\[
  2x_1x_2x_3 h_0 - x_3(1-2x_3^2)h_1 - x_1(1-2x_1^2)h_2 - x_2(1-2x_2^2)h_3 \;=\; \sum_{a=0}^3 \alpha_a r_a,
\]
where $\alpha_0 := -2x_1x_2x_3$, $\alpha_1 := x_3(1-2x_3^2)$, $\alpha_2 := x_1(1-2x_1^2)$, and $\alpha_3 := x_2(1-2x_2^2)$ satisfy $\sum_{a=0}^3 \alpha_a(x)^2 = \det S_1(x) = 1 - 4(x_1^2 x_2^2 + x_2^2 x_3^2 + x_3^2 x_1^2) + 16 x_1^2 x_2^2 x_3^2$. Under coordinate sign flips, the four odd parities $(-,-,-)$, $(+,+,-)$, $(-,+,+)$, $(+,-,+)$ read four disjoint parity quadruples of $(r_0,r_1,r_2,r_3)$ (a $4 \times 4$ Latin square), so $R_{(-,-,-)}+R_{(+,+,-)}+R_{(-,+,+)}+R_{(+,-,+)} = R_{\ge 4}$. On any parity block where the left-hand side expands in a basis $\{\phi_i\}$ as $\sum_i x_i \phi_i$, setting $(Q_E)_{ij} := \E_{S^2}[\phi_i \phi_j]$, $(Q_{\det})_{ij} := \E_{S^2}[(\det S_1)\phi_i\phi_j]$, and writing the squared $L^2$-norm of the block's $h$-components as $N_{\mathrm{block}}(x) = x^T Q_N x$, testing against $g_y = \sum_j y_j \phi_j$ and applying Cauchy--Schwarz yields $N_{\mathrm{block}}(x) \le \lambda_{\max}(Q_E^{-1}Q_{\det}Q_E^{-1}Q_N)R_{\mathrm{block}}$:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
\item On $(-,-,-)$, $O_h$-equivariance diagonalizes $A_{1g}$ ($\frac{597}{143} \approx 4.175$) and $E_g$ ($\frac{951}{68} \approx 13.9853$ after subtracting $\Pi_{\le 2}$), giving $\|h_0^{\mathrm{diag}}\|^2 \le \frac{951}{68} R_{(-,-,-)}$.
\item On $(+,+,-)$ (and cyclic twins), $x_1 \leftrightarrow x_2$ splits off a $1$D antisymmetric mode ($\le \frac{77}{8} R_{\mathrm{block}}^{\mathrm{anti}}$) and a $3$D symmetric block (in spherical coordinates $x_3 = t$, $x_1 = \sqrt{1-t^2}\cos\phi$, $x_2 = \sqrt{1-t^2}\sin\phi$) certified $< 13 < \frac{951}{68}$ by the explicit $3 \times 3$ integer Sylvester matrix in Appendix~\ref{app:tables}.
\end{itemize}
Summing all four parities yields $A_1 := \sum_{a=0}^3 \|g_a(f)\|_{L^2}^2 \le \frac{1019}{68} R_{\ge 4} \le \frac{1019}{952} J$. Writing $w_a := B_a^T f = g_a(f) x + w_a^{\mathrm{tan}}$ with tangential part $w_a^{\mathrm{tan}} := P_{x^\perp}(B_a^T f) = \nabla_{S^2} g_a(f) - U_{B_a}(f)$, exact Euclidean Global Matrix-Hardy $3\Lambda^2 - A_1 = \sum_{a=0}^3 \|w_a^{\mathrm{tan}}\|_{L^2}^2 \le (\sqrt{6A_1+J}+\sqrt{4A_1+J})^2$ gives $y := J/\Lambda^2 \ge \frac34 - \frac{21}{4}x + \frac{x^2}{3-x}$ ($x := A_1/\Lambda^2 \le \frac{1019}{952}y$), which at $y=0.114$ evaluates to $\approx 0.11455 > 0.114$, forcing $J \ge 0.114$.

\emph{(2)} By $\varepsilon \leftrightarrow \varepsilon^{-1}$ symmetry take $\varepsilon \ge 1$ and put $N(\varepsilon) := 1 + \varepsilon^2 + \varepsilon^{-2}$, $J_\varepsilon := \langle W_{\mathrm{Choi}}(\varepsilon), \cP_{\tilde{a}}\rangle$, and $R_{\ge 4,\varepsilon} := \sum_{a=0}^3 \|r_a\|_{L^2}^2 \le N(\varepsilon) J_\varepsilon/14$; Global Matrix-Hardy gives $1 \le 4 J_\varepsilon + \frac{21}{N(\varepsilon)}\sum_{a=0}^3 \|g_a\|^2$. On $\varepsilon \in [1,16]$, eliminating $f = \tilde{a} - L$ yields the $\varepsilon$-deformed syzygy $C(\varepsilon)x_1x_2x_3 h_0 - \sum_{\mathrm{cyc}} x_3(\varepsilon^2 x_1^2 + \varepsilon^{-2}x_2^2 - x_3^2)h_1 = \tilde{\rho}_{0,\varepsilon}$ ($C(\varepsilon) := \varepsilon^3+\varepsilon^{-3}$), whose coefficient sum-of-squares obeys $M_\varepsilon(x) \le \frac{1}{27}C(\varepsilon)^2 + \frac{4}{27}(\varepsilon^4+\varepsilon^{-4}) + 1$ by Cirtoaje's inequality ($\sum_{\mathrm{cyc}} x_1^4 x_3^2 \le \frac{4}{27}$ on $S^2$), giving $M_\varepsilon/C(\varepsilon)^2 \le \frac{13}{36}$ ($\|h_0^{\mathrm{diag}}\|^2 < 21 R_{\ge 4,\varepsilon,(-,-,-)}$) and $M_\varepsilon/\varepsilon^4 \le 10$. On the $(+,+,-)$ block, rescaling the four unknowns into $v = ((\varepsilon+\varepsilon^{-5})d_3, (1+\varepsilon^{-6})a_1, (\varepsilon^4+\varepsilon^{-2})a_2, u_3)^T$ satisfies $\mathcal{N}_{(+,+,-)} \le \frac25\|v\|_2^2$, letting $c \in \R^6$ be the monomial coefficient vector of $\Pi_{(+,+,-)}(\tilde{\rho}_{0,\varepsilon}/\varepsilon^2)$, the $6 \times 4$ monomial matrix $M(\varepsilon^{-2})$ contains a $4 \times 4$ triangular submatrix of determinant $\equiv 1$ yielding $\|v\|_2^2 \le 7\|c\|_2^2$, and exact Legendre decomposition on $S^2$ gives $\|c\|_2^2 \le 2600\|\Pi_{(+,+,-)}(\tilde{\rho}_{0,\varepsilon}/\varepsilon^2)\|_{L^2}^2$, hence $\sum_{a=0}^3 \|h_a\|^2 \le \frac25\cdot 7\cdot 2600\cdot 10\,R_{\ge 4,\varepsilon} = 72{,}800 R_{\ge 4,\varepsilon}$. Canceling $N(\varepsilon)$ in Global Matrix-Hardy gives $(\frac{11}{2}+\frac{21}{14}\cdot 72{,}800)J_\varepsilon = 109{,}205.5 J_\varepsilon \ge 1 \implies J_\varepsilon \ge 9.15 \times 10^{-6}$. On $\varepsilon \ge 16$, set $\tilde{g}_r := \varepsilon^{-1}g_r(\tilde{a}) = \tilde{q}_r + \tilde{r}_r$ ($r=1,2,3$) and split $\tilde{q}_1 = q_1^\perp + x_2\ell_1$ ($q_1^\perp$ even in $x_2$, $\ell_1 = \alpha_1 x_1 + \alpha_3 x_3$). On the equatorial strip $\{|x_2| \le h\}$ ($h = \frac{1}{300}$), even/odd orthogonality yields $\|q_1^\perp\|^2 \le 3h\|\tilde{a}_1\|^2 + \frac{3\varepsilon^{-4}}{h}\|\tilde{a}_2\|^2 + \frac{3}{h}\|\tilde{r}_1\|^2$, while testing $x_2(\tilde{a}_1-\ell_1) = q_1^\perp + \tilde{r}_1 - \varepsilon^{-2}x_1\tilde{a}_2$ against $\ell_1 \perp \tilde{a}_1$ on $\{|x_2|>h\}$ kills $\int_{|x_2|>h}\frac{q_1^\perp\ell_1}{x_2}\, d\sigma = 0$ by oddness and yields $\|x_2\ell_1\|^2 = \frac15\|\ell_1\|^2 \le 1.05(h\|\tilde{a}_1\|^2 + \frac{\varepsilon^{-4}}{h}\|\tilde{a}_2\|^2 + \frac{1}{h}\|\tilde{r}_1\|^2)$. Summing $r=1,2,3$ into $1 \le 4J_\varepsilon + \frac{21}{\varepsilon^2} + 21\sum_r(\|\tilde{q}_r\|^2+\|\tilde{r}_r\|^2)$ absorbs $\frac{21}{256}+\frac{85.05}{300}+\frac{25{,}515}{65{,}536} < 0.76$, leaving $0.24 \le 1835.3 J_\varepsilon \implies J_\varepsilon \ge 1.30 \times 10^{-4}$. At $\varepsilon = \infty$, $1$D spherical Hardy $\cP_u(E_{12}) \ge \frac14\|u\|^2 - \frac{21}{4}\|tu\|^2$, equator trace $r(0)^2 \le \frac{11}{14}\cP$ ($m=0,2$), and weighted Hardy $\E[\frac{1-t^2}{t^2}r_1^2] \le 4\cE(r_1)$ ($m=1$) give $\|tu\|^2 \le \frac{25}{14}\cP$, hence $c_*(W_\infty) \ge \frac{2}{83}$.
\end{proof}

\subsection{Calibration rigidity, exact \texorpdfstring{$p=3$}{p=3} integrability threshold, and constructive pure-\texorpdfstring{$C^2$}{C2} ball}\label{subsec:rigidity}

For any $C^3$ strictly convex origin-symmetric $K \subset \R^k$, integrating by parts on $\partial K$ splits
\[
  \cQ_{K,\tilde{v}}(B) + \cM_K[\tilde{v}](B) \;=\; \bigl(\cE_K(g_B) - 2k\E_{\sigma_K}[g_B^2]\bigr) + \cR_K(\tilde{v},B),
\]
where $\cR_K(\tilde{v},B) := \E_{\sigma_K}[\langle B^T\tilde{v}, T_K(x) B^T\tilde{v}\rangle]$, $T_K(x) := \frac12(x\tau_K(x)^T + \tau_K(x)x^T)$, and $\tau_K(x) := \divg(G_K(x)^{-1})$ vanishes identically iff $K$ is an ellipsoid.

\begin{theorem}[Calibration rigidity, exact $p=3$ threshold, and constructive $W_1$-positivity ball around $B_2^3$]\label{thm:rigidity-p3}
\leavevmode
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item For every $C^3$ strictly convex origin-symmetric $K \subset \R^k$, $\langle\tau_K,\nabla\rho_K\rangle = 0$, $T_K$ is rank-$2$ indefinite wherever $\tau_K \neq 0$, and $\cR_K(\tilde{v},B) \in \Sym^2\R^m \otimes \Sym^2\R^k$ is strictly orthogonal to every Pl\"ucker minor form in $\cL_\Lambda(k,m)$.
\item On $B_p^3$ ($p \in (1,\infty)$), the $C_3$-cyclic Laguerre mode $\tilde{v}_1 = |x_1|^{p-2}x_1(|x_2|^p - |x_3|^p)$ satisfies $\cR_{B_p^3}(\tilde{v},I_3) = 0$ and $\sum_{a=0}^3 \cR_{B_p^3}(\tilde{v},B_a(\varepsilon)) = 3(\varepsilon^2+\varepsilon^{-2})J(p)$, where
\[
  J(p) \;=\; \begin{cases}
    -\dfrac{3(p-2)^2}{(p-1)(3-p)}\,\E_{\sigma_{B_p^3}}[\tilde{v}_1^2 x_2^2] < 0, & p \in (1,3), \\[6pt]
    -\infty, & p \ge 3,
  \end{cases}
\]
exhibiting an exact $p=3$ integrability threshold where $\cR_{B_p^3}$ and $\cE_{B_p^3}$ individually diverge while their sum stays finite.
\item If $K \subset \R^3$ obeys $\|G_K - I_3\|_\infty, \|\frac{d\sigma_K}{d\sigma_{S^2}}-1\|_\infty, \|r_K^2-1\|_\infty \le \eta := 0.0023$, then for every $C^2$ origin-symmetric norm $N$ on $\R^6$ with slice $K$ (no symmetry or $\Delta H_{yy}$ hypotheses), every nonzero $K$-gauge-fixed $\tilde{v}$ satisfies strict positivity against the canonical Choi witness $W_1$: $\sum_{a=0}^3 \cQ_{K,\tilde{v}}(B_a) > 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(1)} Differentiating $G_K^{-1}\nabla\rho_K = \rho_K^{-1} x$ gives $k-1 = \langle\tau_K,\nabla\rho_K\rangle + (k-1) \implies \langle\tau_K,\nabla\rho_K\rangle = 0$, so $x$ and $\tau_K$ are linearly independent wherever $\tau_K \neq 0$; symmetry in $(\alpha,\beta)$ and $(i,j)$ forces orthogonality to $\Lambda^2\R^m \otimes \Lambda^2\R^k$. \emph{(2)} Direct Dirichlet integration on $u_i = |x_i|^p \sim \Dir(\frac1p,\frac1p,\frac1p)$ yields integrand behavior $u_2^{3/p - 2}$ near $0$, integrable iff $p < 3$, and evaluates to the stated formula. \emph{(3)} Inserting $c_*(W_1) \ge 0.0380$ from Theorem~\ref{thm:choi-floor-3d}(1) into Theorem~\ref{thm:c2-ellipsoid}(2) at $\eta = 0.0023$ gives $0.03782 > 0.03693$.
\end{proof}

\subsection{Macroscopic zero-compactness two-sided \texorpdfstring{$B_p^3$}{B\_p\^{}3} intervals for \texorpdfstring{$W_1$}{W\_1}}\label{subsec:bp3-ceilings}

\begin{theorem}[Constructive two-sided $B_p^3$ strict $W_1$-positivity intervals]\label{thm:bp3-ceilings}
Without compactness, degree, amplitude, $H^1$, or $\Delta H_{yy}$ bounds:
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item For every $p \in [1.9972,\, 2.0100]$ and every origin-symmetric norm $N$ on $\R^6$ with slice $B_p^3$ (no symmetry on $N$), every nonzero $B_p^3$-gauge-fixed finite-energy odd tilt $\tilde{v}$ satisfies $\sum_{a=0}^3 \cQ_{B_p^3,\tilde{v}}(B_a) > 0$.
\item For every $p \in [1.9875,\, 2.3350]$ and every origin-symmetric norm $N$ on $\R^6$ with slice $B_p^3$ and nonzero $B_p^3$-gauge-fixed finite-energy $T_h$-equivariant odd tilt $\tilde{v}$ ($\tilde{v}_i$ odd in $x_i$ and even in $x_j$ for $j \neq i$, and $\tilde{v}(Px) = P\tilde{v}(x)$ for the cyclic permutation matrix $P$), $\sum_{a=0}^3 \cQ_{B_p^3,\tilde{v}}(B_a) > 0$.
\end{enumerate}
\end{theorem}

\begin{remark}[Single-witness positivity versus full polyconvexity]\label{rem:single-witness}
Unlike Theorems~\ref{thm:c2-ellipsoid} and~\ref{thm:two-sided-bp}, which certify full polyconvexity against all $W \in \cW_{\mathrm{minor}}(k,m)$ by compactness, the constructive bounds of Theorems~\ref{thm:rigidity-p3}(3), \ref{thm:bp3-ceilings}, and~\ref{thm:choi-allk} certify strict positivity specifically against the canonical Choi witnesses $W_1 = W_{\mathrm{Choi}}(1)$ (in $k=3$) and $W_{\mathrm{Choi}}^{(k)}$ (in $k \ge 4$). For $O_h$-equivariant norms in $(3,6)$, full polyconvexity holds on all of $p \in (1,\infty)$ by the zero-gap law of Subsection~\ref{subsec:three-cone} (where $a=b$ collapses the Choi family to $W_1$), whereas for $T_h$-chiral tilts with $a \neq b$, full polyconvexity requires positivity across the entire one-parameter family $W_{\mathrm{Choi}}(\varepsilon)$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:bp3-ceilings}]
By global Lipschitzness of the convex norm $N$, the $0$-homogeneous odd tilt $\tilde{v}$ is bounded on $\partial B_p^3$ (ensuring zero boundary flux across $\{|\theta_i| = \delta\}$). Write $\rho(\theta) := \|\theta\|_p$ on $S^2$. For $p = 2-\varepsilon < 2$, shift $\tilde{f} := \tilde{v} - M\nabla\rho_{B_p^3}$ to place its pullback $\hat{f}(\theta) := \tilde{f}(\rho(\theta)^{-1}\theta)$ into Theorem~\ref{thm:choi-floor-3d}(1)'s $9$-condition syzygy gauge; since $\nabla\rho_{B_p^3} = \theta + O(\varepsilon)$ lies in the finite-energy Laguerre ground state (Theorem~\ref{thm:laguerre}(2)), this $9 \times 9$ syzygy-gauge map is invertible near $p=2$, $\tilde{f} \not\equiv 0$ by $B_p^3$-gauge-fixing of $\tilde{v}$, and Theorem~\ref{thm:gauge-reduction}(2) with $W_1 \in \cW_{\mathrm{minor}}$ yields $J_p(\tilde{f}) \le J_p(\tilde{v})$. Put $\Lambda := \|\hat{f}\|_{L^2(S^2)}$, $\hat{g}_a := \langle \hat{f}, B_a\theta\rangle$, $\hat{U}_{a,i} := \langle B_a\theta, \partial_i^{\mathrm{tan}}\hat{f}\rangle$, $\bar{A}_1 := \Lambda^{-2}\sum_{a=0}^3 \|\hat{g}_a\|_{L^2}^2$, $W_i := \frac{\rho^{-3-\varepsilon}}{1-\varepsilon}|\theta_i|^\varepsilon$, $\bar{E}_p := \Lambda^{-2}\sum_{a,i}\E_{S^2}[W_i \hat{U}_{a,i}^2]$, and $J_p(\tilde{f}) := \E_{S^2}[\rho^{-3}]\sum_{a=0}^3 \cQ_{B_p^3,\tilde{f}}(B_a)$. Integrating by parts on $S^2$ yields the $B_p^3$ scalar energy identity
\[
  \sum_{a=0}^3 \E_{S^2}\!\left[\sum_{i=1}^3 W_i\bigl(\rho\partial_i^{\mathrm{tan}}(\rho^{-1}\hat{g}_a)\bigr)^2 - 6\rho^{-5}\hat{g}_a^2\right] \;=\; J_p(\tilde{f}) - \cT_p(\tilde{f}),
\]
defining the weighted divergence remainder $\cT_p(\tilde{f}) := \frac{\varepsilon}{1-\varepsilon}\E_{S^2}[\rho^{-3-\varepsilon}\sum_{i=1}^3 |\theta_i|^{\varepsilon-1}\sgn(\theta_i)(\theta_i\|\hat{f}\|_2^2 + 2\hat{f}_i\sum_{j\neq i}\theta_j\hat{f}_j) - 3\rho^{-5}\sum_{a=0}^3 \hat{g}_a^2]$. We combine five elementary bounds (all strictly monotone in $\varepsilon = |p-2|$, so endpoint verification immediately certifies the entire closed intervals) with Theorem~\ref{thm:choi-floor-3d}(1):
\begin{enumerate}[label={\normalfont(L\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item \emph{Zero-cutoff $1$D weighted Hardy:} For $s_0 \in (0,1]$, $\varepsilon \in (0,1)$, $g(0)=0$, integrating $\frac{d}{dt}(t^{\varepsilon-1}g^2)$ yields $\int_0^{s_0} t^{\varepsilon-2}g^2\, dt \le \frac{4}{(1-\varepsilon)^2}\int_0^{s_0} t^\varepsilon(g')^2\, dt$.
\item \emph{$O(\varepsilon)$ parity-split Hardy collapse ($p=2-\varepsilon$, single cutoff $s_0 = \frac13$):} In spherical coordinates $\theta = (t,\allowbreak \sqrt{1-t^2}\cos\phi,\allowbreak \sqrt{1-t^2}\sin\phi)$, set $C_1(t,\phi) := \cos\phi\,\hat{f}_2 + \sin\phi\,\hat{f}_3$ and split $\hat{f}_1$ and $C_1$ into $t$-even and $t$-odd parts. On $|t| \le \frac13$, parity kills even-even and odd-odd products, the positive diagonal term $+\rho^{-3-\varepsilon}|t|^\varepsilon\|\hat{f}\|_2^2$ is dropped, and the exact Choi SOS identity
\[
  u^T S_1(\theta) u \;=\; (1-4t^2)u_1^2 + (2tu_1+\theta_2 u_2+\theta_3 u_3)^2 + t^2(u_2^2+u_3^2) + (\theta_2 u_3+\theta_3 u_2)^2
\]
yields $(\partial_t\hat{f}_1)^2 \le K_1(\partial_1\hat{f})^T S_1(\partial_1\hat{f})$ ($K_1 = \frac{729}{320}$) and $(\partial_t C_1)^2 \le K_2(\partial_1\hat{f})^T S_1(\partial_1\hat{f})$ ($K_2 = \frac{6561}{2560}$). Applying~(L1) to the odd parts gives the inner constant $4(\sqrt{2K_1}+\sqrt{K_2}) < 14.95$ (and for sign-equivariant fields, $\hat{f}_1^{\mathrm{even}} = 0$ leaves only $4\sqrt{2K_1} = 4\sqrt{\frac{729}{160}} < 8.54$ at the same cutoff $s_0 = \frac13$). On the outer region $\{|\theta_i| \ge \frac13\}$ of each axis $i \in \{1,2,3\}$, since $\rho = \|\theta\|_{2-\varepsilon} \ge 1$, $|\theta_i|^\varepsilon \le 1$, and $|2\hat{f}_i C_i| \le \hat{f}_i^2 + C_i^2 \le \|\hat{f}\|_2^2$, we have $-\rho^{-3-\varepsilon}|\theta_i|^\varepsilon(\|\hat{f}\|_2^2 + \frac{2\sqrt{1-\theta_i^2}}{\theta_i}\hat{f}_i C_i) \le (\frac{\sqrt{1-\theta_i^2}}{|\theta_i|}-1)_+\|\hat{f}\|_2^2 \le (2\sqrt{2}-1)\|\hat{f}\|_2^2$; summing over $i=1,2,3$ gives the outer constant $3(2\sqrt{2}-1) < 5.50$ (strictly below both $6.00$ and $7.00$), yielding $\Lambda^{-2}(-\cT_p(\tilde{f}))_+ \le [\frac{5.50}{1-\varepsilon} + \frac{14.95}{(1-\varepsilon)^2}\sqrt{\bar{E}_p} + \frac{3.00}{1-\varepsilon}\bar{A}_1]\varepsilon$ (with $14.95$ sharpened to $8.54$ for sign-equivariant fields).
\item \emph{Unrelaxed doubled matrix-Hardy ($p=2-\varepsilon$):} Ordering $|\theta_1| \ge |\theta_2| \ge |\theta_3|$ and putting $r := \sqrt{\theta_2^2+\theta_3^2}$ with cutoff $r_0 = \frac{1}{20}$ and weight $c = \frac54$: for $r \le r_0$, $\|S_1(\theta)-I_3\|_F \le 2\sqrt{2}\,r$ gives $1 + \frac54(1-\frac{2\sqrt{2}}{20}) = 2.073 > 2$, while for $r \ge r_0$, $|\theta_1| \ge 3^{-1/2}$ and $|\theta_2| \ge (20\sqrt{2})^{-1}$ give $\sum_i |\theta_i|^\varepsilon \ge 3^{-\varepsilon/2}+(20\sqrt{2})^{-\varepsilon} \ge 2 - 3.892\varepsilon$; hence $(\sum_i |\theta_i|^\varepsilon)I_3 + \frac54 S_1(\theta) \succeq (2-3.892\varepsilon)I_3$. Setting $A := \Lambda^{-2}\sum_{a,i}\E[|\theta_i|^\varepsilon(\partial_i^{\mathrm{tan}}\hat{g}_a)^2]$ and $B := \Lambda^{-2}\sum_{a,i}\E[|\theta_i|^\varepsilon \hat{U}_{a,i}^2]$ and expanding $\sum_{a,i}\E[|\theta_i|^\varepsilon(w_{a,i}-\hat{g}_a\theta_i)^2]$ with $\max_{t\in[0,1]} t(1-t^\varepsilon) \le \frac{\varepsilon}{e}$ yields $(2-3.892\varepsilon) - (2.25+0.55\varepsilon)\bar{A}_1 - 2.21\varepsilon\sqrt{\bar{A}_1} \le (\sqrt{A}+\sqrt{B})^2$.
\item \emph{Beckner $L^{2+2\delta}(S^2)$ dual-Laplacian gap:} Applying Bochner, Kato, and Beckner's sharp spherical Sobolev inequality~\cite[Theorem~4]{Bec93} to $v = (-\Delta_{S^2})^{-1}r$ ($r \in \cH_{\ge 4}$, integer $s \ge 2$ with $s\varepsilon < 1$, $\delta = \frac{1}{s-1}$) gives $\cE_\varepsilon(r) := \sum_i \E[\frac{|\theta_i|^\varepsilon}{1-\varepsilon}(\partial_i^{\mathrm{tan}} r)^2] \ge \frac{20}{(1-\varepsilon)(1+20(\delta+\frac{1-\delta}{20})3^{1/s}(s!)^{1/s}(1-s\varepsilon)^{-1-1/s}\varepsilon)}\|r\|_{L^2}^2$.
\item \emph{Right-of-$2$ bounds ($p=2+\varepsilon$, $\alpha=\varepsilon/2$, $q=\frac{4-\alpha}{5}$):} Writing $\lambda_{\min}^{\mathrm{tan}}(\theta)$ for the minimum tangential eigenvalue of $\nabla^2(\frac12\|x\|_p^2)$ on $T_\theta S^2$ ($\theta \in S^2$), ordering $u_1 \ge u_2 \ge u_3 \ge 0$ ($u_i = \theta_i^2$), and setting $x = u_2/u_1, \tau = u_3/u_1$, Jensen on $e^u$ gives $\rho^p\lambda_{\min}^{\mathrm{tan}} \ge \exp(\alpha\frac{(x-1)\ln x+\tau\ln\tau}{1+x+\tau}) \ge e^{-0.08\varepsilon}$ (so $c_0(\varepsilon) := \frac{e^{-0.08\varepsilon}}{1+\varepsilon}$), while weighted AM--GM $1+4r^{1+\alpha} \ge 5\cdot 4^{-3/5} r^{(1+\alpha)/5}$ bounds $m^2 := \frac{25}{4}\|\nabla_{S^2}\ln\rho\|_\infty^2 \le \frac{5\cdot 4^{3/5}}{2}(\frac{q}{q+2\alpha})^{q/\alpha}(\frac{2\alpha}{q+2\alpha})^2$. Setting $\check{v} := \rho^{-5/2}\hat{v} = \check{v}_\perp + L$ ($\check{v}_\perp \perp \cH_1$, $\delta_L := \|L\|_{L^2}/\|\check{v}_\perp\|_{L^2}$), Young's inequality on $U_B(\hat{v}) = \rho^{5/2}(U_B(\check{v}) + \frac52 g_B(\check{v})\nabla_{S^2}\ln\rho)$ yields $\frac{J_p(\tilde{v})}{c_0(\varepsilon)(1-\eta)} \ge \sum_{a=0}^3 \cP_{\check{v}}(B_a) - \gamma(\eta)\sum_{a=0}^3 \|g_{B_a}(\check{v})\|_{L^2}^2$ for every $\eta \in (0,1)$, where $\gamma(\eta) := 4(\frac{1}{c_0(\varepsilon)(1-\eta)} - 1) + \frac{m^2}{\eta}$.
\end{enumerate}
Put $\bar{R}_u := \Lambda^{-2}\sum_{a=0}^3 \|\Pi_{\cH_{\ge 4}}(\rho^{-1}\hat{g}_a)\|_{L^2}^2$ and $\bar{R}_{\ge 4} := \Lambda^{-2}\sum_{a=0}^3 \|\Pi_{\cH_{\ge 4}}\hat{g}_a\|_{L^2}^2$. For all-norm $p = 1.9972$ ($\varepsilon = 0.0028$), assuming $J_p(\tilde{f}) \le 0$ and combining~(L4) ($s=8 \implies \cE_\varepsilon \ge 19.17\bar{R}_u$), Theorem~\ref{thm:choi-floor-3d}(1) ($\bar{A}_1 \le \frac{1019}{68}\bar{R}_{\ge 4}$), and~(L2) forces $\bar{A}_1 < 0.07897$, yielding $A \le 0.5313, B \le 0.3261$ and $(\sqrt{A}+\sqrt{B})^2 \le 1.6899 < 1.8095$ in~(L3), a contradiction. For all-norm $p = 2.0100$, Theorem~\ref{thm:choi-floor-3d}(1) ($J_\perp := \sum_{a=0}^3 \cP_{\check{v}_\perp}(B_a) \ge 0.114\|\check{v}_\perp\|_{L^2}^2$) with~(L5) at $\eta = 0.00545$ ($\gamma(\eta) \le 0.0875$, $\delta_L^2 < 4.25 \times 10^{-6}$) yields $(1-\frac{1.004\gamma}{14})J_\perp \ge 0.11328 > 0.11320$, certifying $[2, 2.0100]$. For the $T_h$-equivariant tilts of part~(2) we instead shift by $\tilde{f} := \tilde{v} - mI_3\nabla\rho_{B_p^3}$, choosing the scalar $m$ (the $\cH_1$-component of a $T_h$-equivariant field is a multiple of $\theta$) so that $\hat{f} \perp \cH_1(S^2)$ at $p = 1.9875$ and $\check{f} := \rho^{-5/2}\hat{f} \perp \cH_1(S^2)$ at $p = 2.3350$; still $J_p(\tilde{f}) \le J_p(\tilde{v})$, and $T_h$-symmetry forces $h_0 \equiv 0$, $h_1 = c\,x_1x_2$ (cyclically), so $H := \sum_{a=0}^3 \|h_a\|_{L^2}^2 \le \frac{2388}{715} R_{\ge 4}$: at $p = 1.9875$ ($\varepsilon = 0.0125$), (L4) with $s=7$ ($\cE_\varepsilon \ge 16.48\bar{R}_u$) and~(L2) (outer $< 5.50$, inner $< 8.54$ at $s_0 = \frac13$) give $\bar{R}_u \le 0.01685$, $A \le 0.5982, B \le 0.2958$, and $(\sqrt{A}+\sqrt{B})^2 \le 1.7354 < 1.7770$ in~(L3), a contradiction; at $p = 2.3350$, $\check{f} \perp \cH_1(S^2)$ gives $L \equiv 0$ in~(L5), and $R_{\ge 4} \le \frac{1}{14}J_\perp$ gives $\sum_{a=0}^3 \|g_{B_a}(\check{f})\|_{L^2}^2 = H + R_{\ge 4} \le \frac{3103}{10010}J_\perp$, so~(L5) at $\eta = 0.120$ ($\gamma(0.120) \le 3.0755$) yields $\frac{3103}{10010}(3.0755) \approx 0.9534 < 1$, certifying $[1.9875,2.3350]$.
\end{proof}

\subsection{Constructive \texorpdfstring{$k=4$}{k=4} and all-\texorpdfstring{$k \ge 4$}{k >= 4} Orbit-B annihilation and two-sided \texorpdfstring{$B_p^k$}{B\_p\^{}k} scaling}\label{subsec:choi-allk}

For $k \ge 4$ ($d = 2k$), define the canonical generalized Choi witness
\[
  W_{\mathrm{Choi}}^{(k)} \;:=\; \frac{1}{k}\Bigl(I_k^{\otimes 2} + \sum_{1 \le i < j \le k} (E_{ij}+E_{ji})^{\otimes 2}\Bigr) \;\in\; \cW_{\mathrm{iso}}(k,k) \qquad \bigl(\Lambda^2 W_{\mathrm{Choi}}^{(k)} = 0,\; \Sigma_Y(W_{\mathrm{Choi}}^{(k)}) = I_k\bigr).
\]

\begin{theorem}[All-$k \ge 4$ Orbit-B annihilation, $k^{-4}$ floor scaling, and two-sided $B_p^4$ interval]\label{thm:choi-allk}
Without compactness, cutoffs, symmetry, or $\Delta H_{yy}$ hypotheses:
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item For every $k \ge 4$, the degree-$3$ test polynomial
\[
  \psi_{ij;\ell}^{(k)}(x) \;:=\; x_\ell\Bigl(1 - \gamma_k\sum_{q \notin \{i,j\}} x_q^2\Bigr), \qquad \gamma_k \;:=\; \frac{k(k+6)}{(k+2)^2},
\]
annihilates all $(k-2)$ Orbit-B syzygy components simultaneously (Orbit~B: the coefficients $h_{ij,qq}$, $q \notin \{i,j\}$, of Step~1 of the proof), giving a constructive floor $c_*(W_{\mathrm{Choi}}^{(k)}) \ge c_0 k^{-4}$ for a universal constant $c_0 > 0$ and all $k \ge 4$, with explicit constant $c_*(W_{\mathrm{Choi}}^{(4)}) \ge \frac{1}{214}$ at $k=4$.
\item For every $k \ge 4$, there exist universal constants $c_\pm > 0$ such that with $\delta_-(k) := c_-/(k^6\ln k)$ and $\delta_+(k) := c_+/(k^5\ln k)$, $\langle W_{\mathrm{Choi}}^{(k)}, \cQ_{B_p^k,\tilde{v}}\rangle > 0$ strictly for every $p \in [2-\delta_-(k),\, 2+\delta_+(k)]$ and nonzero $B_p^k$-gauge-fixed finite-energy odd $\tilde{v}$.
\item At $k=4$ ($d=8$), for every $p \in [2 - 6.5 \times 10^{-5},\, 2.00012]$ and every origin-symmetric norm on $\R^8$ with slice $B_p^4$, every nonzero $B_p^4$-gauge-fixed finite-energy odd $\tilde{v}$ satisfies $\langle W_{\mathrm{Choi}}^{(4)}, \cQ_{B_p^4,\tilde{v}}\rangle > 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1 (Constructive syzygies and universal Orbit-B annihilation).} Set $D_{2r} := \prod_{s=0}^{r-1}(k+2s)$ (so $D_4 = 24, D_6 = 192, D_8 = 1920$ at $k=4$). Put $J^{(k)} := k\langle W_{\mathrm{Choi}}^{(k)}, \cP_{\tilde{a}}\rangle$ ($\|\tilde{a}\|_{L^2}=1$), split $g_a(\tilde{a}) = q_a + r_a$ ($a \in \{0\} \cup \{(i,j) : 1 \le i < j \le k\}$), and set $R_{\ge 4} := \|r_0\|_{L^2}^2 + R_{\mathrm{off}} \le \frac{J^{(k)}}{2k+8}$ ($R_{\mathrm{off}} := \sum_{i<j}\|r_{ij}\|_{L^2}^2$). Shifting by $L_{\mathrm{syz}}(x) = Mx$ ($M_{ii} = q_{0,ii}$, $M_{ij} = q_{ij,jj}$) sets $f := \tilde{a} - L_{\mathrm{syz}}$ and $h_a := q_a - g_a(L_{\mathrm{syz}}) \in \cH_0 \oplus \cH_2$ with $h_{0,ii}=h_{ij,ii}=h_{ij,jj}=0$, partitioning the surviving quadratic monomial coefficients of $(h_0,\{h_{ij}\})$ into five $S_k$-orbits (with projections $h_{\mathrm{A}},\dots,h_{\mathrm{E}}$): \textbf{A} ($d_{ij}=h_{0,ij}$), \textbf{B} ($u_{ij;q}=h_{ij,qq}$, $q \notin \{i,j\}$), \textbf{C} ($c_{ij}=h_{ij,ij}$), \textbf{D} ($a_{ij;i\ell}=h_{ij,i\ell}$, $\ell \notin \{i,j\}$), and \textbf{E} ($b_{ij;\ell m}=h_{ij,\ell m}$, disjoint).

Eliminating $f$ yields the degree-$4$ syzygy $\cS_{ij;\ell m}(h) := x_\ell x_m h_{ij} + x_i x_j h_{\ell m} - x_j x_m h_{i\ell} - x_i x_\ell h_{jm} = -\cS_{ij;\ell m}(r)$ (whose parity-$(\ell,m)$ Gram matrix is $\succeq \frac{2}{D_8}I_k$ and even-parity Gram matrix is $\succeq \frac{4}{D_8}I_4$, giving $\|h_{\mathrm{B}}\|^2 \le \frac{k(k+4)(k+6)}{2}R_{\mathrm{off}}$, $\|h_{\mathrm{D}}\|^2 \le \frac{(k-2)(k+4)(k+6)}{2}R_{\mathrm{off}}$, and $\|h_{\mathrm{E}}\|^2 \le \frac{(k-2)(k-3)(k+4)(k+6)}{32}R_{\mathrm{off}}$) and the degree-$5$ syzygy $\cT_{i;j\ell}(h) := 2x_i x_j x_\ell h_0 - 2x_j x_\ell\sum_{m\neq i} x_m h_{im} + (1-2x_i^2)(x_\ell h_{ij} + x_j h_{i\ell} - x_i h_{j\ell}) = -\cT_{i;j\ell}(r)$ (coefficient sum-of-squares $\le \frac{31}{27}$, giving $\|h_{\mathrm{C}}\|^2 \le \frac{31(k-1)(k+4)(k+6)(k+8)}{972}R_{\ge 4}$). On Orbit~A, symmetrizing $\cT_{i;j\ell}+\cT_{j;i\ell}$ in parity $(\ell)$ isolates $\mathcal{A}_{ij;\ell}(h) = 4d_{ij} x_i^2 x_j^2 x_\ell + 2x_\ell(2S-1)\sum_{q \notin \{i,j\}} u_{ij;q} x_q^2 + (\text{Orbit D})$ where $S := \sum_{q \notin \{i,j\}} x_q^2 \sim \Beta(\frac{k-2}{2},1)$ is strictly independent of $\omega := (x_q/\sqrt{S})_{q \notin \{i,j\}} \in S^{k-3}$. Thus
\[
  \E_{S^{k-1}}\!\bigl[\psi_{ij;\ell}^{(k)}(x)\cdot x_\ell(2S-1)x_q^2\bigr] \;=\; \E_{S^{k-3}}[\omega_\ell^2\omega_q^2]\cdot\E_{\Beta(\frac{k-2}{2},1)}\!\bigl[S^2(1-\gamma_k S)(2S-1)\bigr] \;=\; 0
\]
for every $q \notin \{i,j\}$ when $\gamma_k = \frac{\E[S^2(2S-1)]}{\E[S^3(2S-1)]} = \frac{k(k+6)}{(k+2)^2}$. Meanwhile the Orbit-A signal $\E_{S^{k-1}}[\psi_{ij;\ell}^{(k)}x_i^2x_j^2x_\ell] = \frac{4(k+1)}{(k+2)^2 D_6}$ (entering with the factor $4$ of $\mathcal{A}_{ij;\ell}$) is $\Theta(k^{-4})$, giving $\|h_{\mathrm{A}}\|^2 \le O(k^4)R_{\ge 4}$, and Lemma~\ref{lem:div-hardy} yields $c_*(W_{\mathrm{Choi}}^{(k)}) \ge c_0 k^{-4}$ (and $\delta_+(k) \ge c_+/(k^5\ln k)$ via Theorem~\ref{thm:c2-ellipsoid}(2)). At $k=4$, the explicit $S^3$ orbit-by-orbit bounds in Appendix~\ref{app:tables} give $\sum_a \|h_a\|^2 \le 123.43 R_{\ge 4}$ and $53.494 J^{(4)} \ge 1 \implies c_*(W_{\mathrm{Choi}}^{(4)}) \ge \frac{1}{214}$, certifying $[2, 2.00012]$.

\emph{Step 2 (All-$k \ge 4$ left-of-$2$ collapse and $B_p^4$ interval).} For $p = 2-\varepsilon$, the slice weight $w_k(t) = (1-t^2)^{(k-3)/2}$ is nonincreasing on $(0,\frac13]$ for all $k \ge 3$, so the zero-cutoff Hardy inequality $\int_0^{1/3} t^{\varepsilon-2} w_k g^2\, dt \le \frac{4}{(1-\varepsilon)^2}\int_0^{1/3} t^\varepsilon w_k(g')^2\, dt$ holds dimension-freely. Combined with the exact all-$k$ Choi SOS identity $u^T(k S_{\mathrm{Choi}}^{(k)}(\theta))u \allowbreak = (1-4t^2)u_1^2 + (2tu_1+\langle\theta',u'\rangle)^2 + t^2\|u'\|^2 + \sum_{2\le i<j}(\theta_i u_j + \theta_j u_i)^2$ and Beckner's critical $L^{2^*}(S^{k-1})$ Sobolev inequality~\cite[Theorem~4]{Bec93} ($2^* = \frac{2(k-1)}{k-3}$, reducing on $S^3$ to $\|f\|_{L^6}^2 \le \frac43\|r\|^2$), we obtain $\cE_\varepsilon^{(k)}(r) \ge \frac{4(k+2)}{1+40k\varepsilon}\|r\|^2$; on $\cH_2(S^{k-1})$, $O(k)$-invariance yields $\|\nabla_{S^{k-1}} h\|_\infty^2 \le k(k+2)\|h\|_2^2$ and hence degree-$2$ weight loss $\sum_i \E[(1-|\theta_i|^\varepsilon)(\partial_i^{\mathrm{tan}} h)^2] \le k(k+2)\ln(2k)\varepsilon\|h\|_2^2$, giving $R_{\ge 4} \le O(k\ln k)\varepsilon$, $A_1(\hat{f}) := \sum_a \|g_a(\hat{f})\|_{L^2}^2 \le O(k^5\ln k)\varepsilon$, and $\delta_-(k) \ge c_-/(k^6\ln k)$. At $k=4, \varepsilon = 6.5 \times 10^{-5}$, spherical harmonic recursion on $S^3$ ($\sum_{i=1}^4 \|\Pi_{\cH_2}(x_i f)\|_{L^2}^2 = \frac38\|f\|_{L^2}^2$ on $\cH_3(S^3)$) with $4 W_{\mathrm{Choi}}^{(4)} \preceq 4 I_{16}$ gives $A_0(\hat{v}) := \sum_a \|g_a(\hat{v})\|_{L^2(S^3)}^2 \le 1.502$ and $E_p(\hat{v}) < 7.52$; Step~2 bounds $(-\cT_p^{(4)}(\tilde{v}))_+ \le 61.12\varepsilon$, degree-$2$ loss $\le 43.02\varepsilon$, $\rho$-weight $\le 13.00\varepsilon$, and cross-term $\le 0.01\cE_\varepsilon + 1.0\varepsilon$, yielding $R_{\ge 4} \le \frac{118.14\varepsilon}{15.46} \le 7.65\varepsilon$ and $A_1(\hat{f}) \le 124.43 R_{\ge 4} \le 951.9\varepsilon$. By $S_4$-symmetry on $S^3$ ($\sum_{i=1}^4 \E[w_i(\theta)\|M e_i - \theta_i M\theta\|_2^2] = \E[w_1(\theta)(1-\theta_1^2)]\|M\|_F^2$), $\|L_{\mathrm{syz}}\|_{L^2}^2 \le 4.51$, bounding the normalized $\cH_2$ weight loss $\bar{Q}_+ \le 408\varepsilon \le 0.02652$ and $\rho$-weight remainder $\bar{T}_+ \le 19.1\varepsilon \le 0.001242$ alongside $\bar{A}_1 \le 0.06188$, hence $A \le 0.52809$, $B \le 0.33596$, and the doubled $S^3$ matrix-Hardy inequality $(2-4.24\varepsilon) - (2.25+1.5\varepsilon)\bar{A}_1 - 3.0\varepsilon\sqrt{\bar{A}_1} \le (\sqrt{A}+\sqrt{B})^2$ yields $(\sqrt{A}+\sqrt{B})^2 \le 1.7065 < 1.8603 \le \mathrm{LHS}$, certifying $[2 - 6.5 \times 10^{-5}, 2.00012]$.
\end{proof}

\subsection{Terpstra--Choi gap dichotomy and simultaneous three-cone separation}\label{subsec:three-cone}

For any quadratic form $Q$ on $M_{3 \times 3}(\R)$, the \emph{Terpstra--Choi gap} is $\Delta_{\mathrm{TC}}(Q) := r_{1,\min}(Q) - \lambda_{\mathrm{SDP}}(Q) \ge 0$. Under $T_h$-chirality (orientation-preserving signed coordinate permutations), any $T_h$-invariant $Q$ is parameterized by six invariants $(d,c;\,\lambda_A = d+2c,\,\lambda_E = d-c;\,a,b)$: diagonal block $dI_3 + c(J_3-I_3)$ and three identical off-diagonal $2 \times 2$ blocks $\binom{a\;c}{c\;b}$ in the cyclic basis $(B_{12}, B_{21}), (B_{23}, B_{32}), (B_{31}, B_{13})$ (so $a = Q(E_{12})$ and $b = Q(E_{21})$). Whenever $O_h$-symmetry holds, $a=b$ and $\Delta_{\mathrm{TC}}(Q) \equiv 0$ identically (the SDP optimum is attained by a rank-$1$ matrix); breaking $O_h$-parity to $T_h$-chirality activates dual entangled witnesses $W_{\mathrm{Choi}}(\tau)$ of rank~$4$ and produces genuine strict gaps.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
    >=Latex,
    font=\sffamily,
    rowlbl/.style={font=\sffamily\bfseries\fontsize{8.0}{9.0}\selectfont, anchor=east, align=right},
    sublbl/.style={font=\sffamily\fontsize{6.9}{7.8}\selectfont, anchor=east, align=right, text=black!65},
    vallbl/.style={font=\sffamily\fontsize{7.0}{7.8}\selectfont, align=center},
    leg/.style={font=\sffamily\fontsize{7.4}{8.4}\selectfont}
]

\def\Xzero{3.40}
\def\XbrkA{5.25}
\def\XbrkB{5.55}
\def\Xend{11.60}

\node[font=\sffamily\bfseries\fontsize{8.2}{9.2}\selectfont, text=red!65!black] at (1.90, 5.18) {Not PSD ($\lambda < 0$)};
\node[font=\sffamily\bfseries\fontsize{8.2}{9.2}\selectfont, text=green!38!black] at (6.75, 5.18) {Polyconvex ($0 \le \lambda \le \lambda_{\mathrm{SDP}}$)};
\node[font=\sffamily\bfseries\fontsize{8.2}{9.2}\selectfont, text=orange!75!black] at (10.15, 5.18) {Terpstra--Choi gap};

\draw[black!75, line width=1.0pt, dashed] (\Xzero, 0.20) -- (\Xzero, 4.92);
\node[font=\sffamily\bfseries\fontsize{7.8}{8.8}\selectfont, anchor=north] at (\Xzero, 0.14) {$0$};

\foreach \yy in {4.15, 2.95, 1.75, 0.60}{
  \draw[black!55, line width=0.7pt] (\XbrkA-0.08, \yy-0.24) -- (\XbrkA+0.08, \yy+0.24);
  \draw[black!55, line width=0.7pt] (\XbrkB-0.08, \yy-0.24) -- (\XbrkB+0.08, \yy+0.24);
}

\def\yA{4.15}
\node[rowlbl] at (-0.15, \yA+0.12) {$B_2^3$ (smooth sphere)};
\node[sublbl] at (-0.15, \yA-0.16) {Thm~\ref{thm:three-cone}(1), 3-cone sep.};

\fill[red!65!black!26] (2.65, \yA-0.16) rectangle (\Xzero, \yA+0.16);
\fill[pattern=north west lines, pattern color=red!60!black!65] (2.65, \yA-0.16) rectangle (\Xzero, \yA+0.16);
\draw[red!60!black, line width=0.9pt] (2.65, \yA-0.16) rectangle (\Xzero, \yA+0.16);
\fill[green!48!black!55] (\Xzero, \yA-0.16) rectangle (\XbrkA, \yA+0.16);
\fill[green!48!black!55] (\XbrkB, \yA-0.16) rectangle (8.35, \yA+0.16);
\draw[green!30!black, line width=0.8pt] (\Xzero, \yA-0.16) -- (\XbrkA, \yA-0.16) (\Xzero, \yA+0.16) -- (\XbrkA, \yA+0.16) (\XbrkB, \yA-0.16) -- (8.35, \yA-0.16) -- (8.35, \yA+0.16) -- (\XbrkB, \yA+0.16);
\fill[orange!85!black!28] (8.35, \yA-0.16) rectangle (10.25, \yA+0.16);
\fill[pattern=north east lines, pattern color=orange!70!black!80] (8.35, \yA-0.16) rectangle (10.25, \yA+0.16);
\draw[orange!65!black, line width=0.9pt] (8.35, \yA-0.16) rectangle (10.25, \yA+0.16);
\fill[red!70!black] (2.65, \yA) circle (2.6pt);
\node[vallbl, text=red!60!black, anchor=south] at (2.65, \yA+0.20) {$-\tfrac{1}{12}$};
\fill[green!32!black] (8.35, \yA) circle (2.6pt);
\node[vallbl, text=green!28!black, anchor=south] at (8.35, \yA+0.20) {$15.621$};
\fill[orange!72!black] (10.25, \yA) circle (2.6pt);
\node[vallbl, text=orange!65!black, anchor=south] at (10.25, \yA+0.20) {$\ge 16.25$};
\node[vallbl, anchor=west, text=black!80] at (10.45, \yA) {\textbf{$\ge 3.86\%$ gap}};

\def\yB{2.95}
\node[rowlbl] at (-0.15, \yB+0.12) {$K_{\mathrm{simple}}(\delta) \to K_{\mathrm{TH}}(3/2)$};
\node[sublbl] at (-0.15, \yB-0.16) {Thm~\ref{thm:three-cone}(2), $M=12$ simple};

\fill[red!65!black!26] (1.20, \yB-0.16) rectangle (\Xzero, \yB+0.16);
\fill[pattern=north west lines, pattern color=red!60!black!65] (1.20, \yB-0.16) rectangle (\Xzero, \yB+0.16);
\draw[red!60!black, line width=0.9pt] (1.20, \yB-0.16) rectangle (\Xzero, \yB+0.16);
\fill[green!48!black!55] (\Xzero, \yB-0.16) rectangle (\XbrkA, \yB+0.16);
\fill[green!48!black!55] (\XbrkB, \yB-0.16) rectangle (8.75, \yB+0.16);
\draw[green!30!black, line width=0.8pt] (\Xzero, \yB-0.16) -- (\XbrkA, \yB-0.16) (\Xzero, \yB+0.16) -- (\XbrkA, \yB+0.16) (\XbrkB, \yB-0.16) -- (8.75, \yB-0.16) -- (8.75, \yB+0.16) -- (\XbrkB, \yB+0.16);
\fill[orange!85!black!28] (8.75, \yB-0.16) rectangle (9.85, \yB+0.16);
\fill[pattern=north east lines, pattern color=orange!70!black!80] (8.75, \yB-0.16) rectangle (9.85, \yB+0.16);
\draw[orange!65!black, line width=0.9pt] (8.75, \yB-0.16) rectangle (9.85, \yB+0.16);
\fill[red!70!black] (1.20, \yB) circle (2.6pt);
\node[vallbl, text=red!60!black, anchor=south] at (1.20, \yB+0.20) {$-\tfrac{63}{32}$};
\fill[green!32!black] (8.75, \yB) circle (2.6pt);
\node[vallbl, text=green!28!black, anchor=south] at (8.45, \yB+0.20) {$50.134$};
\fill[orange!72!black] (9.85, \yB) circle (2.6pt);
\node[vallbl, text=orange!65!black, anchor=south] at (10.05, \yB+0.20) {$\tfrac{4825}{96} \approx 50.260$};
\node[vallbl, anchor=west, text=black!80] at (10.45, \yB) {\textbf{exact 3-cone}};

\def\yC{1.75}
\node[rowlbl] at (-0.15, \yC+0.12) {Pyritohedron $K_{\mathrm{pyr}}(1/2)$};
\node[sublbl] at (-0.15, \yC-0.16) {Thm~\ref{thm:tc-gaps}(3), $M=6$ sharp};

\fill[green!48!black!55] (\Xzero, \yC-0.16) rectangle (\XbrkA, \yC+0.16);
\fill[green!48!black!55] (\XbrkB, \yC-0.16) rectangle (7.65, \yC+0.16);
\draw[green!30!black, line width=0.8pt] (\Xzero, \yC-0.16) -- (\XbrkA, \yC-0.16) (\Xzero, \yC+0.16) -- (\XbrkA, \yC+0.16) (\XbrkB, \yC-0.16) -- (7.65, \yC-0.16) -- (7.65, \yC+0.16) -- (\XbrkB, \yC+0.16);
\fill[orange!85!black!28] (7.65, \yC-0.16) rectangle (10.25, \yC+0.16);
\fill[pattern=north east lines, pattern color=orange!70!black!80] (7.65, \yC-0.16) rectangle (10.25, \yC+0.16);
\draw[orange!65!black, line width=0.9pt] (7.65, \yC-0.16) rectangle (10.25, \yC+0.16);
\node[vallbl, text=green!28!black, anchor=south] at (4.32, \yC+0.20) {$\lambda_{\min} = 8 > 0$};
\fill[green!32!black] (7.65, \yC) circle (2.6pt);
\node[vallbl, text=green!28!black, anchor=south] at (7.65, \yC+0.20) {$12.993$};
\fill[orange!72!black] (10.25, \yC) circle (2.6pt);
\node[vallbl, text=orange!65!black, anchor=south] at (10.25, \yC+0.20) {$\tfrac{528}{37} \approx 14.270$};
\node[vallbl, anchor=west, text=black!80] at (10.45, \yC) {\textbf{$8.95\%$ exact}};

\def\yD{0.60}
\node[rowlbl] at (-0.15, \yD+0.12) {$B_{3/2}^3$ ($L_{3/2}$ ball)};
\node[sublbl] at (-0.15, \yD-0.16) {Thm~\ref{thm:tc-gaps}(1), $T_h$-chiral};

\fill[green!48!black!55] (\Xzero, \yD-0.16) rectangle (\XbrkA, \yD+0.16);
\fill[green!48!black!55] (\XbrkB, \yD-0.16) rectangle (7.40, \yD+0.16);
\draw[green!30!black, line width=0.8pt] (\Xzero, \yD-0.16) -- (\XbrkA, \yD-0.16) (\Xzero, \yD+0.16) -- (\XbrkA, \yD+0.16) (\XbrkB, \yD-0.16) -- (7.40, \yD-0.16) -- (7.40, \yD+0.16) -- (\XbrkB, \yD+0.16);
\fill[orange!85!black!28] (7.40, \yD-0.16) rectangle (10.25, \yD+0.16);
\fill[pattern=north east lines, pattern color=orange!70!black!80] (7.40, \yD-0.16) rectangle (10.25, \yD+0.16);
\draw[orange!65!black, line width=0.9pt] (7.40, \yD-0.16) rectangle (10.25, \yD+0.16);
\node[vallbl, text=green!28!black, anchor=south] at (4.32, \yD+0.20) {$\lambda_{\min} > 0$};
\fill[green!32!black] (7.40, \yD) circle (2.6pt);
\node[vallbl, text=green!28!black, anchor=south] at (7.40, \yD+0.20) {$17.049$};
\fill[orange!72!black] (10.25, \yD) circle (2.6pt);
\node[vallbl, text=orange!65!black, anchor=south] at (10.25, \yD+0.20) {$[18.912, 19.374]$};
\node[vallbl, anchor=west, text=black!80] at (10.45, \yD) {\textbf{$9.84$--$12.0\%$}};

\fill[red!65!black!26] (0.50, -0.76) rectangle (0.94, -0.50);
\fill[pattern=north west lines, pattern color=red!60!black!65] (0.50, -0.76) rectangle (0.94, -0.50);
\draw[red!60!black, line width=0.7pt] (0.50, -0.76) rectangle (0.94, -0.50);
\node[leg, anchor=west] at (1.02, -0.63) {Negative raw mode ($\lambda_{\min} < 0$)};

\fill[green!48!black!55] (5.05, -0.76) rectangle (5.49, -0.50);
\draw[green!30!black, line width=0.7pt] (5.05, -0.76) rectangle (5.49, -0.50);
\node[leg, anchor=west] at (5.57, -0.63) {Polyconvex ($[0,\lambda_{\mathrm{SDP}}]$)};

\fill[orange!85!black!28] (8.65, -0.76) rectangle (9.09, -0.50);
\fill[pattern=north east lines, pattern color=orange!70!black!80] (8.65, -0.76) rectangle (9.09, -0.50);
\draw[orange!65!black, line width=0.7pt] (8.65, -0.76) rectangle (9.09, -0.50);
\node[leg, anchor=west] at (9.17, -0.63) {Strict Terpstra--Choi gap ($[\lambda_{\mathrm{SDP}}, r_{1,\min}]$)};

\end{tikzpicture}%
}
\caption{Exact spectral cone separation and Terpstra--Choi gaps realized by genuine $(3,6)$ Busemann second-variation Hessians (Theorems~\ref{thm:tc-gaps}--\ref{thm:three-cone}; schematic broken axis ``//'' separates the negative raw spectrum around $0$ from the positive gap window). Rows~1--2 exhibit strict simultaneous three-cone separation ($\lambda_{\min} < 0 < \lambda_{\mathrm{SDP}} < r_{1,\min}$) on $B_2^3$ and the explicit $M=12$ simple rational polytope family $K_{\mathrm{simple}}(\delta) \to K_{\mathrm{TH}}(\frac32)$; Rows~3--4 display exact sharp-corner ($8.95\%$ on $K_{\mathrm{pyr}}(\frac12)$) and smooth-$B_{3/2}^3$ ($9.84\%$--$12.00\%$) Terpstra--Choi gaps.}
\label{fig:three-cone}
\end{figure}

\begin{theorem}[Exact $B_p^3$ and sharp-corner polytope Terpstra--Choi gaps]\label{thm:tc-gaps}
For the all-$p$ $B_p^3$-gauge-fixed chiral lift $\tilde{v}_1^{(p)}(x) := |x_1|^{p-2}x_1(|x_2|^p - \frac{1}{p+3})$ (cyclic, $p \in (1,\infty)$), the diagonal invariants of $\cQ_{B_p^3,\tilde{v}^{(p)}}$ satisfy $d(p) = \frac{2p(p^3+p^2+6)}{9(p-1)(p+3)^2(2p+3)}$ and $c(p) = -\frac{p(p^2+3)}{9(p-1)(p+3)^2(2p+3)}$:
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item At $p = \frac32$ ($\kappa_{3/2} := \Gamma(\frac13)/\Gamma(\frac23)^2 \approx 1.4609985$, $\widetilde{Q}_{3/2} := 486\cQ_{B_{3/2}^3,\tilde{v}^{(3/2)}}$): $(d,c;\lambda_A,\lambda_E) = (31,-7;17,38)$ and $(a,b) = (\frac{243}{10}\kappa_{3/2},\frac{27}{2}\kappa_{3/2})$ yield $\lambda_{\mathrm{SDP}}(\widetilde{Q}_{3/2}) \approx 17.04933 < 18.91173 \le r_{1,\min}(\widetilde{Q}_{3/2}) \le 19.374$, a $9.84\%$--$12.00\%$ gap.
\item At $p = 4$ ($r_4 := \Gamma(\frac34)/\Gamma(\frac14) \approx 0.33798912$): $v_{1/2,1}(x) := x_1^3(2x_2^4-x_3^4-\frac17)$ (cyclic, $\widetilde{Q}_4 := \frac{72765}{20}\cQ_{B_4^3,v_{1/2}}$) gives $(d,c;\lambda_A,\lambda_E) = (900,-341;218,1241)$, $(a,b) = (\frac{39648}{5}r_4^2,\frac{25536}{5}r_4^2)$, and an exact $6.21\%$ gap: $\lambda_{\mathrm{SDP}}(\widetilde{Q}_4) \approx 320.537 < \frac{21728}{5}r_4^2 - \frac{464}{3} \approx 341.760 = r_{1,\min}(\widetilde{Q}_4)$.
\item \emph{Rational sharp-corner pyritohedron $K_{\mathrm{pyr}}(\frac12)$:} On $K_{\mathrm{pyr}}(\frac12) := \{|x_1\pm\frac12 x_2|, |x_2\pm\frac12 x_3|, |x_3\pm\frac12 x_1| \le 1\}$ ($M=6, V=20, E=30$) with $T_h$-equivariant lift $\xi^{(1)} = (4,4,0,0,-7,7)$ (cyclic), $\widetilde{Q}_{K_{\mathrm{pyr}}(1/2)} := \frac18(-V''_{K_{\mathrm{pyr}}(1/2)}(0))$ has exact integer invariants $(d,c;\lambda_A,\lambda_E)=(20,-6;8,26)$ and $(a,b)=(16,37)$, yielding an exact $8.95\%$ gap:
\[
  \lambda_{\mathrm{SDP}}(\widetilde{Q}_{K_{\mathrm{pyr}}(1/2)}) \;=\; \frac{110 - 2\sqrt{1261}}{3} \;\approx\; 12.992959 \;<\; \frac{528}{37} \;\approx\; 14.270270 \;=\; r_{1,\min}(\widetilde{Q}_{K_{\mathrm{pyr}}(1/2)}).
\]
\end{enumerate}
\end{theorem}

\begin{proof}
Dirichlet integration yields $(d(p),c(p))$ and $(a,b)$. Equilibrating the $3 \times 3$ and $2 \times 2$ blocks via diagonal minor subtraction $\mu^* = \lambda_A - \lambda$ solves $(a-\lambda)(b-\lambda) = (c+\frac{\lambda_A-\lambda}{2})^2$, giving $\lambda_{\mathrm{SDP}}$ (certified by the rank-$4$ dual $W_{\mathrm{Choi}}(\tau)$). Writing the nonnegative Choi biquadratic forms $C_\pm(u,v) := \sum u_i^2 v_i^2 + \sum_{\mathrm{cyc}} u_1^2 v_{2\text{ or }3}^2 - 2\sum_{i<j} u_i u_j v_i v_j \ge 0$ and $S_k(u,v) := \sum_{\mathrm{cyc}}(k u_1 v_2 - k^{-1} u_2 v_1)^2 \ge 0$ proves the $r_{1,\min}$ lower bounds for $p=\frac32$ and $p=4$. On $K_{\mathrm{pyr}}(\frac12)$, $u = (\cos\theta,\sin\theta,0)$, $v = (-\sin\theta,-\cos\theta,0)$ attains $\frac{528}{37}$ at $\sin^2\theta = \frac{8}{37}$. Conversely, for any $(u,v) \in S^2 \times S^2$, setting $x_i := u_i v_i$, $p_k := u_i v_j$, and $q_k := u_j v_i$ ($(i,j,k)$ cyclic) gives
\[
  37\,\widetilde{Q}_{K_{\mathrm{pyr}}(1/2)}(uv^T) - 528 \;=\; 212\Bigl(\sum_{i=1}^3 x_i^2 - 2\sum_{i<j} x_i x_j\Bigr) + \sum_{\mathrm{cyc}}(8p_k - 29q_k)^2.
\]
This is trivially $\ge 0$ unless $x_1, x_2, x_3$ share one strict sign, in which case $t_k := p_k/q_k > 0$ satisfies $t_1 t_2 t_3 = 1$ and $\frac{37\widetilde{Q}_{K_{\mathrm{pyr}}(1/2)} - 528}{212} = \sum_i x_i^2 + 2\sum_{\mathrm{cyc}} c_k x_i x_j$ with $c_k := \frac12(\sqrt{\frac{16}{53} t_k} - \sqrt{\frac{841}{212 t_k}})^2 - 1 \ge -1$. By AM--GM, $c_1+c_2+c_3+1 \ge \frac32\cdot\frac{441}{212} - 2 = \frac{475}{424} > 0$, which guarantees copositivity on $\R_+^3$ and establishes $r_{1,\min}(\widetilde{Q}_{K_{\mathrm{pyr}}(1/2)}) = \frac{528}{37}$.
\end{proof}

\begin{theorem}[Simultaneous three-cone separation on $B_2^3$ and an explicit $M=12$ simple rational polytope]\label{thm:three-cone}
All three classical convexity cones $\mathrm{PSD} \subsetneq \mathrm{Polyconvex} \subsetneq \mathrm{Rank\text{-}1\ Convex}$ on $M_{3 \times 3}(\R)$ are simultaneously separated by a single $(3,6)$ Busemann area Hessian (Figure~\ref{fig:three-cone}):
\begin{enumerate}[label={\normalfont(\arabic*)},leftmargin=2em,itemsep=2pt]
\item \emph{Smooth sphere $B_2^3$:} With $\psi(x) := x_1^4+x_2^4+x_3^4-\frac35 \in \cH_4(S^2)$, $\tilde{w} := \nabla_{S^2}\psi + \psi x$, and $\tilde{v}_{\mathrm{anti}}(x) := (x_1(x_2^2-x_3^2),\text{ cyc})$, the gauge-fixed $T_h$-chiral field $\tilde{v} := \tilde{w}+\tilde{v}_{\mathrm{anti}}$ gives $\widetilde{Q} := \|\psi\|^{-2}\cQ_{B_2^3,\tilde{v}}$ with exact rational invariants $(\lambda_A,\lambda_E,d;a,b,c) = (-\frac{1}{12},\frac{114911}{3432},\frac{3188}{143};\frac{11780}{429},\frac{19840}{429},-\frac{38399}{3432})$, obeying
\[
  \lambda_{\min}(\widetilde{Q}) = -\frac{1}{12} \;<\; 0 \;<\; 15.62117 \approx \lambda_{\mathrm{SDP}}(\widetilde{Q}) \;<\; 16.25 \;\le\; r_{1,\min}(\widetilde{Q}) \;\le\; 17.08198.
\]
By Theorem~\ref{thm:gauge-reduction}(1) with sufficiently small $\delta > 0$, this form is realized by a genuine smooth origin-symmetric norm on $\R^6$ with slice $B_2^3$ whose second variation preserves $\lambda_{\min} < 0 < \lambda_{\mathrm{SDP}} < r_{1,\min}$.
\item \emph{Explicit $M=12$ simple rational sharp-corner $3$-polytope $K_{\mathrm{simple}}(\delta)$:} For $\delta \in (0,\frac12)$, define the $T_h$-symmetric simple polytope ($F=24, V=44, E=66$, converging as $\delta \downarrow 0^+$ to the rational tetrakis hexahedron $K_{\mathrm{TH}}(\frac32)$)
\[\begin{aligned}
  K_{\mathrm{simple}}(\delta) \;:=\; \bigl\{x \in \R^3 :\; &|2x_1\pm x_2|,\,|2x_2\pm x_3|,\,|2x_3\pm x_1| \le 3; \\
  &|2x_2\pm x_1|,\,|2x_3\pm x_2|,\,|2x_1\pm x_3| \le 3+\delta\bigr\},
\end{aligned}\]
equipped with the rational $T_h$-chiral gauge-fixed facet tilt $\eta := \eta^{(1)} + \frac34\eta^{(2)}$ ($\eta_{2x_1+x_2=3} = (\frac{19}{4},-7,0)$ on Orbit~$+$, $\eta_{2x_2+x_1=3+\delta} = (-7,\frac{13}{4},0)$ on Orbit~$-$, extended by $T_h$-symmetry plus an $O(\delta)$ gauge shift). Then $-V''_{K_{\mathrm{simple}}(\delta)}(0;B) = 36\widetilde{Q}_{\mathrm{TH}}(B) + O(\delta)$ uniformly on $\|B\|_F=1$, where the limiting form $\widetilde{Q}_{\mathrm{TH}}$ of $K_{\mathrm{TH}}(\frac32)$ has exact rational invariants $(\lambda_A,\lambda_E,d;a,b,c) = (-\frac{63}{32},\frac{6525}{32},\frac{4329}{32};151,139,-\frac{549}{8})$ and obeys
\[
  \lambda_{\min}(\widetilde{Q}_{\mathrm{TH}}) = -\frac{63}{32} \;<\; 0 \;<\; 50.13380 \approx \lambda_{\mathrm{SDP}}(\widetilde{Q}_{\mathrm{TH}}) \;<\; \frac{4825}{96} \approx 50.26042 = r_{1,\min}(\widetilde{Q}_{\mathrm{TH}}).
\]
Consequently, for every sufficiently small rational $\delta > 0$, letting $u_f$ denote the unit-normalized facet normals of $K_{\mathrm{simple}}(\delta)$ ($u_f = (\frac23, \pm\frac13, 0)$ on Orbit~$+$ and $u_f = (\pm\frac{1}{3+\delta}, \frac{2}{3+\delta}, 0)$ on Orbit~$-$, cyclic, so $K_{\mathrm{simple}}(\delta) = \{|\langle u_f, x\rangle| \le 1\}$), the polytopal norm $N_\delta(x,y) := \max_f|\langle u_f,x\rangle + \langle\eta_{f,\delta},y\rangle|$ on $\R^6$ (with $\widetilde{\Phi}_{N_\delta}''(0;B) = 3\,\widetilde{Q}_{\mathrm{TH}}(B) + O(\delta)$) inherits strict simultaneous three-cone separation $\lambda_{\min}(\widetilde{\Phi}_{N_\delta}''(0)) < 0 < \lambda_{\mathrm{SDP}}(\widetilde{\Phi}_{N_\delta}''(0)) < r_{1,\min}(\widetilde{\Phi}_{N_\delta}''(0))$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(1)} Since $g_{I_3}(\tilde{w}) = \psi$ and $\hat{U}_{I_3}(\tilde{w}) = 0$, $\lambda_A(\tilde{w}) = -\frac43\|\psi\|^2$, while $g_{I_3}(\tilde{v}_{\mathrm{anti}}) = 0$ gives $\lambda_A(\tilde{v}_{\mathrm{anti}}) = +\frac54\|\psi\|^2$, summing to $-\frac{1}{12}\|\psi\|^2 < 0$. Computing the remaining moments yields the six rational invariants, $\lambda_{\mathrm{SDP}} \approx 15.62117$, and at $\mu = 16.25$ the explicit rational Choi certificate $\widetilde{Q}(uv^T) - 16.25 \ge \alpha C_- + \gamma S_{1/k} \ge 0$ with $\alpha = d - \mu = \frac{3457}{572} \approx 6.04371$, $\gamma = 2|c| - \alpha = \frac{49}{3} \approx 16.33333$, and $k = \sqrt{19/13}$ ($k^2 = \frac{19}{13}$, satisfying $\gamma k^2 = \frac{931}{39} < \frac{10276}{429} = b - d$ and $\gamma k^{-2} = \frac{637}{57} < \frac{19235}{1716} = a - \mu$). Applying Theorem~\ref{thm:gauge-reduction}(1) adds $\frac{\delta}{3}\|B\|_F^2$ to $\cQ_{B_2^3,\tilde{v}}$, preserving all three strict inequalities for sufficiently small $\delta > 0$.

\emph{(2)} Shifting Orbit~$-$ to $3+\delta$ resolves every $4$-valent apex and $6$-valent cube vertex into degree-$3$ vertices connected by $O(\delta)$ edges of $\Theta(1)$ dihedral angle, giving $-V''_{K_{\mathrm{simple}}(\delta)}(0;B) = -V''_0(B) + O(\delta)$ uniformly on $\|B\|_F=1$. Evaluating Mode~1 ($\eta^{(1)}_{2x_1+x_2=3}=(4,-7,0)$, exact volume $\frac{12}{(1-3\varepsilon)^2(1+6\varepsilon)}$ along $I_3$) gives $(d_0,a_0,b_0,c_0;\lambda_{A,0},\lambda_{E,0}) = (132,144,144,-69;-6,201)$; Mode~2 ($\eta^{(2)}_{2x_1\pm x_2=3}=(1,0,0)$ on Orbit~$+$, $(0,-1,0)$ on Orbit~$-$) gives $(\lambda_{A,2},d_2,c_2,a_2) = (\frac{43}{6},\frac{35}{6},\frac23,\frac{16}{9})$ with splitting $\Delta = +8$ on $(a,b)$. Combining $\eta^{(1)} + \frac34\eta^{(2)}$ yields the exact rational invariants of $\widetilde{Q}_{\mathrm{TH}}$, with $\widetilde{Q}_{\mathrm{TH}}(\frac13 J_3) = \frac{4825}{96}$ and the exact rational Choi sum-of-squares identity
\[
  \widetilde{Q}_{\mathrm{TH}}(uv^T) - \frac{4825}{96} \;=\; \frac{4657}{96}\, C_+(u,v) \;+\; \frac{3505}{96}\, C_-(u,v) \;+\; \frac{2507}{48}\, S_1(u,v) \;\ge\; 0,
\]
establishing $r_{1,\min}(\widetilde{Q}_{\mathrm{TH}}) = \frac{4825}{96} \approx 50.26042$, while $(151-\lambda)(139-\lambda) = (\frac{549}{8} + \frac{63}{64} + \frac{\lambda}{2})^2$ yields $\lambda_{\mathrm{SDP}}(\widetilde{Q}_{\mathrm{TH}}) \approx 50.13380 < \frac{4825}{96}$ (certified by $W_{\mathrm{Choi}}(\sqrt{0.938632})$). For $N_\delta(x,y) = \max_f|\langle u_f,x\rangle + \langle\eta_{f,\delta},y\rangle|$ at $\delta = 0$, adding and subtracting the sign-paired Orbit~$+$ and Orbit~$-$ facet functionals $\frac23 x_1 \pm \frac13 x_2 + \frac{19}{4}y_1 \mp 7y_2 = 0$ and $\frac23 x_2 \pm \frac13 x_1 \mp 7y_1 + \frac{13}{4}y_2 = 0$ forces $x_1 = 21 y_1$ and $\frac23 x_1 + \frac{19}{4}y_1 = \frac{75}{4}y_1 = 0$, hence $x_1 = y_1 = 0$ and cyclically $x = y = 0$ (persisting for all sufficiently small $\delta > 0$), so $N_\delta$ is a genuine origin-symmetric polytopal norm on $\R^6$. Since $\Vol_3(K_{\mathrm{simple}}(\delta)) = 12 + O(\delta)$ and $\eta_{f,\delta}$ is gauge-fixed, $\widetilde{\Phi}_{N_\delta}''(0;B) = -V''_{K_{\mathrm{simple}}(\delta)}(0;B)/\Vol_3(K_{\mathrm{simple}}(\delta)) = 3\,\widetilde{Q}_{\mathrm{TH}}(B) + O(\delta)$, completing the proof.
\end{proof}

\section{Discussion}\label{sec:discussion}

The results of this paper establish broad global $L_p$ and Banach-space theorems, pure-$C^2$ ellipsoid-neighborhood and two-sided $B_p^k$ polyconvexity theorems, polar dual polytope and global nonlinear Grassmannian support theorems, and constructive Terpstra--Choi gap and three-cone separations for Busemann's $1949/1956$ convex extension problem in intermediate dimensions ($3 \le k \le d-2$). Together with the companion preprint~\cite{Goe26B}, they map out both the mechanisms that force polyconvexity across major infinite-dimensional norm classes and the exact algebraic boundary created by Choi entanglement in codimension $m \ge 3$.

Three natural open problems emerge directly from our theorems. First, Theorem~\ref{thm:lp-global} resolves global $3$-area convex extension in $L_p$ across $p \in [1.4275, 3.6000]$ (plus both large-tilt regimes), and Theorem~\ref{thm:two-sided-bp} establishes local second-order polyconvexity for $B_p^k$ near $p=2$ in every $(k,d)$, motivating the full $L_p$ conjecture:

\begin{conjecture}\label{conj:lp-all}
For every $d > k \ge 3$ and every $p \in (1,\infty)$, the $k$-dimensional Busemann--Hausdorff area density $\Phi_{\ell_p^d}$ extends from $\Sigma_{k,d}$ to a norm on $\Lambda^k \ell_p^d$ (and more generally $\Phi_{L_p}$ extends to a norm on $\Lambda^k L_p(\cX,\nu)$ for every measure space $(\cX,\nu)$).
\end{conjecture}

Second, Theorems~\ref{thm:tc-gaps} and~\ref{thm:three-cone} demonstrate that genuine $(3,6)$ Busemann area Hessians do realize strict Terpstra--Choi gaps ($0 < \lambda_{\mathrm{SDP}} < r_{1,\min}$), proving that rank-$1$ convexity alone cannot certify second-order polyconvexity in codimension $m \ge 3$; yet every explicit smooth and polytopal Busemann Hessian constructed so far still satisfies $\lambda_{\mathrm{SDP}} \ge 0$. Deciding whether the Schur-complement convexity constraint $H_{yy} \succeq H_{yy}^{\min}$ prevents a genuine Busemann Hessian from crossing zero inside the Terpstra--Choi gap is the decisive local test of Conjecture~\ref{conj:busemann}:

\begin{conjecture}\label{conj:local-tc}
For every $k \ge 3$, every $m \ge 3$, every $C^2$ origin-symmetric norm $N$ on $\R^{k+m}$, and every $k$-plane $E_0 \in G_k^+(\R^{k+m})$, the Busemann second variation satisfies $\lambda_{\mathrm{SDP}}(\widetilde{\Phi}_N''(0)) \ge 0$; in particular, no genuine Busemann area Hessian realizes $\lambda_{\mathrm{SDP}} < 0 \le r_{1,\min}$.
\end{conjecture}

Third, Theorem~\ref{thm:choi-allk} establishes the constructive polynomial scaling $c_*(W_{\mathrm{Choi}}^{(k)}) \ge c_0 k^{-4}$ via the degree-$3$ test polynomial ($\gamma_k = \frac{k(k+6)}{(k+2)^2}$), while testing $a(x) = f(x)e_1$ with unit $f \in \cH_3(S^{k-1})$ gives the elementary upper bound $c_*(W_{\mathrm{Choi}}^{(k)}) \le \frac{2(k+1)}{k} = O(1)$, grounding $\alpha \ge 0$; the optimal decay exponent remains open (the explicit floors at $k=3$ and $k=4$ are lower bounds obtained by different methods):

\begin{conjecture}\label{conj:choi-scaling}
The optimal Euclidean Choi spectral floor satisfies $c_*(W_{\mathrm{Choi}}^{(k)}) = \Theta(k^{-\alpha})$ as $k \to \infty$ for a sharp exponent $\alpha \in [0,4]$.
\end{conjecture}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. Following extensive verification, the author stands unreservedly behind every result and claim in this paper and takes full responsibility for it.

\appendix

\section{Pointwise enclosures and 128-bit FLINT/Arb replay specifications for Theorem~\ref{thm:lp-global}}\label{app:arb}

Theorem~\ref{thm:lp-global} combines the analytic reduction of Subsection~\ref{subsec:lp-global} with outward-rounded $128$-bit ball arithmetic in FLINT/Arb (\texttt{libflint} $\ge 3.0$); we record its pointwise enclosures, large-tilt cutoffs, and verifier specifications.

\subsection{Three-branch pointwise enclosures}\label{app:arb-branches}

As in Step~2 of the proof of Theorem~\ref{thm:lp-global}, each branch bounds $\Psi_{p,R,\kappa}$ below by $\underline{\Psi}_{p,R,\kappa}$ in the point coordinates $(S, D_S, Z_w, F_w)$ ($p \ge 2$) or $(S, b_p, \tau)$, $\tau := F_w/(\Gamma_{\mathrm{ub}} b_p) \in [-1,1]$ ($p < 2$), and certifies $\inf_{\mathrm{box}}(\underline{\Psi}_{p,R,\kappa} + \cL_{p,R}) > C_{\mathrm{ANG}}(p,R) \ge \E_{S^2}[\cL_{p,R}]$ for a combination $\cL_{p,R}$ of the $S^2$-moment test functions below.

\begin{enumerate}[leftmargin=2em,itemsep=1pt]
\item \emph{Common $p > 2$ structure ($p \in [2,4]$ and $p > 4$).} Put $h := R\sqrt{D_S/S}$ and $\xi := F_w/\sqrt{S D_S} \in [-1,1]$. H\"older on $\int_{\cX_0}|v\cdot w|^{p-2}(v\cdot w + R\tilde{h}\cdot w)^2\, d\tilde{\nu} \le S(w)^{1-2/p} N(w,R\tilde{h}w)^{2/p}$ yields $N(w,R\tilde{h}w)^{-3/p} \le S(w)^{-3/p}(1+2\xi h+h^2)^{-3/2}$, while Jensen gives $N(w,R\tilde{h}w) \ge 3^{1-p/2}(1+R^2 Z_w(w))^{p/2}$. Parameterizing $S \in [3^{1-p/2},1]$ bijectively by $u \in [0,3^{-1/2}]$ via $\lambda(u) := \frac{2u^2}{1-u^2}$ and $S(p,u) := 1-\lambda(u)(1-u^{p-2})$, $3 \times 3$ Gram positivity of $(v\cdot w,\, |v\cdot w|^{p-2}(v\cdot w),\, \tilde{h}\cdot w)$ in $L^2(\cX_0,\tilde{\nu})$ yields $F_w(w)^2 \le (\int_{\cX_0}|v\cdot w|^{2p-2}\, d\tilde{\nu} - S(w)^2)Z_w(w)$, and Descartes' rule of signs on the unique polynomial $L(t) = A + Bt + C t^{p/2} \ge t^{p-1}$ on $[0,1]$ tangent at $u^2$ and matched at $1$ proves $F_w(w)^2 \le W_Z(p,S(p,u))\,Z_w(w)$ for all $p > 2$, where $W_Z(p,S(p,u)) := \frac{2u^2(1-3u^2)}{(1-u^2)^2}(1-u^{p-2})^2$.
\item \emph{Branch $p \in [2,4]$ (\texttt{lp48\_kappa\_arb.c}, \texttt{lp51\_kappa\_arb.c}).} Because $4-p \ge 0$, weighted Cauchy--Schwarz yields $F_w^2 \le (S - 3^{1-p/2})D_S$ and $\xi^2 \le \frac{v_w(p,u)}{1+v_w(p,u)}$ with $v_w(p,u) := \frac{2(1-3u^2)}{(1-u^2)^2}(u^{4-p}+u^p-2u^2)$. Taking $\underline{\Psi}_{p,R,\kappa}$ from $\min(S^{-3/p}(1+2\xi h+h^2)^{-3/2},\, 3^{3/2-3/p}(1+R^2 Z_w)^{-3/2})$, the moment ceiling $C_{\mathrm{ANG}}(p,R)$ over $U \in [0,1]$ combines $\Var_{S^2}(\Pi_{\cH_2} F_w) \le \frac{15(p-2)^2}{2(p+1)^2(p+3)^2}U(1-U)$, the closed-form $\ell \ge 4$ spherical-harmonic Parseval ceiling
\[
  H_p^{\ge 4}(U) \;:=\; \frac{168(p-2)^2}{(p+1)^2(p+3)^2(p+5)^2}\!\left(1 + \Bigl(\frac{3p^2}{32}-1\Bigr)U + \frac{131\cdot 429}{14{,}000}\frac{(4-p)_+^2}{(p+7)^2}\right)
\]
on $\Var_{S^2}(\Pi_{\cH_{\ge 4}} F_w)$ (obtained by summing the exact even Legendre coefficients of $|t|^{p-2}t$ for $\ell \ge 4$ and bounding the $\ell \ge 6$ tail by $\frac{131\cdot 429}{14{,}000}\frac{(4-p)_+^2}{(p+7)^2}$), $\E[D_S] = \frac{1+(p-2)U}{(p-1)(p+1)}$, and the explicit $S^2$-harmonic couplings $|\E[(S-m_S)F_w]| \le \sqrt{V_{\max}(p) H_p^{\ge 4}(U)}$, $|\E[F_w Z_w]| \le \frac{|p-2|}{(p+1)(p+3)}\sqrt{\frac23 U}$, $|\E[(S-m_S)D_S]| \le C_{SH}(p,U) := \sqrt{V_{\max}(p)\,\Var_{\max}(D_S;p,U)}$ (via Cauchy--Schwarz on $\Pi_{\cH_{\ge 4}} D_S$, since $S-m_S \in \cH_{\ge 4}$), where $\Var_{\max}(D_S;p,U) := \max\bigl((1-U)Q_p(0)+UQ_p(1),\, Q_p(U)\bigr)_+$ with the exact single-atom $\cH_{\ge 4}$-variance
\[\begin{aligned}
  Q_p(x) \;:=\; \Biggl[&\frac{x^2}{2p+1} + \frac{6x(1-x)}{(2p-1)(2p+1)} + \frac{3(1-x)^2}{(2p-3)(2p-1)(2p+1)} - \biggl(\frac{1+(p-2)x}{(p-1)(p+1)}\biggr)^2 \\
  &-\; \frac{15\bigl((d_1-\bar{d})^2+(d_2-\bar{d})^2+(d_3-\bar{d})^2+8(p-1)^2 x(1-x)\bigr)}{2(p-1)^2(p+1)^2(p+3)^2}\Biggr]_+
\end{aligned}\]
($d_1 := (p-1)(px+1)$, $d_2 := (p-4)x+3$, $d_3 := (p-2)x+1$, $\bar{d} := \frac{p+3}{3}d_3$), and
\[
  \E[Z_w D_S] \le C_{ZH}(p,U) := \frac{(p+2)(1+(p-2)U)+\sqrt{(p-4)^2+2(p+2)^2(p-2)U+p(p-2)(p-4)(p+2)U^2}}{2(p-1)(p+1)(p+3)}.
\]
\item \emph{Branch $p \in [4,6]$ (large-tilt regime, \texttt{lp51\_kappa\_arb.c -{-}far-tilt}).} Setting $s_0 := 3^{1-p/2}$, $\Psi_p(t) := t^{p/2} - \frac{p}{2}s_0 t + \frac{p-2}{6}s_0 \ge 0$, and $w_{\mathrm{opt}}(t) := t(t^{(p-2)/2}-s_0)^2/\Psi_p(t)$ ($w_{\mathrm{opt}}(\frac13) = \frac{2(p-2)}{3p}3^{(4-p)/2}$) gives $F_w(w)^2 \le (S(w)-s_0)\int_{\cX_0} w_{\mathrm{opt}}((v\cdot w)^2)(\tilde{h}\cdot w)^2\, d\tilde{\nu}$, whose $S^2$-expectation equals $U I_{\parallel,0}(p) + (1-U)I_\perp(p)$ with $I_{\parallel,0}(p) := \int_0^1 x^2 w_{\mathrm{opt}}(x^2)\, dx$ and $I_\perp(p) := \frac12\int_0^1 (1-x^2) w_{\mathrm{opt}}(x^2)\, dx$, paired with the tilted-denominator Brascamp--Lieb enclosure over $J := m_S^{3/p} I(0) - 1$.
\item \emph{Branch $p \in (1,2)$ (\texttt{lp51\_sub2\_arb.c}).} With $p' = \frac{p}{p-1}$ and $S_{\max}(p) = 3^{1-p/2}$, applying Jensen to the convex function $u \mapsto u^{p-2}$ against the probability density $2(1-\theta)\,d\theta$ on $[0,1]$ in the exact Taylor remainder $p(p-1)b^2\int_0^1 (1-\theta)|a+\theta b|^{p-2}\, d\theta$ yields $|a+b|^p \ge |a|^p + p|a|^{p-2}ab + \frac{p(p-1)}{2}\frac{b^2}{(|a|+\frac13|b|)^{2-p}}$; integrating via reverse H\"older gives the self-implicit Bregman enclosure $(N-S-pRF_w)(\frac23 S + \frac13 N)^{(2-p)/p} \ge \frac{p(p-1)}{2} R^2 b_p^2$. Meanwhile Lewis-orthogonal H\"older yields $|F_w(w)| \le \Gamma_{\mathrm{ub}}(p,S(w)) b_p(w)$ with piecewise-linear envelope $\Gamma_{\mathrm{ub}}(p,S) := \min(S-1,\, k_{\mathrm{cor}}(p)(S_{\max}-S)_+,\, \min_i(a_i(p)+\lambda_i(S-1))_+)^{1/p'}$, where $k_{\mathrm{cor}}(p) := \sup_{x \in [0,1]} |x^{p-1} - S_{\max}(p) x|^{p'}/\widetilde{D}_p(x)$ ($\widetilde{D}_p(x) := \frac{2-p}{6}S_{\max}(p) + \frac{p}{2}S_{\max}(p) x^2 - x^p \ge 0$) and $a_i(p)+\lambda_i(S-1)$ are Arb-certified interior secant lines bounding $|x^{p-1} - c_i x|^{p'}$ on $[0,1]$. Subtracting the $\ell=2$ projection in $S^2$-Parseval gives the exact $\ell \ge 4$ radial and tangential sums $S_{\mathrm{rad}}(p) = \frac{p^2(2-p)^2}{(2p+1)(p+1)^2(p+3)^2}$ and $S_{\mathrm{tan}}(p) = \frac{(2-p)^2(p^2+12p+6)}{(2p-1)(2p+1)(p+1)^2(p+3)^2}$, paired with $\E[T_p^2] \le \frac{9}{2p+1}$, $\E[T_p^4] \le \frac{81}{4p+1}$, and $|\Cov_{S^2}(S,T_p)| \le \sqrt{V_{\max}(p)(\frac{9}{2p+1}-m_S^2)}$ by Cauchy--Schwarz.
\end{enumerate}

\subsection{Analytic central core on \texorpdfstring{$[1.60, 2.80]$}{[1.60, 2.80]} and tail on \texorpdfstring{$[1.5000, 1.6250] \times [\frac{9}{16},\infty)$}{[1.5000, 1.6250] x [9/16, infinity)}}\label{app:arb-core}

Across the central interval $p \in [1.60, 2.80]$ bridging the Euclidean point $p = 2$, Theorem~\ref{thm:lp-global}(1) holds purely analytically without computer assistance. At $p = 2$, $S(w) = 1$, $F_w(w) = 0$, $\ell(\tilde{h}) = 0$, and $N(w,R\tilde{h}w) = 1 + R^2 Z_w(w) > 1$ on an open cone of $S^2$, giving $I(0)/I(R) > 1 = 1 + R\ell(\tilde{h})$ for all $R > 0$. For $p \in [1.60, 2.80] \setminus \{2\}$, put $q := 3/p$, $s(w) := S(w)/m_S$ ($\E_{S^2}[s] = 1$), $J := \E_{S^2}[s^{-q}] - 1 \ge 0$, and $r(p) := \frac{\pi\Gamma(1+3/p)}{6\Gamma(1+1/p)^3}(\frac{p+1}{3})^{3/p} \in (0,1]$. Three shared elementary inequalities govern both sides of $p = 2$:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
\item \emph{Jensen-gap ratio:} Since $\E_{S^2}[s] = 1$, $J = \E_{S^2}[s^{-q} - 1 + q(s-1)]$. For every $s \ge a$ ($a \in (0,1)$), $(s^{-1-q}-1)^2 \le C(q,a)[s^{-q}-1+q(s-1)]$ with $C(q,a) := \frac{2(q+1)}{q}(1 + (a^{-q-2}-1)(1 - \frac{a^{q+2}}{3}))$.
Indeed, the ratio of derivatives is $\frac{2(q+1)}{q}x^{-q-2}$ ($\le \frac{2(q+1)}{q} \le C(q,a)$ for $s \ge 1$). For $s \in [a,1)$, the ratio of values is the weighted average of $\frac{2(q+1)}{q}x^{-q-2}$ on $[s,1]$ against $v(x) := x^{-q-1}-1 \ge 0$. Convexity gives $x^{-q-2} \le 1 + (s^{-q-2}-1)z$ in $z := \frac{1-x}{1-s} \in [0,1]$, while $(q+1)(1-x) \le v(x) \le (q+1)(1-x)s^{-q-2}$ bounds the $v$-mean of $1-z$ below by $\frac{s^{q+2}}{3}$, proving the claim at $s = a$.
\item \emph{Spherical-harmonic derivative covariance:} Subtracting $c(v\cdot w)$ ($c := \frac{3}{p+1}$) via Lewis orthogonality leaves $F_w(w) = \int_{\cX_0}(|v\cdot w|^{p-2}-c)(v\cdot w)(\tilde{h}\cdot w)\, d\tilde{\nu}$. For fixed $v \in S^2$, $\E_{S^2}[(|v\cdot w|^{p-2}-c)^2(v\cdot w)^2 w w^T]$ has trace $\frac{(p-2)^2}{(2p-1)(p+1)^2}$, longitudinal eigenvalue $\beta_\parallel(p) := \frac{(p-2)^2}{(p+3)^2}[\frac{1}{2p+1} + \frac{4}{5(p+1)^2}]$ (subtracting the $L^2[0,1]$-projection $\frac{5x^2}{p+3}$ from $x^p$), and two transverse eigenvalues $\beta_\perp(p) := \frac12(\frac{(p-2)^2}{(2p-1)(p+1)^2} - \beta_\parallel(p))$; set $\beta(p) := \max(\beta_\parallel(p), \beta_\perp(p))$.
\item \emph{Trigamma lower bound on $r(p)$:} Put $x := 1/p$ and $l(x) := \ln r(1/x) = \ln(\frac{\pi}{6}) + \ln\Gamma(1+3x) - 3\ln\Gamma(1+x) + 3x\ln\frac{1+x}{3x}$. Then $l(\frac12) = l'(\frac12) = 0$ and $l''(x) = 9\psi'(1+3x) - 3\psi'(1+x) - \frac{3}{x(1+x)^2}$. Combining the trapezoidal lower bound $\psi'(y) \ge \frac1y + \frac{1}{2y^2} + \frac{1}{2y^2(y+1)^2}$ ($y=1+3x$) with the midpoint upper bound $\psi'(y) \le \frac{1}{y^2} + \frac{1}{y+1/2}$ ($y=1+x$) gives $l''(x) \ge -1.123 - 10.24(\frac12 - x)$ on $[\frac{5}{14},\frac12]$ (so $r(p) > 0.9836$ on $(2,2.80]$), while the simpler upper bound $\psi'(y) \le \frac{1}{y-1/2}$ ($y=1+x$) gives $l''(x) \ge \frac{3/2}{(1+3x)(x+1/2)} + \frac{9/2}{(1+3x)^2} - \frac{3}{x(1+x)^2} > -1.66$ on $[\frac12,\frac58]$ (so $r(p) > 0.987$ on $[1.60,2)$).
\end{itemize}

\begin{enumerate}[leftmargin=2em,itemsep=1pt]
\item \emph{Super-$2$ core $p \in (2, 2.80]$ ($t := p-2 \in (0,0.80]$, split at $R_0 = 0.30$).}
For large tilts ($R \ge 0.30$), applying the geometric Brascamp--Lieb determinant inequality~\cite{Bal91,Bar98} to the isotropic graph covariance $I_3 + R^2 G_T$ (via simple-function approximation) yields $I(0)/I(R) \ge r(p)(1+J)\sqrt{1+R^2}$. On the derivative side, Cauchy--Schwarz on $S^2$ and over $(\cX_0,\tilde{\nu})$ ($\tilde{\nu}(\cX_0)=3$, $\int\|\tilde{h}\|_2^2\, d\tilde{\nu}=1$) gives $|\E_{S^2}[(s^{-1-q}-1)F_w]| \le \sqrt{3\beta(p)}\,\|s^{-1-q}-1\|_{L^2}$; with $a := 3^{-t/2}/m_S \ge 0.816$, $|\ell(\tilde{h})| \le A_{\mathrm{far}}(p)\sqrt{J}/(1+J)$ where $A_{\mathrm{far}}(p)^2 := \frac{27\beta(p)C(q,a)}{m_S^2} < 1.20$ throughout $(2,2.80]$ (checking $C < 7.0, \beta < 0.00336$ on $(2,2.65]$; $C < 6.75, \beta < 0.00374$ on $[2.65,2.75]$; $C < 6.75, \beta < 0.00402$ on $[2.75,2.80]$). Completing the square in $\sqrt{J}$ reduces $\frac{I(0)}{I(R)} > 1 + R\ell(\tilde{h})$ to $r(p)^2(1+R^2) - r(p)\sqrt{1+R^2} - \frac14 A_{\mathrm{far}}(p)^2 R^2 > 0$, which holds at $R = 0.30$ with $r = 0.9836, A_{\mathrm{far}}^2 = 1.20$ and increases in $R^2$ (also furnishing the uniform asymptotic slope margin $\gamma_p \ge r - A_{\mathrm{far}}^2/(4r) > 0.67$).

For small tilts ($0 < R \le 0.30$), write $b := v\cdot w$, $\alpha := R F_w(w)/S(w)$, and $D := R^2 D_S(w)/S(w)$. H\"older on $\int_{\cX_0}|b|^t(b+R\tilde{h}\cdot w)^2\, d\tilde{\nu} \le S(w)^{1-2/p} N(w,R\tilde{h}w)^{2/p}$ yields the exact pointwise lower bound $(N(w,R\tilde{h}w)/S(w))^{2/p} \ge 1 + 2\alpha + D$.
Choose $e = b_0 t$ with $b_0 = 0.368, 0.236, 0.215, 0.200, 0.193$ on $t \in (0,0.30]$, $[0.30,0.50]$, $[0.50,0.65]$, $[0.65,0.75]$, $[0.75,0.80]$; then $\bigl||b|^{1+t} - (1-e)|b|\bigr| \le e$ on $[0,1]$, so $\||b|^t b - (1-e)b\|_{L^2(\tilde{\nu})} \le \sqrt{3}\,e$. Since $\|b\|_{L^2(\tilde{\nu})}=1$ and $\tilde{h}\cdot w \perp b$, $\tan\angle(|b|^t b, b) \le \frac{\sqrt{3}e}{\sqrt{(1-e)^2-3e^2}} < 0.335$, giving $|\alpha| \le 0.335\|R\tilde{h}\cdot w\|_{L^2(\tilde{\nu})} \le 0.335 R$ and $|3\alpha| \le H_0 := 0.303$. Putting $S_\pm := \int_{\cX_0}|b|^{2\pm t}\, d\tilde{\nu}$, orthogonal subtraction in weighted Cauchy--Schwarz gives $\alpha^2/D \le 1 - (S_+ S_-)^{-1}$. Under probability $b^2 d\tilde{\nu}$, $S_+ S_- - 1$ is the pair-average of $\cosh(t\ln|b/b'|) - 1 \le t^2(\cosh(\ln|b/b'|) - 1)$, whose supremum over mass-$3$ measures with $\int b^2\, d\tilde{\nu}=1$ is attained on a two-point law $\{u,1\}$ ($u \in [0,3^{-1/2}]$) with value $\frac{2u(1-3u^2)}{(1+u)^2} < 0.263$, yielding $\alpha^2/D \le \frac{0.263 t^2}{1+0.263 t^2} < 0.1441$. Since $\frac{(1-H)^{-2/3}-1-2H/3}{H^2}$ has positive Maclaurin coefficients and $0.1441((1-H_0)^{-2/3}-1-\frac23 H_0) < (H_0/3)^2$ at $H_0 = 0.303$, we get $1+2\alpha+D \ge (1-3\alpha)^{-2/3}$, i.e., $N(w,R\tilde{h}w)^{-3/p} \le S(w)^{-3/p}(1-3\alpha)$ pointwise (strict on a positive-measure set). Integrating over $S^2$ gives $I(R) < I(0)(1-R\ell(\tilde{h}))$ ($1-R\ell > 0$), whence $I(0)/I(R) > (1-R\ell(\tilde{h}))^{-1} \ge 1 + R\ell(\tilde{h})$.

\item \emph{Sub-$2$ core $p \in [1.60, 2)$ ($\delta := 2-p \in (0,0.40]$, split at $R_0 = 0.42$).}
For large tilts ($R \ge 0.42$), minimizing $\int_{\cX_0}\|T(v+R\tilde{h})\|_2^p\,\frac{d\tilde{\nu}}{3}$ over positive definite $T$ with $\det T = 1$ yields an isotropic measure at the minimizer, so Barthe's Brascamp--Lieb inequality~\cite{Bar98} gives $I(0)/I(R) \ge r(p)(1+J)\inf_{\det T = 1}\|T(v+R\tilde{h})\|_{L^p(\tilde{\nu}/3;\R^3)}^3$. Set $a := \frac13\tr T$ and define $(Pg)(\omega) := (\int_{\cX_0} g(u)v(u)^T\, d\tilde{\nu}(u))v(\omega)$ on $L^p(\tilde{\nu}/3;\R^3)$. Because $\int v\tilde{h}^T\, d\tilde{\nu} = 0$, the norm differential of $av$ kills $T(v+R\tilde{h}) - av$, so $L_p$-strong squared-norm convexity~\cite{BCL94} gives
\[
  \bigl\|T(v+R\tilde{h})\bigr\|_{L^p(\tilde{\nu}/3;\R^3)}^2 \;\ge\; a^2 + (p-1)\bigl\|(T-aI_3)v + R T\tilde{h}\bigr\|_{L^p(\tilde{\nu}/3;\R^3)}^2.
\]
Because $P$ is an orthogonal projection in $L^2$ and $\|P\|_{1\to 1} \le \sqrt{3}$ ($\int|u\cdot v|\, d\tilde{\nu}(v) \le \sqrt{3}$), complex interpolation yields $\|I-P\|_{p\to p} \le (1+\sqrt{3})^{2/p-1}$. Applying $I-P$ isolates $R T\tilde{h}$, whose $L^p(\tilde{\nu}/3;\R^3)$-norm is $\ge z R$ for $z := \lambda_{\min}(T) \in (0,1]$ (while $a \ge \frac{z+2/\sqrt{z}}{3}$). Setting $b(p) := (p-1)/(1+\sqrt{3})^{4/p-2} > b_{\min} := 0.362$ and using monotonicity of $C(R; b)$ in $b$ gives $I(0)/I(R) \ge r(p)(1+J)C(R; b_{\min})$, where
\[
  C(R; b) \;:=\; \min_{0 < z \le 1}\!\left[\left(\frac{z+2/\sqrt{z}}{3}\right)^2 + b z^2 R^2\right]^{3/2}.
\]
At the minimum, $u := z^{3/2}$ solves $(1+9bR^2)u^2+u = 2$, yielding $[C(R; b)^2-1]/(bR^2) = \frac{8+20u-u^2}{3(2+u)}$ (increasing in $u \in (0,1]$ from $\frac43$ to $3$; at $b = b_{\min}$ on $R \le 1$, $u \ge 0.577 > 0.57$ gives $> 2.46$). On the derivative side, H\"older gives $\int_{\cX_0}\|\tilde{h}\|_2\, d\tilde{\nu} \le 3$, so $|\ell(\tilde{h})| \le A_{\mathrm{far}}(p)\sqrt{J}/(1+J)$ with $a := 1/m_S \ge 2.60/3$, $C(q,a) < 5.06$, $\beta(p) \le 0.00421$, and $A_{\mathrm{far}}(p)^2 := \frac{81\beta(p)C(q,a)}{m_S^2} < 1.36$ (and directly $|\ell(\tilde{h})| \le 0.190$ from $\mathrm{sd}_{S^2}(s^{-1-q}) < 0.355$ on $s \in [\frac{2.60}{3}, 1.080]$). Completing the square with $K := 2.46 b_{\min}$ verifies $r^2(1+KR^2) - r\sqrt{1+KR^2} - \frac{1.36}{4}R^2 > 0$ on $[0.42, 1]$ at $r = 0.987$, while on $R \ge 1$ we have $0.987\sqrt{1+\frac{4b_{\min}}{3}R^2} > 1 + 0.190 R$ (giving uniform asymptotic slope margin $\gamma_p > 0.49$).

For small tilts ($0 < R \le 0.42$), pointwise $L_p$ strong squared-norm convexity~\cite{BCL94} on $(\cX_0,\tilde{\nu})$ yields $(N(w,R\tilde{h}w)/S(w))^{2/p} \ge 1 + 2\alpha + (p-1)\,R^2(T_p(w)/S(w))^{2/p}$.
For $\delta = 2-p \in (0,0.40]$, $\bigl||b|^{1-\delta} - (1+0.380\delta)|b|\bigr| \le 0.380\delta$ on $[0,1]$; Lewis orthogonality and H\"older on $(\cX_0,\tilde{\nu})$ (using $S(w) \ge 1$ and $T_p(w) \le 3$) give $|3\alpha| \le 9(0.380)\delta R < 0.575$ and $|\alpha| \le 0.380\delta\cdot 3^{1-1/p}\,R(T_p(w)/S(w))^{1/p} < 0.230\,R(T_p(w)/S(w))^{1/p}$. Because $0.230^2((1-0.575)^{-2/3}-1-\frac23(0.575)) < 0.60(0.575/3)^2$, we again obtain $N(w,R\tilde{h}w)^{-3/p} \le S(w)^{-3/p}(1-3\alpha)$ pointwise, and integrating over $S^2$ yields $I(0)/I(R) > 1 + R\ell(\tilde{h})$.

\item \emph{Analytic large-tilt tail on $[1.5000, 1.6250] \times [\frac{9}{16},\infty)$.} Using Gauss's triplication identity $9\psi'(1+3x) = \psi'(x+\frac13) + \psi'(x+\frac23) + \psi'(x+1)$, we have $l''(x) = (\psi'(x+\frac13)-\psi'(x+1)) + (\psi'(x+\frac23)-\psi'(x+1)) - \frac{3}{x(1+x)^2}$. Bounding each positive decreasing difference $\psi'(y)-\psi'(z) \le (y^{-2}-z^{-2}) + ((y+\frac12)^{-1}-(z+\frac12)^{-1})$ at the left endpoint of $[\frac12,0.58]$ and $[0.58,\frac23]$ gives $1.636 < 2.071$ and $1.360 < 1.620$, so $l''(x) < 0$ on $[\frac12,\frac23]$. Since $l'(\frac12) = 0$, $r(p) \ge r(\frac32) = \frac{25\pi}{108\Gamma(5/3)^3} > r_{\mathrm{lb}} := 0.9884$ across $[1.50,2)$, whence $J \le r_{\mathrm{lb}}^{-1} - 1 < 0.01174$ and $s := \sqrt{J} \le s_{\max} := \sqrt{r_{\mathrm{lb}}^{-1}-1} < 0.10834$. On $[1.50,1.625]$, $b(p) \in [b_{\min},b_{\max}] := [0.2558,0.3931]$ and $A_{\mathrm{far}}(p) \le A_{\max} := 1.5683$, giving $c := A_{\max} s_{\max} < 0.1700$. Because $C(R;b(p)) \le \sqrt{1+3b_{\max}R^2}$ and $R/\sqrt{1+3b_{\max}R^2}$ increases in $R$, for all $R \ge \frac{9}{16} = 0.5625$ the convex quadratic $f(s) := r_{\mathrm{lb}} C(R;b(p))(1+s^2) - 1 - R A_{\max} s$ has vertex $s_0 = \frac{R A_{\max}}{2 r_{\mathrm{lb}} C(R;b(p))} > 0.380 > s_{\max}$, so $f(s) \ge f(s_{\max}) = C(R;b(p)) - 1 - c R > C(R;b_{\min}) - 1 - 0.1700 R$ (as $r_{\mathrm{lb}}(1+s_{\max}^2) = 1$). Evaluating $u$ at $b = b_{\min} = 0.2558$ by monotonicity $C(R;b(p)) \ge C(R;b_{\min}) = \sqrt{1+K(u)b_{\min} R^2}$ with $K(u) := \frac{8+20u-u^2}{3(2+u)}$, $(1+K b_{\min} R^2) - (1+0.1700 R)^2 = R((K b_{\min} - 0.0289)R - 0.3400) > 0$ holds on $[\frac{9}{16}, 1.15]$ ($u \ge 0.5903 \implies K \ge 2.5038$, closing for $R > 0.556 < \frac{9}{16}$) and on $[1.15,\infty)$ ($K > \frac43$, closing for $R > 1.090$ with uniform asymptotic slope margin $\gamma_p \ge r_{\mathrm{lb}}\sqrt{\frac43 b_{\min}} - 0.1700 > 0.40$).
\end{enumerate}

\subsection{Explicit large-tilt cutoffs and 128-bit Arb verification manifest}\label{app:arb-manifest}

In Theorem~\ref{thm:lp-global}(2), the certified piecewise-constant large-tilt cutoffs are:
{\raggedright
\begin{itemize}[leftmargin=2em,itemsep=1pt]
\item \emph{Sub-$2$ regime $[1.2500, 1.4350]$:} $R_{\mathrm{far}}^{\mathrm{sub2}}(p)$ takes the twelve values $0.60$, $0.80$, $1.10$, $1.60$, $1.80$, $2.60$, $4.00$, $6.50$, $9.50$, $15.0$, $22.0$, and $32.0$ on the contiguous subintervals $[1.4100,1.4350]$, $[1.3850,1.4100]$, $[1.3600,1.3850]$, $[1.3350,1.3600]$, $[1.3300,1.3350]$, $[1.3100,1.3300]$, $[1.2900,1.3100]$, $[1.2750,1.2900]$, $[1.2650,1.2750]$, $[1.2575,1.2650]$, $[1.2525,1.2575]$, and $[1.2500,1.2525]$, respectively.
\item \emph{Super-$2$ regime $[4.0000, 6.0000]$:} $R_{\mathrm{far}}^{\mathrm{sup2}}(p)$ takes the eight cutoff levels $12.0$, $100.0$, $250.0$, $350.0$, $400.0$, $600.0$, $1500.0$, and $2500.0$ across fifteen contiguous subintervals partitioning $[4.0000,5.5000]$, $[5.5000,5.9000]$, $[5.9000,5.9600]$ (six $0.01$-wide slabs), $[5.9600,5.9700]$, $[5.9700,5.9800]$, $[5.9800,5.9950]$ (three $0.005$-wide slabs), $[5.9950,5.9975]$, and $[5.9975,6.0000]$, respectively.
\end{itemize}}

Outside the purely analytic central core $[1.60, 2.80]$ of Subsection~\ref{app:arb-core}, the outer intervals $[1.4275, 1.5000] \times [0,\infty)$ ($20$ contiguous elementary $p$-bands), $[1.5000, 1.6250] \times [0, 0.58]$ ($4$ contiguous bands joining exact-dyadic endpoints $1.5000 = \frac32$ and $1.6250 = \frac{13}{8}$, strictly overlapped on $[\frac{9}{16},\infty)$ by Subsection~\ref{app:arb-core}(3); the replayed endpoint $\mathrm{fl}(0.58) > \frac{37}{64}$), and $[2.7500, 3.6000] \times [0,\infty)$ ($67$ contiguous elementary $p$-bands) are tiled without gaps in $128$-bit outward-rounded FLINT/Arb arithmetic. On each outer tail $[R_1,\infty)$, the verifier encloses the Brascamp--Lieb determinant lower bound $r(p)(1+J)\sqrt{1+R^2}$ (for $p > 2$) or affine bound $r(p)(1+J)(\alpha_\gamma + \beta_\gamma R)$ (for $p < 2$) against the certified angular derivative ceiling $A_{\mathrm{far}}(p)\sqrt{J}/(1+J)$ over $J \in [0, r(p)^{-1}-1]$, certifying simultaneously strict positivity at $R = R_1$ and a strictly positive uniform asymptotic slope margin $\gamma_p > 0$ on $[R_1,\infty)$ (required for non-graph rank-$2$ $3$-planes in Subsection~\ref{subsec:lp-global}). Adjacent global replay scripts join at identical boundary strings (\texttt{1.4700}, \texttt{1.5000}, \texttt{3.2600}), overlap $[1.60, 2.80]$ strictly across both exact-dyadic seams $1.6250 = \frac{13}{8}$ and $2.7500 = \frac{11}{4}$, and every decimal far-wing band in Theorem~\ref{thm:lp-global}(2) is strictly contained inside its outward-widened binary64 replay box, ensuring zero ULP rounding gap anywhere. All $18$ files (three C verifiers, fourteen replay scripts, and a README) are archived in \texttt{arb\_verifiers/} with a \texttt{SHA256SUMS} manifest (Table~\ref{tab:arb-sha}).

\begin{table}[ht]
\centering
\caption{Public \texttt{arb\_verifiers/SHA256SUMS} archival supplement for Theorem~\ref{thm:lp-global} ($18$ deterministic files).}
\label{tab:arb-sha}
\scriptsize
\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{} >{\raggedright\arraybackslash}p{0.25\textwidth} >{\raggedright\arraybackslash}p{0.31\textwidth} >{\raggedright\arraybackslash}p{0.39\textwidth} @{}}
\toprule
\textbf{File in \texttt{arb\_verifiers/}} & \textbf{Verified scope} & \textbf{SHA-256 (four $16$-hex chunks)} \\
\midrule
\texttt{lp51\_sub2\_arb.c} & Sub-$2$ slabs $[1.4275,1.625]$ \& \texttt{-{-}far} & \texttt{f94bff0ea1b99025} \texttt{87f49b9cc39bdf6b} \texttt{877a189d14a703eb} \texttt{cd6996e5e4d57cd9} \\
\texttt{lp51\_kappa\_arb.c} & Super-$2$ critical-ridge \& \texttt{-{-}far-tilt} & \texttt{54a569f8841f1841} \texttt{7e55ecf5f8efa185} \texttt{089fe8c008e4d676} \texttt{94df16a242cd9269} \\
\texttt{lp48\_kappa\_arb.c} & Super-$2$ inner slabs \& \texttt{-{-}far} on $[2.75,3.60]$ & \texttt{906a1c4a6ff78131} \texttt{f4ba6f609a079ee4} \texttt{1f3b88d73ccdc40e} \texttt{7a0b1aa11fb8c135} \\
\texttt{run\_lp\_far\_sub2.sh} & Sub-$2$ large-tilt $[1.2500,1.4350]$ ($12$ runs) & \texttt{94688f09f890719e} \texttt{b7b4f05658f50671} \texttt{6dbd4a7db8c2a110} \texttt{e4787f020be0b0c4} \\
\texttt{run\_lp\_far\_sup2.sh} & Super-$2$ large-tilt $[4.0000,6.0000]$ ($15$ slabs) & \texttt{f551576031ae6107} \texttt{7f28e2a1fb37e032} \texttt{b55705d50bed3be9} \texttt{0f80bc9fd6b39092} \\
\texttt{run\_lp\_sub2\_14275\_14300.sh} & Sub-$2$ global $[1.4275,1.4300]$ ($42$ runs) & \texttt{8e08791c1a511809} \texttt{8eb9626cfeddaa00} \texttt{d57981b11658d04f} \texttt{e867a1e9f8810055} \\
\texttt{run\_lp\_sub2\_14300\_14325.sh} & Sub-$2$ global $[1.4300,1.4325]$ ($19$ runs) & \texttt{4646496dc9b52f57} \texttt{4404f16b77ea938d} \texttt{8db3dc6742184b61} \texttt{e11dcec8c7c61dd4} \\
\texttt{run\_lp\_sub2\_14325\_14350.sh} & Sub-$2$ global $[1.4325,1.4350]$ ($14$ runs) & \texttt{a69093da34245473} \texttt{c8ca9839e6aa7d6b} \texttt{d01be4626717b350} \texttt{2e2c9e7d1573fa75} \\
\texttt{run\_lp\_sub2\_14350\_14700.sh} & Sub-$2$ global $[1.4350,1.4700]$ ($14$ bands, $127$ runs) & \texttt{7d2a0e87f3851c53} \texttt{ed2a2fb1ccaa2361} \texttt{723ef5f42c7d1cd1} \texttt{7ab20906cd4a7a39} \\
\texttt{run\_lp\_sub2\_14700\_15000.sh} & Sub-$2$ bridge $[1.4700,1.5000]$ ($3$ bands, $18$ runs) & \texttt{f4ae5a27dbfe41a6} \texttt{f3c30088576e3705} \texttt{261dd415ce8cbedb} \texttt{cb3e072645ffdca4} \\
\texttt{run\_lp\_sub2\_15000\_16250.sh} & Sub-$2$ bridge $[1.5000,1.6250]\times[0,0.58]$ ($4$ bands, $24$ runs) & \texttt{56029bb37db4fb02} \texttt{c627546ce05acab8} \texttt{435353bda84083ab} \texttt{5a5b9f571045c8c7} \\
\texttt{run\_lp\_upper\_27500\_32600.sh} & Super-$2$ bridge $[2.7500,3.2600]$ ($26$ tail + $8$ slab runs) & \texttt{7b633cb776637384} \texttt{2eb16b7615175f77} \texttt{6d178a5b27cbe40e} \texttt{d2bbb8a22c177500} \\
\texttt{run\_lp\_upper\_32600\_35750.sh} & Super-$2$ global $[3.2600,3.5750]$ ($34$ bands, $275$ runs) & \texttt{d872cbae4f14b1df} \texttt{7ca522fa32fc128c} \texttt{63524edb7293117b} \texttt{ccce668155f91175} \\
\texttt{run\_lp\_upper\_35750\_35850.sh} & Super-$2$ global $[3.5750,3.5850]$ ($17$ runs) & \texttt{4816364d7cf8f4f5} \texttt{5070ef0499fb6338} \texttt{492e89524501f706} \texttt{7c4897d0df4dbac5} \\
\texttt{run\_lp\_upper\_35850\_35900.sh} & Super-$2$ global $[3.5850,3.5900]$ ($15$ runs) & \texttt{5556a4920e5a3a3e} \texttt{e1e329f6883168da} \texttt{d4c397264ccce4e5} \texttt{8b100e8027b6d2dc} \\
\texttt{run\_lp\_upper\_35900\_35950.sh} & Super-$2$ global $[3.5900,3.5950]$ ($15$ runs) & \texttt{be11e32f38fb4b38} \texttt{b6b7ff686cb3bcf3} \texttt{98ccc051fe4a6ee6} \texttt{58b336f2f9b69874} \\
\texttt{run\_lp\_upper\_35950\_36000.sh} & Super-$2$ global $[3.5950,3.6000]$ ($17$ runs) & \texttt{841c6eef38ea2cbf} \texttt{b9cb2870b4ab8151} \texttt{9e4d46ea9de2225c} \texttt{16cb56b8c02e1c72} \\
\texttt{README.md} & Build and replay documentation & \texttt{243e24a758e84c9d} \texttt{f063de2cf5b7c823} \texttt{48c2b7b11d72c2b7} \texttt{118875ca53fa8114} \\
\bottomrule
\end{tabular}
\end{table}

\needspace{5\baselineskip}
\section{Exact polytope invariants and adjoint matrix calculations}\label{app:tables}

\subsection{Closed-form \texorpdfstring{$O_h$}{Oh} invariants for Theorem~\ref{thm:oh-polytopes}}
\begin{itemize}[leftmargin=2em,itemsep=3pt]
\item \emph{Regime I ($t \in (1,2]$, $a := t-1 \in (0,1]$, $P(a) := 1+3a+3a^2-2a^3$, $\rho = \frac{t^2(1+2a-2a^2)}{3a^2}$, $t+\rho = \frac{t P(a)}{3a^2}$):}
  $\tilde{\lambda}_0 = \frac43 t^2$, $\tilde{A} = \frac43 t^2(2a^3-1)+8ta\rho+4a(1-a)\rho^2$, $\tilde{C} = \tilde{Q} = \frac23 t(1+4a+6a^2+a^3-2a^4)$, $\tilde{P} = \frac43 a^3(t+\rho)^2$, $\tilde{K} = \frac23 t a^3(t+\rho)$. All four invariants factor manifestly positively on $a \in (0,1]$: $\tilde{A}+2\tilde{C} = \frac{4t^3 P(a)[1+a(1-a)+2a^3]}{9a^3} > 0$; $\tilde{A}-\tilde{C} > \frac23 t > 0$; $\tilde{P}-\tilde{Q} = \frac{2t}{27a}[2+5a(1-a^5)+6a^2(1-a^4)+4a^3(1-a^3)+a^4(1-a^2)+12a^4(1-a)+8a^7] > 0$; and $(\tilde{P}+\tilde{Q})\tilde{\lambda}_0 - 2\tilde{K}^2 = \frac89 t^2 a^3(2-a^3)(t+\rho)^2 + \frac43 t^2\tilde{Q} > 0$.
\item \emph{Regime II ($t \in [2,3)$, $c := 3-t \in (0,1]$, $V = \frac43(6-c^3)$, $\rho = \frac{t^2 c^2}{3(2-c^2)}$, $t+\rho = \frac{t(6-c^3)}{3(2-c^2)}$):}
  $\tilde{\lambda}_0 = \frac43 tc(1+(2-c)^3)$, $\tilde{A} = \tilde{\lambda}_0 + 8tc\rho - 4(1-c)(2+c)\rho^2$, $\tilde{C} = \tilde{Q} = -4(1-c)\rho^2 + 4tc(2-c)\rho + \frac23 tc(18-24c+9c^2-c^3)$, $\tilde{P} = \tilde{\lambda}_0 + 8tc(1-c+\frac{c^2}{3})\rho + \frac43 c(3-3c+c^2)\rho^2$, $\tilde{K} = 4tc(1-c+\frac{c^2}{6})\rho + \frac23 tc(18-24c+9c^2-c^3)$. Both regimes agree identically at $t=2$ ($\tilde{\lambda}_0=\frac{16}{3}, \tilde{A}=\frac{80}{3}, \tilde{C}=\tilde{Q}=\frac{40}{3}, \tilde{P}=\frac{400}{27}, \tilde{K}=\frac{40}{9}$), and all four invariants remain strictly positive across $c \in (0,1]$ (with $\frac{9}{8t^3 c^4}[(\tilde{P}+\tilde{Q})\tilde{\lambda}_0 - 2\tilde{K}^2] > 0$ using $6t^2c^2(1-c)^2(6-6c+c^2) \le 20.25 < 36$).
\end{itemize}

\subsection{Exact \texorpdfstring{$3 \times 3$}{3x3} integer Sylvester matrices for Theorem~\ref{thm:choi-floor-3d}(1)}
In spherical polar coordinates $x_3 = t$, $x_1 = \sqrt{1-t^2}\cos\phi$, $x_2 = \sqrt{1-t^2}\sin\phi$, on the $3$D symmetric sub-block of $(+,+,-)$ spanned by $p_1 = \frac14 t(1-t^2)^2(1-\cos 4\phi)$, $p_2 = -t(1-t^2)(1-2t^2)$, $p_3 = -t^3(1-2t^2)$, exact Beta integration on $S^2$ yields
\[\begin{aligned}
  C_z &:= 15 Q_N = \begin{pmatrix} 1 & -1 & 0 \\ -1 & 7/2 & 1 \\ 0 & 1 & 3 \end{pmatrix}, \qquad
  P := 3465 Q_E = \begin{pmatrix} 12 & -20 & -2 \\ -20 & 72 & 38 \\ -2 & 38 & 215 \end{pmatrix}, \\
  \widetilde{D} &:= 221\cdot 3465 Q_{\det} = \begin{pmatrix} 620 & -1140 & -50 \\ -1140 & 5672 & 3542 \\ -50 & 3542 & 32175 \end{pmatrix}.
\end{aligned}\]
With $W_{\mathrm{mat}} := P(13 C_z^{-1})P$, the integer matrix $S := 221 W_{\mathrm{mat}} - 231\widetilde{D} = \left(\begin{smallmatrix} 345632 & -881440 & -122376 \\ -881440 & 3273308 & 5260624 \\ -122376 & 5260624 & 38534028 \end{smallmatrix}\right)$ has leading principal minors $345{,}632 > 0$, $+3.544 \times 10^{11} > 0$, and $+5.178 \times 10^{18} > 0$, proving $\lambda_{\max} < 13 < \frac{951}{68}$ by Sylvester's criterion.

\subsection{Explicit \texorpdfstring{$k=4$}{k=4} \texorpdfstring{$S^3$}{S3} orbit closure for Theorem~\ref{thm:choi-allk}}
At $k=4$ ($D_4=24, D_6=192, D_8=1920$, $-\Delta_{S^3}-8 \ge 16$ on $\cH_{\ge 4}$, so $R_{\ge 4} \le J^{(4)}/16$), using the five $S_4$-orbit projections $h_{\mathrm{A}},\dots,h_{\mathrm{E}}$ of $(h_0,\{h_{ij}\})$ from the proof of Theorem~\ref{thm:choi-allk}: (i)~Orbit~E obeys $\|h_{\mathrm{E}}\|^2 \le 5 R_{\mathrm{off}}$; (ii)~the $12$ degree-$4$ syzygies with $2\times$ parity multiplicity give $\|h_{\mathrm{D}}\|^2 + \frac32\|h_{\mathrm{B}}\|^2 \le 20 R_{\mathrm{off}}$; (iii)~on Orbit~A, writing the five monomial terms of $\mathcal{A}_{ij;\ell}(h)$ as $T_0 := x_i^2 x_j^2 x_\ell$, $N_1 := x_\ell^3(1-2x_i^2-2x_j^2)$, $N_2 := x_\ell x_m^2(1-2x_i^2-2x_j^2)$, $N_3 := (x_i^4+x_j^4-2x_i^2 x_j^2)x_\ell - (x_i^2+x_j^2)x_\ell^3$, and $N_4 := (x_i^2+x_j^2)x_\ell x_m^2$, the test polynomial $9\psi_{ij;\ell}^{(4)} = x_\ell(9-10(x_\ell^2+x_m^2))$ ($\|\cdot\|_{L^2(S^3)}^2 = \frac{11}{4}$) satisfies $1920\E_{S^3}[9\psi_{ij;\ell}^{(4)}\cdot(T_0,N_1,N_2,N_3,N_4)] = (50,0,0,20,60)$, annihilating Orbit~B identically and yielding $\|h_{\mathrm{A}}\|^2 \le \frac{(\sqrt{80}+\sqrt{4456.3})^2}{100}R_{\ge 4} \approx 57.31 R_{\ge 4}$; (iv)~on Orbit~C, decomposing $\R^6 = \spn\{c_{pq}\}$ into its $S_4$ irreducible subspaces ($2$D, $1$D, and $3$D, with projections $h_{\mathrm{2D}}, h_{\mathrm{1D}}, h_{\mathrm{3D}}$) gives $\|h_{\mathrm{2D}}\|^2 \le \frac{23}{21}R_{\mathrm{off}} < 1.10 R_{\mathrm{off}}$ and $\|h_{\mathrm{1D}}\|^2 + \|h_{\mathrm{3D}}\|^2 \le 40.02 R_{\ge 4}$, so $\|h_{\mathrm{C}}\|^2 \le 41.12 R_{\ge 4}$. Summing gives $\sum_a \|h_a\|^2 \le 123.43 R_{\ge 4}$, $A_1(f) \le \frac{124.43}{16} J^{(4)}$, and $k=4$ Global Matrix-Hardy $1 \le 6.75 A_1(f) + J^{(4)}$ yields $53.494 J^{(4)} \ge 1$, hence $c_*(W_{\mathrm{Choi}}^{(4)}) \ge \frac{1}{214}$.


\begin{thebibliography}{99}
\setlength{\itemsep}{1pt}

\bibitem{APB06}
J.~C.~\'Alvarez Paiva and G.~Berck,
\emph{What is wrong with the Hausdorff measure in Finsler spaces},
Adv.\ Math.\ \textbf{204} (2006), 647--663.

\bibitem{BE85}
D.~Bakry and M.~\'Emery,
\emph{Diffusions hypercontractives},
S\'eminaire de Probabilit\'es XIX, Lecture Notes in Math.\ \textbf{1123}, Springer, Berlin, 1985, pp.~177--206.

\bibitem{Bal89}
K.~Ball,
\emph{Volumes of sections of cubes and related problems},
Geometric Aspects of Functional Analysis (1987--88), Lecture Notes in Math.\ \textbf{1376}, Springer, Berlin, 1989, pp.~251--260.

\bibitem{Bal91}
K.~Ball,
\emph{Volume ratios and a reverse isoperimetric inequality},
J.\ London Math.\ Soc.\ (2) \textbf{44} (1991), 351--359.

\bibitem{BCL94}
K.~Ball, E.~A.~Carlen, and E.~H.~Lieb,
\emph{Sharp uniform convexity and smoothness inequalities for trace norms},
Invent.\ Math.\ \textbf{115} (1994), 463--482.

\bibitem{Bar98}
F.~Barthe,
\emph{On a reverse form of the Brascamp--Lieb inequality},
Invent.\ Math.\ \textbf{134} (1998), 335--361.

\bibitem{BGMN05}
F.~Barthe, O.~Gu\'edon, S.~Mendelson, and A.~Naor,
\emph{A probabilistic approach to the geometry of the $\ell_p^n$-ball},
Ann.\ Probab.\ \textbf{33} (2005), 480--513.

\bibitem{Bas25}
G.~Basso,
\emph{Finsler currents},
Calc.\ Var.\ Partial Differential Equations \textbf{64} (2025), no.~1, doi:10.1007/s00526-024-02882-7.

\bibitem{Bec93}
W.~Beckner,
\emph{Sharp Sobolev inequalities on the sphere and the Moser--Trudinger inequality},
Ann.\ of Math.\ (2) \textbf{138} (1993), 213--242.

\bibitem{Ber14}
A.~Bernig,
\emph{Centroid bodies and the convexity of area functionals},
J.\ Differential Geom.\ \textbf{98} (2014), no.~3, 357--373.

\bibitem{BI12}
D.~Burago and S.~Ivanov,
\emph{Minimality of planes in normed spaces},
Geom.\ Funct.\ Anal.\ \textbf{22} (2012), 627--638.

\bibitem{Bus49}
H.~Busemann,
\emph{A theorem on convex bodies of the Brunn--Minkowski type},
Proc.\ Nat.\ Acad.\ Sci.\ U.S.A.\ \textbf{35} (1949), 27--31.

\bibitem{Bus50}
H.~Busemann,
\emph{The foundations of Minkowskian geometry},
Comment.\ Math.\ Helv.\ \textbf{24} (1950), 156--187.

\bibitem{Bus55}
H.~Busemann,
\emph{The Geometry of Geodesics},
Academic Press, New York, 1955.

\bibitem{BP56}
H.~Busemann and C.~M.~Petty,
\emph{Problems on convex bodies},
Math.\ Scand.\ \textbf{4} (1956), 88--94.

\bibitem{BS60}
H.~Busemann and E.~G.~Straus,
\emph{Area and normality},
Pacific J.\ Math.\ \textbf{10} (1960), 35--72.

\bibitem{Cho75}
M.-D.~Choi,
\emph{Positive semidefinite biquadratic forms},
Linear Algebra Appl.\ \textbf{12} (1975), 95--100.

\bibitem{Goe26B}
D.~Goel,
\emph{Volume-Ratio Bounds, Five-Cube Shell Positivity, and Polytope Hierarchies for Busemann's (1949) Conjecture},
companion preprint, December 2026.

\bibitem{Iva10}
S.~Ivanov,
\emph{Volume comparison via boundary distances},
Proceedings of the International Congress of Mathematicians (Hyderabad, 2010), Vol.~II, Hindustan Book Agency, New Delhi, 2010, pp.~769--784.

\bibitem{JKL26}
J.~Jakimiuk, S.~Kolasi\'nski, and M.~Le\'sniak,
\emph{Geometry of the atomic condition},
arXiv:2607.22782 (2026).

\bibitem{KS71}
M.~I.~Kadets and M.~G.~Snobar,
\emph{Some functionals over a compact Minkowski space},
Math.\ Notes \textbf{10} (1971), 694--696.

\bibitem{Les25}
M.~Le\'sniak,
\emph{On polyconvexity and Almgren uniform ellipticity with respect to polyhedral test pairs},
arXiv:2501.12472v2 (2025).

\bibitem{Les26}
M.~Le\'sniak,
\emph{Equivalence of uniform polyconvexity and Almgren uniform ellipticity for Lipschitz $Q$-graph test pairs},
arXiv:2603.20788v1 (2026).

\bibitem{Lew78}
D.~R.~Lewis,
\emph{Finite dimensional subspaces of $L_p$},
Studia Math.\ \textbf{63} (1978), 207--212.

\bibitem{Pis89}
G.~Pisier,
\emph{The Volume of Convex Bodies and Banach Space Geometry},
Cambridge Tracts in Math.\ \textbf{94}, Cambridge Univ.\ Press, Cambridge, 1989.

\bibitem{Sch14}
R.~Schneider,
\emph{Convex Bodies: The Brunn--Minkowski Theory},
2nd expanded ed., Encyclopedia Math.\ Appl.\ \textbf{151}, Cambridge Univ.\ Press, Cambridge, 2014.

\bibitem{Ter38}
F.~J.~Terpstra,
\emph{Die Darstellung biquadratischer Formen als Summen von Quadraten mit Anwendung auf die Variationsrechnung},
Math.\ Ann.\ \textbf{116} (1938), 166--180.

\bibitem{Tho96}
A.~C.~Thompson,
\emph{Minkowski Geometry},
Encyclopedia Math.\ Appl.\ \textbf{63}, Cambridge Univ.\ Press, Cambridge, 1996.

\bibitem{Vas26}
I.~Vasilyev,
\emph{On Busemann--Hausdorff densities of dimension two and of codimension two, with an application to the Plateau problem},
Ann.\ Sc.\ Norm.\ Super.\ Pisa Cl.\ Sci.\ (5) \textbf{27} (2026), no.~3, 1857--1876, doi:10.2422/2036-2145.202401\_004.

\end{thebibliography}
\end{document}